\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[thm]{Example}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\PP}{\mathbb P}\newcommand{\CH}{\mathrm{CH}}
\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}
\newcommand{\figlegend}{\par\smallskip{\footnotesize Thin borders indicate internal steps, dashed borders external inputs, double borders hypotheses and shaded boxes main results. Arrows run from premises to conclusions.\par}}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{17 December 2026}
\newcommand{\R}{\mathbb R}
\newcommand{\Hg}{\operatorname{Hg}}

\newcommand{\NS}{\operatorname{NS}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Lie}{\operatorname{Lie}}

\newcommand{\GHC}{\mathrm{GHC}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\GL}{\mathrm{GL}}

\title[Cycle generators on products]{From finite cycle lists to Hodge and Tate tensors on arbitrary products}
\hypersetup{pdftitle={From finite cycle lists to Hodge and Tate tensors on arbitrary products},pdfauthor={Santiago Pineda Montoya}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\Gm}{\mathbf G_m}
\begin{document}
\begin{abstract}
Given homogeneous algebraic correspondences, we separate the production of tensors from the recognition of the group fixing them. We give a linear bound, in the target length, for the number of inputs per contraction diagram. For cohomological letters of total dimension $b$ and degrees at most $h\ge1$, mixed invariants through length $\max\{4,b^b h^{b-1}\}$ recover the Hodge group and, under reductivity over number fields, the connected normalized arithmetic group. Length four suffices for self-dual irreducible constituents. Over number fields we certify the derived group from regular local monodromy and separation of adjoint eigenvalues, allowing different places on different factors. This gives common cycles at all coefficient primes when the local tests cover them. For Hodge coniveau, a finite list of support tests allows one auxiliary variety with arbitrary shared constituents. The construction uses algebraic maps on the repeated letters only. For several Weil varieties with full special unitary groups and an algebraic Weil class each, the generalized conjecture on their products with K3 surfaces reduces to the subproduct of K3 factors whose transcendental cohomology does not map nontrivially to degree two of a Weil factor. For a fixed product of projective complex K3 surfaces we prove that removing every factor of transcendental rank five, and every factor of rank six with rational Witt index two and Hodge endomorphism field $\Q$, preserves the generalized Hodge conjecture in both directions. In particular it holds for arbitrary powers of any finite list of these surfaces together with one further arbitrary projective K3 surface.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
A cycle can fix a group without generating its invariants by the available operations. Equally, cycles can generate the invariants of their stabilizer while missing classes for a smaller arithmetic group. We ask for separate, finite evidence for the two assertions and for the support of nontrivial Hodge types.

Meir \cite[Corollaries~5.3 and 5.4]{Meir} identifies constructible tensors for a closed orbit and characterizes closedness by trace pairings. Schrijver \cite[Corollaries~1.1--1.2]{Sch} treats contraction algebras with adjoints. Draisma and Regts \cite[Theorem~4]{DR} use extension from an orthogonal orbit. We give the argument with labels, a bound on the input degree using Derksen \cite[Theorem~1.1]{cvDer}, and a dictionary for cycle classes. The group test builds on the maximal rank criterion of Fulman and Guralnick \cite[Theorem~2.3(a)]{FG} and the local arguments of Scholl and Yun \cite[Proposition~4.4.1]{Yun}. Zheng \cite[Sections~6.1--6.2]{Zheng} uses inertia and Frobenius tests for exceptional motives. Our criterion uses the action on the roots of each proposed factor and a separate check for graphs between factors. No classification of proper irreducible subgroups is needed.

\subsection*{Notation and conventions}
Our lists are finite. All coefficient fields have characteristic zero.
For a linear algebraic group $J$, let $J^\circ$, $J^{\rm der}$,
$J^{\rm ad}$ and $\Lie J$ denote its identity component, derived group,
adjoint quotient and Lie algebra. We write $T^J$ for fixed vectors.
A correspondence of degree $u$ from $X$ to $Y$ is a rational
cycle class of codimension $\dim X+u$ on $X\times Y$, acting by
pullback, intersection and pushforward. For a field $K$ with separable closure $\bar K$, set
$G_K=\operatorname{Gal}(\bar K/K)$. A potential Tate vector is a
vector in the indicated Tate twist fixed by $G_{K'}$ for some finite
extension $K'/K$. A fixed Tate vector is fixed already by $G_K$.
The character on $\Q_\ell(1)$ is denoted by $\chi_\ell$.

For a smooth projective complex variety $X$, write $H^d(X)$ for
$H^d(X,\Q)$ and $\CH^c(X)_\Q$ for codimension-$c$ cycles modulo
rational equivalence with rational coefficients. We use the
cohomological convention that $\Q(1)$ has type $(-1,-1)$.
For a direct sum $V$ of pure rational Hodge structures, $\Hg(V)$ is
the smallest rational algebraic subgroup containing the circle acting
by $z^{p-q}$ on each $(p,q)$-space. Morphisms of rational Hodge
structures are denoted by $\Hom_{\rm HS}$. For $D\subset H^k(X)$ a
rational Hodge substructure, $M^cD$ is its largest Hodge substructure
with both indices at least $c$, and $N^cD$ consists of its classes
vanishing off a closed algebraic subset of codimension at least $c$.
We write $\GHC(X)$ for equality of these spaces on $H^k(X)$ for
every $k,c$. In degree $2c$, index $c$, this is the usual rational
Hodge conjecture by Lemma~\ref{rel:transport}.

\subsection*{Main results}
Fix a nonempty family of nonzero finite-dimensional spaces $V_a$
over a field $k$ of characteristic zero and set $L=\prod_a\GL(V_a)$. A mixed word is an ordered
tensor product of letters $V_a,V_a^\vee$. Its length is the number of
positions, and the empty word is $k$. Let $U=\bigoplus_i U_i$ be a
sum of such words and let $z=(z_i)\in U$ be the tuple of input
tensors, called seeds. Write $H=L_z$ for their common stabilizer. Let $D_z(T)$ be the span of diagrams in a mixed word $T$ made from copies of the $z_i$, identities, permutations, evaluation and coevaluation on like labels. A scalar is allowed. Set
\[
\begin{aligned}
 d&=\sum_a(\dim V_a)^2>0,& m&=\max(1,\text{lengths in }U),\\
 N&=\dim U+2d,& B&=\max\{2,\lceil(3N/8)(d! (2m)^d)^2\rceil\}.
\end{aligned}
\]
\begin{introtheorem}[Cycle expressions]\label{main:A}
If the geometric orbit $Lz$ is closed, then for every mixed word $T$ of length $n$,
\[
 D_z(T)=T^H,\qquad
 \#\{\text{seed copies per summand}\}\le (B-1)n
\]
for a suitable expression of each vector. If $H$ is reductive, equality for every $T$ conversely implies closedness. For projected cohomology with algebraic duality data as in Section~\ref{alg:geo}, the diagrams are algebraic in the prescribed degrees. They exhaust the required classes whenever the actual group has the same invariants in these words.
\end{introtheorem}
See Sections~\ref{alg:orbit} and \ref{alg:geo}. The bound allows contractions between different copies of inputs.

\begin{introtheorem}[Arithmetic recognition]\label{main:B}
Let $K$ be a number field, $\ell$ a prime and
$\rho:G_K\to H(\overline{\Q}_\ell)$ a continuous homomorphism to a
connected reductive group. Assume both are defined over a finite
extension of $\Q_\ell$. Write $H^{\rm ad}=\prod_i H_i$ with simple
factors, $\rho_i$ for the projection to $H_i$,
$\mathfrak h_i=\Lie H_i$ and $G$ for the Zariski closure of the image
of $\rho$. For each $i$ suppose $\Ad\rho_i$ on $\mathfrak h_i$ is
Hodge--Tate at every place above $\ell$ and is unramified and pure
of weight zero at some place away from $\ell$. Assume the following
tests, allowing the places and image elements to vary.
\begin{enumerate}
\item For each $i$ some place $v\nmid\ell$ of residue cardinality $q_v$
has an inertia element $\sigma$ and an arithmetic Frobenius lift $s$
such that $u=\rho_i(\sigma)$ is regular unipotent and
$\Ad(\rho_i(s))\log u=q_v\log u$.
\item In each $H_i$ the semisimple part $t$ of some image element
satisfies $\alpha(t)\ne1$ and $\alpha(t)\ne\beta(t)$ for distinct
roots $\alpha,\beta$ of a maximal torus containing $t$.
\item For each isomorphic pair $H_i,H_j$ with $i\ne j$ some image element has different adjoint characteristic polynomials on the two factors.
\end{enumerate}
Then
\[
 H^{\rm der}\subseteq G^\circ,\qquad
 G^\circ=H\quad\text{if the projection to }H/H^{\rm der}\text{ is dense}.
\]
\end{introtheorem}
Section~\ref{ar:sec} also gives an alternative using transvections. The second test asks for finitely many inequalities, without multiplicative independence. The elements can vary in all three tests. For a closed orbit of algebraic seeds with connected reductive
stabilizer $H$, apply these tests, including the torus condition, to
a normalized representation into $H$ after finite extension as in
Section~\ref{ar:transfer}. Then Theorem~\ref{main:A} supplies all
potential Tate classes in the even-weight words. The same diagrams work at every prime covered by the tests.

\begin{introtheorem}[Support reduction]\label{main:C}
Let $V_a\subset H^{d_a}(X_a)$ be rational Hodge substructures on
smooth projective complex varieties. Here a word $W$ is a tensor
product of the $V_a$ with repetitions, including the unit. Its degree
$d(W)$ is the sum of the indicated degrees. Suppose every Hodge map
$W\to W'(u)$, $2u=d(W')-d(W)$, is induced on $W$ by an algebraic
correspondence of degree $u$. Fix a smooth projective complex $Y$
and $j$ with $H^j(Y)\ne0$. Put
\[
 G=\Hg((\bigoplus_a V_a)\oplus H^j(Y)),\qquad
 R=\Hg(\bigoplus_a V_a).
\]
The lattice generators in \eqref{rel:monoid} and the word choices in
Theorem~\ref{rel:thm} give a finite list $\mathcal D$ of rational
isotypic orbit spaces in words with or without this auxiliary factor.
An orbit space is the sum of all isotypic components over a
Galois orbit of absolute simple types, descended to $\Q$.
For $D\in\mathcal D$ let $k_D$ be its degree and
$\ell_D=\max\{|p-q|:D^{p,q}\ne0\}$. Then
\[
\begin{aligned}
 &N^cW=M^cW,\quad N^c(W\otimes H^j(Y))=M^c(W\otimes H^j(Y))
                  &&\text{for every }W,c\\
 &\qquad\Longleftrightarrow\quad D=N^{(k_D-\ell_D)/2}D
                  &&\text{for every }D\in\mathcal D .
\end{aligned}
\]
No algebraic splitting of the auxiliary cohomology is required.
\end{introtheorem}
Section~\ref{rel:sec} proves this by moving only repeated constituents across a Hom space. The hypothesis on repeated words can be verified by Theorem~\ref{main:A} and the Hodge group test below. It is substantial even for words of length one.

For a projective K3 surface $S$, put
$T(S)=\NS(S)_\Q^\perp\subset H^2(S)$, using the cup form and the
rational span $\NS(S)_\Q$ of divisor classes. Let $A_i$ be a polarized complex abelian variety of dimension
$2q_i$ and let $E_i$ be an imaginary quadratic field acting on it
by rational endomorphisms. The Rosati involution induces conjugation, and the
two embeddings have multiplicities $(q_i,q_i)$ on $H^{1,0}(A_i)$.
This is the Weil type convention. Write $\phi_i$ for the associated
Hermitian form and $V_i=H^1(A_i)$. The Weil subspace
$\bigwedge_{E_i}^{2q_i} V_i\subset H^{2q_i}(A_i)$ is the rational
form of the sum of the two determinant lines.

\begin{introtheorem}[Weil varieties and K3 surfaces]\label{main:D}
Let $A_i$ be polarized complex abelian varieties of Weil type of
dimensions $2q_i\ge4$. For every $i$ assume
\[
 \Hg(V_i)=\mathrm{SU}(\phi_i),\qquad
 \bigwedge\nolimits_{E_i}^{2q_i}V_i\cap
           \operatorname{cl}(\CH^{q_i}(A_i)_\Q)\ne0 ,
\]
where $\operatorname{cl}$ is the cycle class map.
For projective complex K3 surfaces $S_j$, put
$J=\{j:\Hom_{\rm HS}(T(S_j),H^2(A_i))=0\text{ for every }i\}$.
For all nonnegative integers $n_i,m_j$,
\[
 \GHC\left(\prod_i A_i^{n_i}\times\prod_j S_j^{m_j}\right)
       \quad\Longleftrightarrow\quad
 \GHC\left(\prod_{j\in J} S_j^{m_j}\right).
\]
In particular the left side holds for $\sum_{j\in J}m_j\le1$.
\end{introtheorem}
The test defining $J$ uses every listed $A_i$, including those with
$n_i=0$. The proof of Theorem~\ref{ws:remove} explains why a temporary
auxiliary factor can be removed by restriction at a point.
Theorem~\ref{ws:surface} treats an arbitrary single surface via two tests.
For Weil fourfolds of discriminant one the required classes are algebraic
by Markman \cite[Theorem~1.5]{wsMark}, with another proof by Floccari
and Fu \cite[Theorem~1.1]{wsFF}. Floccari's algebraic Kuga--Satake
correspondence \cite[Theorem~5.11]{wsFl} leads to a consequence
involving only K3 surfaces.

\begin{introcorollary}[K3 products in transcendental ranks five and six]\label{main:E}
Let $S_1,\ldots,S_s$ be projective complex K3 surfaces, with each $S_i$
satisfying one of the following conditions on $T_i=T(S_i)$,
\[
 \dim T_i=5
 \quad\text{or}\quad
 \bigl(\dim T_i=6,\ \End_{\rm HS}(T_i)=\Q,\ i_W(T_i)=2\bigr).
\]
Here $i_W$ is the Witt index of the rational cup form.
For every finite product $Y$ of projective complex K3 surfaces and
all integers $m_i\ge0$ one has
\[
  \GHC\left(\prod_{i=1}^s S_i^{m_i}\times Y\right)
                 \quad\Longleftrightarrow\quad\GHC(Y).
\]
In particular this proves the generalized rational Hodge conjecture
when $Y$ is a point or a single arbitrary projective K3 surface.
\end{introcorollary}
Corollary~\ref{ws:six} supplies the rank-six assertion by introducing
auxiliary Weil fourfolds. Corollary~\ref{ws:five} combines it with a
symplectic calculation in rank five. Each Hodge isomorphism class is
treated as a whole before separating it from the other factors.
No assumption on maps between $Y$ and the listed factors is required.

Independent applications include explicit local conditions in Theorem~\ref{dw:families}, triangular inputs and all-prime transfer in Theorem~\ref{bin:cycles} and Proposition~\ref{bin:prime}, and a separation of two generator lengths in Theorem~\ref{thm:cmthreshold}.

Here the signed weight is the sum of the cohomological degrees,
with a negative sign on dual positions. Normalization multiplies
the action in degree $d_a$ by the $d_a$th power of a square root
of the cyclotomic character, as in Section~\ref{ar:transfer}.
\begin{introtheorem}[Recognition by mixed words]\label{main:rec}
Let $V$ be a sum of pure rational Hodge substructures of
smooth projective cohomology, of positive total dimension $b$, put $h=\max(1,\max_a d_a)$, where $d_a$ are
their degrees. In the arithmetic case assume the letters are
compatible subspaces under comparison, stable under Galois over
a common number field. Let $G$ be the Hodge group or, over that field,
the identity component of the normalized $\ell$-adic group at a
prime where this component is reductive. Work over algebraically
closed coefficients. Let $S_q$ fix pointwise the $G$-invariants
in every labelled mixed word of even signed weight and length at
most $q$, inside the product of the letter general linear groups.
Then
\[
 S_q^\circ=G,\qquad q=\max\{4,b^b h^{b-1}\}.
\]
One can take $q=4$ if every irreducible constituent of $V$ under $G$ is self-dual.
\end{introtheorem}
See Theorem~\ref{rec:connected} and Corollary~\ref{rec:cycles}
for the proof, the reduction using duality types and the extra
conditions on a list of cycles. Corollary~\ref{ws:moduli} extends
Corollary~\ref{main:E} to Hilbert schemes and moduli spaces.

\subsection*{Related results}
The finite reduction of the ordinary and generalized Hodge and Tate problems to bounded lengths is studied in \cite[Theorems~A--F]{Series09}. Here the starting data are specified algebraic tensors, and both their tensor-generating property and recognition of the acting group must be justified. For the real-multiplication transfer and the mixed K3 determinant tests, compare \cite[Theorems~A, B and F]{Series08}. The rational results for the Dwork pencil and its separate integral obstruction at five are treated in \cite[Theorems~B--E]{Series03}. The conditional exceptional-motive application at affine parameters is developed in \cite[Theorem~A]{Series10}. These comparisons distinguish the scope of the respective results; the hypotheses and proofs of the present theorems are given below.

\section{Proof strategy and dependencies}
\begin{figure}[H]\centering
\begin{tikzpicture}[node distance=10mm and 7mm]
\node[assume] (z) {Cycles, projectors\\and duality};
\node[outside,right=of z] (m) {Closed orbit\\\cite{Meir,Sch,DR}};
\node[outside,right=of m] (f) {Degree bound\\\cite{cvDer}};
\node[inside,below=of m] (l) {Lift and polarize\\Section~\ref{alg:orbit}};
\node[result,below=of l] (a) {Theorem~\ref{main:A}\\cycle expressions};
\node[assume,left=of a] (h) {Hodge group\\test, \S\ref{alg:geo}};
\node[assume,right=of a] (t) {Initial supports\\\eqref{rel:monoid}};
\node[inside,below=of a] (r) {Transport and Cartan\\Lemma~\ref{rel:transport}};
\node[result,below=of r] (c) {Theorem~\ref{main:C}\\via Theorem~\ref{rel:thm}};
\draw[arr] (z)--(l);\draw[arr] (m)--(l);\draw[arr] (f)--(l);\draw[arr](l)--(a);
\draw[arr](a)--(r);\draw[arr](h)--(r);\draw[arr](t)--(r);\draw[arr](r)--(c);
\end{tikzpicture}\figlegend
\caption{The Hodge branch. Theorem~\ref{main:A} and group recognition supply \eqref{rel:full}. The support arrow uses the rational coniveau theorem of Deligne as recorded in \cite{cvBO}.}
\end{figure}
\begin{figure}[H]\centering
\begin{tikzpicture}[node distance=11mm and 7mm]
\node[assume] (i) {Regular local\\logarithms};
\node[outside,right=of i] (p) {Rank one and purity\\\cite{Yun,Conrad}};
\node[assume,right=of p] (t) {Root separation\\and pair tests};
\node[inside,below=of i] (v) {No parabolic\\Lemma~\ref{ar:par}};
\node[inside,below=of t] (w) {Torus normalizes\\\cite{FG}, \S\ref{ar:sec}};
\node[result,below=of p,yshift=-21mm] (g) {Theorem~\ref{main:B}\\derived group};
\node[assume,left=of g] (x) {Torus image\\and components};
\node[result,right=of g] (a) {Theorem~\ref{main:A}\\cycle expressions};
\node[result,below=of g] (u) {Tate classes\\and trace, \S\ref{ar:transfer}};
\draw[arr](i)--(v);\draw[arr](p)--(v);\draw[arr](t)--(w);\draw[arr](v)--(g);\draw[arr](w)--(g);
\draw[arr](g)--(u);\draw[arr](x)--(u);\draw[arr](a)--(u);
\end{tikzpicture}\figlegend
\caption{The arithmetic branch. Lemmas~\ref{ar:block} and \ref{ar:tr} give an alternative for symplectic factors. The two main branches can be used independently.}
\end{figure}

\begin{figure}[H]\centering
\begin{tikzpicture}[node distance=9mm and 8mm]
\node[outside] (l) {Lombardo, Markman\\\cite{wsLom,wsMark,wsFF}};
\node[outside,right=of l] (k) {Kuga--Satake\\\cite[Thm.~5.11]{wsFl}};
\node[outside,right=of k] (s) {Zarhin, Varesco\\\cite{wsZar,wsVar}};
\node[inside,below=of l] (u) {Weil retractions\\Corollary~\ref{ws:k3}};
\node[inside,below=of k] (p) {Rank five, $\Sp_4$\\\cite{LZ}, Lemma~\ref{rel:transport}};
\node[inside,below=of s] (b) {Hodge similarities\\and separation \ref{ws:split}};
\node[inside,below=of u] (d) {Theorem~\ref{main:D}\\Corollary~\ref{ws:six}};
\node[inside,below=of p] (f) {Rank-five products\\Corollary~\ref{ws:five}};
\node[result,below=of f] (c) {Corollary~\ref{main:E}\\fixed residual product};
\foreach \x/\y in {l/u,k/u,k/p,s/b,u/d,p/f,b/f,d/f,f/c} \draw[arr] (\x)--(\y);
\end{tikzpicture}\figlegend
\caption{The K3 application. The unitary argument for Theorem~\ref{main:D}
is expanded in the final section on consequences. The rank-five argument
uses Meyer's theorem \cite{wsSer} to check Floccari's hypothesis and
transports supports through the Kuga--Satake correspondence. With the splittings of \cite{wsDM,wsBu}, Corollary~\ref{main:E} gives Corollary~\ref{ws:moduli}.}
\end{figure}

\begin{figure}[H]\centering
\begin{tikzpicture}[node distance=10mm and 8mm]
\node[outside] (a) {Fourth moments\\\cite[Thm.~16]{ZZ}};
\node[assume,right=of a] (b) {Connected reductive\\target};
\node[outside,right=of b] (c) {Weights and inertia\\\cite{dwHT,binSen}};
\node[inside,below=of a] (d) {Projection onto\\the Lie algebra};
\node[inside,below=of c] (e) {Determinant weights\\\eqref{rec:kernel}};
\node[result,below=of b,yshift=-20mm] (f) {Theorem~\ref{main:rec}\\via \ref{rec:connected}};
\node[inside,left=of f] (g) {Cycle expressions\\\ref{main:A}, \ref{alg:pol}};
\node[inside,right=of f] (i) {Common cycles\\\ref{ar:common}};
\node[result,below=of f] (j) {Finite comparison\\Corollary~\ref{rec:cycles}};
\foreach \x/\y in {a/d,b/d,b/e,c/e,d/f,e/f,g/j,f/j,i/j} \draw[arr] (\x)--(\y);
\end{tikzpicture}\figlegend
\caption{Recognition uses the Hodge circle on the Betti side. Only the arithmetic branch uses the inertia test. For generation from cycles the seed stabilizer must be connected.}\label{fig:recognize}
\end{figure}
\section{Polynomial lifts and their cost}\label{alg:orbit}
We prove the invariant-theoretic part of Theorem~\ref{main:A}. It is enough to work over an algebraic closure. Invariants are kernels of coaction minus the trivial coaction, and any fixed span of diagrams is an image of a linear map. These constructions commute with extension of fields.

For $v\in T^H$ the regular map $g\mapsto gv$ on $L$ agrees on both projections from $L\times_{Lz} L=L\times H$. The orbit map is smooth surjective in characteristic zero (the stabilizer is smooth and the differential has rank $\dim L-\dim H$), hence faithfully flat. Descent of regular functions gives the regular equivariant map $gz\mapsto gv$, also over the field of definition. For a closed orbit restriction $k[U]\to k[Lz]$ is onto. Tensor with $T$ and take $L$-invariants. This preserves surjections by complete reducibility, since a preimage lies in a finite dimensional rational submodule. We obtain an equivariant polynomial $F:U\to T$ with $F(z)=v$.

Separate multidegrees $e_i$ and polarize the $i$th argument by extracting the coefficient of $t_1\cdots t_{e_i}$ after putting $\sum t_j x_j$ in that argument and dividing by $e_i!$. This gives an $L$-map $\bigotimes_i U_i^{\otimes e_i}\to T$. In its tensor of coefficients each label must occur equally often in the two variances by the scalar action. Schur--Weyl duality \cite[Theorem~14.5]{Good} spans this space by matching each occurrence with one opposite occurrence of the same label, separately for each general linear factor. Consequently
\[
 v=\sum_{\mathbf e,\pi} a_{\mathbf e,\pi}\,
          C_\pi\left(\bigotimes_i z_i^{\otimes e_i}\right)
\]
where $C_\pi$ evaluates input pairs, forwards input slots to output slots and inserts identity tensors on output pairs. This also describes every diagram after removing scalar loops. All such values are fixed by $H$.

For the converse suppose $H$ reductive. Any function on $Lz$ belongs to a finite dimensional $L$-module $M$ of functions by pulling back to $k[L]$. Evaluation at $z$ lies in $(M^\vee)^H$. The module $M^\vee$ splits off a sum of mixed words. Indeed coefficient functions embed a finite dimensional rational representation into copies of the regular representation, whose bounded numerator and determinant denominator spaces are images of mixed tensors. Complete reducibility splits the resulting subquotients. By the assumed spanning, evaluation lifts to a polynomial equivariant map on $U$ after projecting back to $M^\vee$. Pairing with $M$ extends every function. The homogeneous space $L/H$ is affine by the affine quotient criterion for reductive stabilizers \cite[Section~5]{Meir}. Surjectivity of coordinate rings is now a closed immersion. For example, $L=\Gm$, $z=1$ of weight one has trivial stabilizer, but weight $-1$ needs the function $x^{-1}$. Adjoining the inverse gives the closed hyperbola. Observability, which requires only quasi-affineness, does not supply extension in the given embedding.

\begin{lem}[A uniform invariant degree]\label{alg:deg}
On an $N$-dimensional direct sum of labelled mixed words of length at most $m$, the ring of polynomial $L$-invariants is generated through degree $B$ of Theorem~\ref{main:A}.
\end{lem}
\begin{proof}\label{proof:loc1}
Parametrize each $\SL_r$ dominantly by $r^2-1$ additive parameters using a product of conjugated elementary transvections. Their tangents span $\mathfrak{sl}_r$ because their span is a nonzero ideal for $r>1$, so choose a basis. Include one central scalar parameter for each $\GL_r$. The resulting map has invertible differential at the identity and has $d$ parameters. In each additive variable all matrix coefficients of the representation have degree at most $m$ (the inverse of a transvection is linear as well). In each multiplicative variable the exponents are in $[-m,m]$.

Let $x$ be outside the null cone. Its orbit closure $Z$ misses $0$ by invariance of some positive-degree homogeneous invariant. At the identity select $p=\dim Z$ parameters giving differential rank $p$ on $x$ and freeze the others. The resulting image is dense in $Z$. In its projective closure in $\PP(k\oplus k^N)$ with coordinates $[t:y]$, choose $p+1$ linear forms in $y$ having no common zero there. This is possible by avoiding the components of successive intersections since $[1:0]$ is missing. Project by $t$ and these forms. Each fibre is projective and contained in an affine chart, hence finite. The image is a closed irreducible hypersurface missing $[1:0]$. If its affine equation has degree $\delta$, the dimension of polynomial functions of degree at most $j\ge\delta$ is
\[
 \binom{j+p+1}{p+1}-\binom{j-\delta+p+1}{p+1}.
\]
Pullback is injective by density and bounds this by $(2mj+1)^p$. Comparison of leading coefficients gives $\delta\le p!(2m)^p$. Pulling the equation back to the original ambient space gives a polynomial vanishing on $Z$ and nonzero at zero. Subtract its constant and apply Reynolds averaging. The result vanishes at zero and is a nonzero constant on $Z$ since restriction to the stable set commutes with averaging. One positive homogeneous part detects $x$. Thus the null cone is cut out in degrees at most $d!(2m)^d$. Derksen's theorem \cite[Theorem~1.1]{cvDer} gives the claimed bound since the quotient dimension is at most $N$. The argument includes $p=0$.
\end{proof}

Put $P=\bigoplus_F F^{\oplus\dim F}$ with $F$ running over the two variances of every label. Evaluation on $z$ maps
\[
 k[U\oplus P^\vee]^L\twoheadrightarrow (\operatorname{Sym}P)^H
\]
by the lifting argument in each homogeneous component. Separate the generators of Lemma~\ref{alg:deg} by the degree in each slot and in $U$. After evaluation the generators of slot degree zero are scalars. Each remaining generator costs at most $B-1$ seeds and uses between one and $B$ slots.

To see why these multiplicities suffice, put each target slot in its own copy of $F$. In the polynomial model the target is the part linear in each copy. On any larger number of copies, the translates of the polynomial algebra on $\dim F$ copies by changes of copies span each homogeneous degree. Indeed powers of linear forms span by polarization, and any one linear form uses at most $\dim F$ independent copy directions by matrix rank. Apply this separately for every $F$, average for $H$ (reductive by closedness), and take the specified multilinear coefficient. Averaging here is applied to whole polynomials before writing them as products of generators. Changes of copies commute with averaging. Each multilinear product partitions the target positions among its positive-degree factors. Thus the disjoint blocks have length at most $B$, each costs at most $B-1$ inputs, and at most $n$ are needed. A block can be evaluated with at most $m(B-1)+B$ tensor slots before contraction, counting the free outputs of identity tensors. Scalars require no inputs. This proves the asserted bounds.

With exact coordinates, one may enumerate the diagrams through these bounds and solve a linear system. If the orbit is not known to be closed, first compute its closure by eliminating $g,g^{-1}$ from $gg^{-1}=1$, $y=gz$. The orbit is open in the closure and all boundary orbits have smaller dimension. The boundary is therefore detected by vanishing of the maximal nonzero minors of the tangent action on that closure. Over computable algebraically closed fields this is a terminating emptiness test. Without closedness the same degree argument still bounds the span of diagrams themselves, by expressing every equivariant polynomial as an invariant with output slots. A separating linear functional certifies nonmembership. Exact rational coordinates allow denominator clearing and Cramer's rule with any nonzero maximal minor of the resulting column basis. This need not be the smallest denominator. Finite $\ell$-adic precision certifies a nonzero minor when its valuation is below the error threshold after scaling. A small residual alone cannot certify a zero.

\subsection{A finite test by dual diagrams}\label{alg:dualtest}
Meir's trace criterion \cite[Corollary~5.3]{Meir} concerns all
tensor types. A degree estimate for a separating equation gives a
finite truncation. In particular one can test the required hypothesis
on the constructed tensors without first computing their stabilizer.
Use $d,m,B$ of Theorem~\ref{main:A} and put
\[
                 \Delta=(d-1)!(2m)^{d-1}.
\]
For an integer $q\ge0$ let $D_z^{\le q}(T)$ use at most $q$ seed
copies per diagram.

\begin{prop}\label{alg:dual}
The geometric orbit $Lz$ is closed if and only if the restricted
evaluation
\[
       D_z^{\le\Delta}(T)\ \otimes\
       D_z^{\le(B-1)|T|}(T^\vee)\longrightarrow k
\]
has zero left kernel for every $T$ obtained by concatenating at most
$\Delta$ of the seed words, with repetitions. In particular it is
enough to use types of length at most $m\Delta$.
\end{prop}
\begin{proof}\label{proof:loc2}
Extend scalars to an algebraic closure. For a closed orbit the right
factor equals $(T^\vee)^H$ by Theorem~\ref{main:A}. Its pairing with
$T^H$ is perfect by complete reducibility, proving necessity.

If $Lz$ is not closed, choose an orbit of smallest dimension in its
closure. It is closed, since any orbit in its boundary would have
strictly smaller dimension. Write it as $Lw$, of dimension
$p<\dim Lz\le d$. The translated variety $Lw-z$ is closed and misses
zero. In the proof of Lemma~\ref{alg:deg} apply the hypersurface
projection to this translate, parametrized by $g\mapsto gw-z$.
Translation preserves the degree bounds in every parameter. Before
averaging, the construction therefore gives a polynomial $f$ on $U$
vanishing on $Lw$ and nonzero at $z$, of degree at most
$p!(2m)^p\le\Delta$.

Let $M$ be the space of polynomials of degree at most $\Delta$
vanishing on $Lw$. Evaluation gives an equivariant polynomial
$U\to M^\vee$ nonzero at $z$ and zero at $w$. By complete
reducibility $M^\vee$ embeds equivariantly into
$\bigoplus_{j=0}^\Delta U^{\otimes j}$, since $M$ is a submodule
of the direct sum of the symmetric powers of $U^\vee$ through this
degree. Project to a concatenation $T$ where the resulting map $F$
is nonzero at $z$. Polarization and the multilinear invariant theorem
give $0\ne F(z)\in D_z^{\le\Delta}(T)$. Every dual diagram gives an
equivariant polynomial $E:U\to T^\vee$. The scalar polynomial
$\langle E,F\rangle$ is invariant, hence has the same value at $z$
and $w$. This value is zero. Thus $F(z)$ belongs to the left kernel
even when all dual diagrams are allowed, a contradiction.
\end{proof}
In the geometric setting the entries of this test are scalar
contractions, evaluable by the supplied algebraic correspondences.
The rank on the left must still be established in the realization.
A single nonzero intersection between complementary seeds cannot
replace the tests on their concatenations.

\section{Algebraic realization and recognition}\label{alg:geo}
Use smooth projective varieties over a field of definition, with rational Chow groups, and cohomology after geometric base change. In characteristic zero fix a complex embedding when using Betti comparison. Letters have weights $d_a$ and are images of given degree-zero algebraic correspondences projecting in cohomology onto parts of $H^{d_a}(X_a)$. For a full assertion require a decomposition of each full cohomology this way, or supply a separate construction for the other pieces. We work with homological identities. No argument lifts an idempotent modulo homological equivalence to an idempotent in Chow.

A mixed word of signed weight $w$ is used with twist $w/2$ for even $w$, where dual letters have negative weight. Tate twists are suppressed in the linear algebra. For the circle convention this drops the Tate line. Arithmetically take both square roots $u$ of the cyclotomic character $u^2=\chi_\ell(\sigma)$ and use $u^{d_a}\rho_a(\sigma)$. On duals the exponent changes sign. Products of such choices are choices, and the action on even words is independent of sign and equals the twisted action. The full normalized group contains the parity operator from $\sigma=1,u=-1$. On Betti cohomology the circle acts as $z^{p-q}$, so a rational fixed vector in weight $2r$ has type $(r,r)$ and conversely. Equivalently keep $\Q(1)$ as a one-dimensional letter, let $\Gm$ act on it, and include $r$ copies in a word of weight $2r$. The scalar weight action $t^{d_a}$ with $t^{-2}$ on this line cancels there. Thus the Mumford--Tate and circle invariants agree in these twisted words. Odd words need no arithmetic claim.

\subsection{From wires to cycles}
For $X$ of dimension $e$, Poincar\'e duality gives
$H^d(X)^\vee=H^{2e-d}(X)(e)$. For an image take the transposed projector. Indeed the transpose is adjoint for the perfect pairing by the projection formula. Consequently a mixed tensor of signed weight $w$ with dual positions $J$ is represented in codimension
\[
                     w/2+\sum_{a\in J}\dim X_a
\]
on the corresponding product, counting repeated positions. This convention also treats evaluation and coevaluation. The diagonal is the identity under the identification of endomorphisms by integration over the first variable. Cutting by the projector gives the required coevaluation. Pullback to the diagonal followed by degree gives evaluation. Here $\langle x,y\rangle=\int_X x\smile y$ takes the primal argument first and the identity correspondence has the dual factor first. Reversing the order incurs the sign $(-1)^{d(2e-d)}$. Take a projector $P$ with image $V\subset H^d(X)$ and zero
action on the remaining degrees. If $x_i$ is a basis of $V$ and
$y_i$ its dual basis in the image of $\prescript{t}{}{P}$, then
\[
 [P]=\sum_i y_i\boxtimes x_i,\qquad
 P_*x=\sum_i\left(\int_X x\smile y_i\right)x_i .
\]
Indeed $\langle Px,y\rangle=\langle x,\prescript{t}{}{P}y\rangle$
gives perfect duality on the two images, and the action determines
the class by K\"unneth and duality. For a general word let
$\varepsilon_b=1$ for primal and $-1$ for dual positions and
write $a(b)$ for the label at position $b$. The untwisted degree is
\[
 \sum_b\varepsilon_b d_{a(b)}
       +2\sum_{b:\varepsilon_b=-1}\dim X_{a(b)}
   =w+2\sum_{b:\varepsilon_b=-1}\dim X_{a(b)} .
\]
A contraction deletes two opposite positions of one label. It
preserves $w$ and lowers codimension by $\dim X_a$, as does
integration on the diagonal of the two corresponding factors. More explicitly, with $\Gamma\in\CH^a(X\times Y)$ and $\Delta\in\CH^b(Y\times Z)$,
\[
\begin{split}
 \Gamma_* &: H^j(X)(r)\longrightarrow H^{j+2(a-e)}(Y)(r+a-e),\\
 x&\longmapsto(p_Y)_*(p_X^*x\smile[\Gamma]),\\
 \Delta\circ\Gamma&=(p_{13})_*(p_{12}^*\Gamma\cdot p_{23}^*\Delta)
 \in\CH^{a+b-\dim Y}(X\times Z).
\end{split}
\]
The two flat pullbacks preserve codimension, intersection adds it, and integration subtracts the fibre dimension. Flat base change on the product and the projection formula give $(\Delta\circ\Gamma)_*=\Delta_*\Gamma_*$. These formulas use the intersection product in a smooth ambient variety, hence require no choice of proper intersection for the given representatives \cite[Chapters~6, 8, 16 and 19]{cvFulton}. Exterior products represent tensor products, graphs and transposed graphs implement pushforward and pullback. Interchanging homogeneous slots multiplies the ordinary flip by $(-1)^{d_a d_b}$, which one corrects on the selected word. This realizes $C_\pi$ with all codimension changes included. A finite sum of such expressions gives the desired cycle.

For $D=P\circ D\circ P$ invertible on $V$, write
$\sum_{j=0}^b c_j x^j$ for its characteristic polynomial on $V$.
Then $c_0\ne0$, $c_b=1$ and Cayley--Hamilton gives the algebraic
inverse on $V$
\[
 D^{-1}=-c_0^{-1}\sum_{j=1}^{b}c_jD^{j-1},\qquad D^0=P .
\]
This formula asserts an identity of cohomological actions. For a map $A$ between different spaces one needs a reverse algebraic map $B$ for which $BA$ is invertible to obtain a left inverse $(BA)^{-1}B$. Dualizing a cycle $1\to V$ only gives $V^\vee\to1$. A polarization and its inverse, when used, must be represented, for instance by a primitive middle pairing and its projected diagonal. The full diagonal alone gives neither arbitrary K\"unneth projectors nor inverse Lefschetz maps.

\begin{prop}[Closedness from polarizations]\label{alg:pol}
Suppose the rational Betti seeds are Hodge tensors and the diagrams include a polarization and inverse for each pure letter, with the indicated twists understood. Then $Lz$ is closed.
\end{prop}
\begin{proof}\label{proof:loc3}
Pair a word with its dual. On each letter take the positive Hodge metric from the polarization and the Weil operator, choosing the sign in the definition of the polarization accordingly. For a real Hodge tensor, applying the product of the Weil operators (dualized on dual slots) fixes it, since it has equal Hodge indices. Thus its Hermitian dual is obtained by the product of the rational bilinear identifications, up to the fixed conventions for transposing alternating forms. This also holds for every rational diagram tensor. It follows that the pairing of diagram spans on opposite words is nondegenerate, since a nonzero real vector pairs positively with its metric dual. The same rank holds after complexification.

For clarity, apply Meir \cite[Corollary~5.3]{Meir} to $\bigoplus V_a$, including each label projector as a tensor. Components of constructible tensors are precisely the labelled diagrams: insert the projectors on external legs and expand each internal identity as their sum. Conversely each labelled diagram extends by zero. Direct sums of the perfect pairings just proved are perfect. Hence the enlarged orbit under the single general linear group is closed. Intersecting with the slice on which all label projectors have their prescribed values leaves exactly $Lz$ because their common stabilizer is $L$.
\end{proof}
This proves the geometric part of Theorem~\ref{main:A}. In particular there is an existence criterion for full complex cohomology. Ordinary Hodge on all products is equivalent to the existence of the projectors, the polarization pairs and finitely many algebraic seeds with stabilizer exactly the Hodge group. Indeed the forward implication realizes K\"unneth projectors and the polarizations from Lefschetz decomposition, since all are Hodge maps. For any reductive subgroup $R$ of $L$ its mixed invariants determine $R$. To see this, take generators for its ideal in $k[L]$, put them in a finite right translation module $M$, and split $I(R)\cap M$ by an $R$-equivariant projector. Any element fixing that projector preserves this intersection, and evaluation of the translated equations at the identity puts it in $R$. Embed $\End M$ in a sum of mixed words as before. For $R=\Hg$ the invariant components have even weight by parity, and the assumed Hodge conjecture realizes them. The converse is Theorem~\ref{main:A}. Existence alone does not compute the Hodge group from equations.

\subsection{Lower bounds for the actual group}
For $J\subseteq G\subseteq H$ the bounds
\[
             D_z(T)\subseteq T^G\subseteq T^J,\qquad
 0\le \dim T^G-\dim D_z(T)\le \dim T^J-\dim D_z(T)
\]
are valid without semisimplicity. On the Betti side finitely many conjugates over $\Q$ of the complexified Hodge circle can serve as witnesses. The closure of the subgroup generated by all their images is stable under $\operatorname{Aut}(\C/\Q)$ and descends, since in each finite degree the reduced row echelon basis of its ideal is fixed. By minimality it is $\Hg_\C$. A finite subcollection suffices: maximize the dimension of the connected subgroup obtained as a closure from finitely many circles. Adding one more cannot increase it, so the subgroup is unchanged. With exact input a Lie algebra lower bound equal to $\dim H$ suffices for connected $H$. This criterion needs genuine information about periods or monodromy.

For connected reductive $G\subseteq H$ over an algebraically closed field and faithful $V$, put $E=\End V$. Equality of dimensions of $\End_G E$ and $\End_H E$ implies equality of these spaces, hence a $G$-equivariant projector onto $\Lie G$ is $H$-equivariant. Thus $\Lie G$ is an ideal. Moreover $E^G=E^H$, by applying this equality to maps $x\mapsto\operatorname{tr}(x)y$ with $y\in E^G$. Each missing simple ideal of $\Lie H$ would centralize $\Lie G$, and so consist of $G$-fixed and then $H$-fixed vectors, an impossibility. Therefore $H^{\rm der}\subseteq G$. This is the tensor-square criterion of Zeier and Zimbor\'as \cite[Theorem~16]{ZZ} in algebraic form: the two endomorphism tensors are permutations of the same four slots. Duality above explains how to read them on four factors given the projectors. One can instead test $\End_G(\Lie H^{\rm der})$ against its $H$ analogue. The projection of $\Lie G$ along the centre is then an ideal by splitting. Any omitted simple factor admits every linear endomorphism under $G$ and only scalars under $H$. Taking brackets gives the same conclusion.

The remaining torus is detected by equality of ranks or surjectivity to $H/H^{\rm der}$. In the latter torus a connected image is specified by its saturated annihilator in the character lattice. The determinants of the distinct irreducible constituents of a faithful module span the rational character space, since their restrictions to the connected centre are positive multiples of the central weights. With integral coordinates compute the saturation by Smith form. A full rank minor suffices for dimension, while a finite quotient requires the actual lattice. For $t\mapsto(t,t^a)$ in a two-torus with $a>3$, the first new mixed invariant has length $a+1$ by the primitive relation $(a,-1)$. Thus fourth moments miss the centre. For $\Sp_{2g}\subset\SL_{2g}$ with $g\ge2$, the alternating form already distinguishes the groups at degree two. For the ordinary four-dimensional $\SL_2$-module $\operatorname{Sym}^3$ inside $\Sp_4$, the commutants and invariant forms agree in degrees at most three by irreducibility and parity. At degree four the endomorphism module splits into dimensions $1,3,5,7$ by Clebsch--Gordan, against $1,5,10$ for $\Sp_4$ \cite{cvFH}. A Borel has exactly the same fixed vectors as its connected reductive ambient group on all rational modules by highest weight theory, yet is proper when the derived group is nontrivial.
\section{Arithmetic recognition from local operators}\label{ar:sec}

We prove Theorem~\ref{main:B}. In this section a lift of Frobenius
at \(v\) means a lift of \emph{arithmetic} Frobenius, and \(q_v\)
is the cardinality of the residue field. Thus purity of weight \(w\)
means that geometric Frobenius eigenvalues are algebraic with absolute
value \(q_v^{w/2}\) under every complex embedding. The absolute value
for arithmetic Frobenius is \(q_v^{-w/2}\). We allow enlargement of
the finite coefficient field to define a chosen subspace, subgroup
or individual factor. The group arguments take place over
\(\overline{\Q}_\ell\).

\subsection{Determinants at a ramified place}

The determinant argument in Yun \cite[Proposition~4.4.1]{Yun}
over \(\Q\) uses finite order for weight-zero characters. For our
purposes it suffices to control a complex absolute value. This
distinction allows arbitrary number fields.

\begin{lem}[Absolute values of rank-one characters]\label{ar:char}
Let \(F\) be a number field and \(E/\Q_\ell\) finite. Let
\(\psi:G_F\to E^\times\) be continuous, unramified and pure of
weight zero at some place away from \(\ell\) and Hodge--Tate at every place above
\(\ell\). For every finite \(v\nmid\ell\), every lift \(s_v\) of
Frobenius and every complex embedding of the field of the value,
\[
 \psi(s_v)\text{ is algebraic over }\Q,\qquad
                        |\psi(s_v)|=1.
\]
The same absolute value holds on inertia times any integral power of
\(s_v\).
\end{lem}
\begin{proof}\label{proof:loc4}
Use local reciprocity with uniformizers mapping to arithmetic
Frobenius modulo inertia, and global reciprocity on principal
ideles \cite[Introduction, pp.~11--12, and Chapters~V and VII]{arCFT}.
At a finite place of residue characteristic \(p\ne\ell\), the units
have an open pro-\(p\) subgroup and their compact image has an open
pro-\(\ell\) subgroup. Their image is therefore finite. Since each finite image lies in the finite group of roots of unity of $E$, a single power \(\eta=\psi^b\),
\(b>0\), kills inertia at all finite places away from \(\ell\).

Choose an embedding of \(\overline{\Q}\) into
\(\overline{\Q}_\ell\). At places \(u\mid\ell\), Tate's local
algebraicity theorem for Hodge--Tate characters in
\cite[proof of Lemma~4.1, p.~11, and Appendix~B]{Conrad}
identifies the local character of \(\eta\) on a sufficiently small
open group of units with a character of a restriction of scalars
torus. Indeed the character, on forgetting coefficients, is an
abelian semisimple representation since the algebra generated by
its values is a subfield of \(E\). On splitting this torus, its
characters are products of integral powers of the embeddings.
Thus on the product of the chosen open groups the expression is
\[
 \prod_{u\mid\ell}\ \prod_{\tau\ {\rm inducing}\ u}
                   \tau(x_u)^{a_\tau},\qquad a_\tau\in\Z ,
\]
using the continuous extensions of the embeddings
\(\tau:F\hookrightarrow\overline{\Q}\) in the indicated completions.
Choose an integral modulus \(\mathfrak m\) supported over \(\ell\)
small enough in the sense that units congruent to one modulo
\(\mathfrak m\) lie in these groups.

For every totally positive global unit \(e\equiv1\bmod\mathfrak m\),
reciprocity gives \(\prod_\tau\tau(e)^{a_\tau}=1\) in
\(\overline{\Q}\). Fix any complex embedding of this algebraic
closure. By Dirichlet's unit theorem \cite[Theorem~5.9]{arANT}
the vectors \((\log|\tau(e)|)_\tau\) span the sum-zero hyperplane
in the real vectors constant on complex conjugate pairs. Here each
complex pair occurs twice, and the imposed subgroup has finite
index. Thus the orthogonal projection of \((a_\tau)_\tau\) onto
the vectors constant on conjugate pairs has every entry equal to
\(\bar a=[F:\Q]^{-1}\sum_\tau a_\tau\). In particular
\[
 \left|\prod_\tau\tau(x)^{a_\tau}\right|
             =|N_{F/\Q}(x)|^{\bar a}\quad (x\in F^\times).
\]
This argument works for every choice of complex embedding. It does
not force the individual exponents to be equal.

For \(v\nmid\ell\), choose \(h>0\) with
\(\mathfrak p_v^h=(x)\), \(x\) totally positive and
\(x\equiv1\bmod\mathfrak m\). To see this ray class assertion,
first principalize a power by ideal class finiteness, then raise
its generator to an even multiple of the order of its invertible
residue modulo \(\mathfrak m\). Applying reciprocity to \(x\) gives
\[
 \eta(s_v)^h=\prod_\tau\tau(x)^{-a_\tau},\qquad
                  |\eta(s_v)|^h=q_v^{-h\bar a}.
\]
The first equality proves algebraicity before absolute values are
taken. At any place of known purity the second equality forces
\(\bar a=0\). The formula now applies at every place away from
\(\ell\). Returning to \(\psi\) and using the finite inertia image
proves the lemma.
\end{proof}

For a character of integral weight \(w\), apply Lemma~\ref{ar:char}
to \(\psi^2\chi_\ell^w\). The result is
\(|\psi(s_v)|=q_v^{-w/2}\). In particular if an element of a
decomposition group has Frobenius exponent \(a\in\Z\), its
character has absolute value \(q_v^{-aw/2}\).
These conclusions apply to determinants of subrepresentations of
pure Hodge--Tate representations. At good places their eigenvalues
are selected with multiplicity from those of the whole space.
Hodge--Tate representations are closed under taking subobjects and
tensor constructions, as also follows after scalar extension to
the completed algebraic closure from the direct sum of simple
semilinear Tate lines. The hypotheses persist under finite extension
of the number field since Frobenius at unramified good places is
replaced by a power with exponent equal to the residue degree.

\subsection{Exclusion of proper parabolic subgroups}

For the representation \(\rho\) of Theorem~\ref{main:B} denote
its projection to \(H_i\) by \(\rho_i\). Write
\(J_i=\overline{\rho_i(G_K)}^{\,\mathrm{Zar}}\) and
\(\mathfrak h_i=\Lie H_i\).

\begin{lem}[Local obstruction]\label{ar:par}
Suppose \(\Ad\rho_i\) has the Hodge--Tate and purity properties of
Theorem~\ref{main:B}. At some \(v\nmid\ell\) suppose there are
\(\sigma\in I_v\) and a lift \(s\) of arithmetic Frobenius such that
\[
 u=\rho_i(\sigma)\ \text{is regular unipotent},\qquad
 N=\log u,\qquad \Ad(\rho_i(s))N=q_vN .
\]
Then \(J_i^\circ\) is contained in no proper parabolic of \(H_i\).
\end{lem}
\begin{proof}\label{proof:loc5}
The hypothesis on the logarithm holds in particular for a tame
unipotent image generated by \(u\), by the Frobenius action on
tame inertia. All integral powers of \(u\) lie on
\(x\mapsto\exp(xN)\) and are dense in this one-parameter subgroup.
Thus \(u\in J_i^\circ\). Suppose \(J_i^\circ\subseteq P\) for a
proper parabolic \(P\). There is a Borel \(B\) of \(H_i\) inside
\(P\) containing \(u\), by extending that one-parameter subgroup to
a maximal connected solvable subgroup of \(P\). It is the unique
Borel containing \(u\), and all simple-root components of \(u\)
in the abelianized unipotent radical of \(B\) are nonzero
\cite[3.2--3.3]{Stein}. The same nonvanishing holds for \(N\) in
the corresponding Lie quotient, since exponential there is additive.

Take a finite Galois extension \(F/K\) with
\(\rho_i(G_F)\subseteq J_i^\circ\), using the continuous map to
the finite component group. Choose \(a>0\) so \(s^a\in G_F\).
The equality \(\Ad(\rho_i(s^a))N=q_v^a N\) implies that
\(\rho_i(s^a)\) preserves the one-parameter subgroup. Its unique
containing Borel is therefore preserved, so \(\rho_i(s^a)\in B\)
by self-normalization. Let \(t\) be its torus component for a
maximal torus \(T\subset B\). The simple-root spaces in the Lie
quotient used above give \(\alpha(t)=q_v^a\) for every simple
root \(\alpha\). Thus for the subspace \(D=\Lie R_u(P)\)
of \(\mathfrak h_i\) one has
\[
 \det\bigl(\Ad(\rho_i(s^a))|_D\bigr)
     =\prod_{\beta:\,\mathfrak h_{i,\beta}\subseteq D}\beta(t)
     =q_v^{a\sum_{\beta:\,\mathfrak h_{i,\beta}\subseteq D}
                             \operatorname{ht}(\beta)} .
\]
Indeed the unipotent component has determinant one and \(D\) is
a nonempty sum of positive root spaces. The right side is strictly
greater than one.

On the other hand \(D\) is stable under \(G_F\), since \(P\)
normalizes its unipotent radical. Its determinant character has
weight zero and is Hodge--Tate by the adjoint hypotheses. At the
place \(w\) above \(v\) specified by our decomposition group, let
\(f\) be the residue degree. Since \(s^a\in G_F\), \(f\mid a\) and
\(s^a\) differs from the \(a/f\)-th power of a lift of Frobenius
at \(w\) by an element of \(I_w\). Lemma~\ref{ar:char} forces
the absolute value to be one. This contradiction proves the claim.
\end{proof}

\subsection{Separation of adjoint eigenvalues}\label{ar:sep}

The use of a good Frobenius with separated root values in the
exceptional cases is illustrated by Zheng
\cite[\S6.2]{Zheng}. The next proof uses separation to produce
a normalizing torus. The torus need not be generated by the element
being tested.

\begin{proof}[Proof of Theorem~\ref{main:B}]\label{proof:loc6}
Fix \(i\) and let \(t\in J_i\) be the tested semisimple part,
which belongs to the algebraic subgroup by Jordan decomposition.
Choose a maximal torus \(T\subset H_i\) containing \(t\).
The \(\Ad(t)\)-eigenspaces in \(\mathfrak h_i\) are
\(\Lie T\) and the individual root spaces by the separation
assumption. The subspace \(\Lie J_i^\circ\) is stable under
\(\Ad(t)\) by normality. The spectral projections are polynomials
in \(\Ad(t)\), hence this subspace is the sum of a subspace of
\(\Lie T\) and some of the root spaces. It is therefore stable
under all of \(T\). In characteristic zero connected closed
subgroups with the same Lie algebra coincide, since their
intersection has that Lie algebra and is smooth. This proves that
\(T\) normalizes \(J_i^\circ\).

The product \(TJ_i^\circ\) is a connected closed subgroup, being
the image of a semidirect product. It contains a maximal torus
and, by the local hypothesis, a regular unipotent. If proper, it is
parabolic by Fulman and Guralnick \cite[Theorem~2.3(a)]{FG}.
Indeed, choose a Borel of the product containing the unipotent
one-parameter subgroup, then a maximal torus of this Borel. It
has full rank, hence is maximal in \(H_i\). Extend the Borel to
a Borel of \(H_i\). For this torus and larger Borel, the logarithm
has nonzero projection on each simple root space by regularity.
The Lie algebra of the smaller Borel contains the logarithm and
is stable under the torus. It contains each simple root space,
then all positive root spaces by brackets in characteristic zero.
Thus the two Borels agree. This would contradict Lemma~\ref{ar:par}.
Hence \(TJ_i^\circ=H_i\). Its quotient by \(J_i^\circ\) is
abelian, and \(H_i\) is perfect, so \(J_i^\circ=H_i\).
This step imposes no reductivity condition on the original image.

Let \(\mathfrak a\) be the image of \(\Lie G^\circ\) in
\(\bigoplus_i\mathfrak h_i\). Each projection is surjective since
the image of \(G^\circ\) has finite index in \(J_i=H_i\).
The solvable radical maps to a solvable ideal in every factor
and therefore vanishes. In the resulting direct sum of simple
ideals of \(\mathfrak a\), each coordinate receives exactly one
nonzero ideal, mapping isomorphically to that coordinate. Indeed
the images are commuting ideals and the coordinate is simple.
If two positions receive the same ideal then their projection
is the graph of a Lie isomorphism \(b:\mathfrak h_i\to\mathfrak h_j\).
The adjoint groups are then isomorphic, since \(b\) conjugates
their groups of inner automorphisms. The graph is preserved by
\emph{every} element of the image, by normality of \(G^\circ\)
and the componentwise action of \(H\) on its adjoint factors.
Consequently for all \(\gamma\in G_K\),
\[
 b\,\Ad(\rho_i(\gamma))=\Ad(\rho_j(\gamma))\,b .
\]
The pair test excludes this. Thus \(\mathfrak a\) is the full
direct sum. Taking brackets removes the central part of \(\Lie H\)
and yields \([\Lie G^\circ,\Lie G^\circ]=\Lie H^{\rm der}\).
This gives \(H^{\rm der}\subseteq G^\circ\). If the projection to
the torus is dense, its algebraic image is the whole torus and
the connected image still has finite index there. It is therefore
surjective, giving \(G^\circ=H\). This proves
Theorem~\ref{main:B}, including the case of an empty adjoint product.
\end{proof}

The use of one unramified place of purity for each adjoint representation is intentional. Indeed in Lemma~\ref{ar:char} finiteness of the coefficient-field roots of unity kills all inertia images away from $\ell$ by a single power, even without an a priori finite ramification set. Only one place is needed to force $\bar a=0$. Its Frobenius eigenvalues remain pure after every finite extension by taking powers. This also applies to the single-block argument below.
\subsection{A single block and a transvection}

For symplectic representations, two distinct local Jordan types
can replace the spectral test.

\begin{lem}[Single block]\label{ar:block}
Let \(V\) be a continuous representation of \(G_K\) of dimension
\(d\ge2\) over a finite extension of \(\Q_\ell\), Hodge--Tate
above \(\ell\), unramified and pure of integral weight \(m\)
at some place away from \(\ell\). At \(v\nmid\ell\) assume an inertia element
acts by a single unipotent block with logarithm \(N\) and a lift
\(s\) of arithmetic Frobenius acts by \(S\) with
\(SNS^{-1}=q_vN\). Then
\[
 V|_{G_F}\text{ is absolutely irreducible for every finite }F/K.
\]
\end{lem}
\begin{proof}\label{proof:loc7}
Enlarge \(F\) to a finite Galois extension. If a stable subspace
\(W\) of dimension \(0<r<d\) exists over the algebraic closure,
it is defined over a finite coefficient extension. A positive
power of the chosen inertia element belongs to \(G_F\). Taking
logarithms makes \(W\) stable under \(N\). A single nilpotent
block is a cyclic module over \(k[X]/(X^d)\) for the coefficient
field \(k\), so its unique stable \(r\)-space is \(\ker N^r\).
Choose \(a>0\) with \(s^a\in G_F\). On the successive lines of
the kernel flag write \(\lambda_j\) for the scalar of \(S^a\),
numbered in increasing kernel dimension \(1\le j\le d\).
The isomorphisms induced by \(N\) give
\(\lambda_{j-1}=q_v^a\lambda_j\) for \(2\le j\le d\).
Consequently $\lambda_j=q_v^{a(d-j)}\lambda_d$ and
\[
 \det(S^a|_{\ker N^r})=\prod_{j=1}^r\lambda_j
    =\lambda_d^r q_v^{a(rd-r(r+1)/2)} .
\]
Using the same formula with $r=d$ eliminates $\lambda_d$ and gives
\[
 \frac{\det(S^a|_W)^d}{\det(S^a|_V)^r}
 =q_v^{\,a d r(d-r)/2}.
\]
The left side is the value of a Hodge--Tate character of \(G_F\)
of weight \(d r m-r d m=0\). Lemma~\ref{ar:char} gives absolute
value one, using the residue-degree calculation in
Lemma~\ref{ar:par}. The right side is larger than one.
\end{proof}

\begin{lem}[Symplectic transvection]\label{ar:tr}
Over an algebraically closed field of characteristic zero let a
connected algebraic subgroup \(J\) of the symplectic similitudes of
\((V,\langle\ ,\ \rangle)\) act irreducibly and contain a symplectic
transvection. Then
\[
                         J^{\rm der}=\Sp(V).
\]
\end{lem}
\begin{proof}\label{proof:loc8}
For a nonzero \(x\in V\), set \(D_x(v)=\langle v,x\rangle x\).
The logarithm of the transvection is a nonzero multiple of some
\(D_x\). Indeed the rank-one perturbation has image a line \(kx\)
and preservation of the form makes its defining covector
proportional to \(\langle\,\cdot\,,x\rangle\).
By the one-parameter subgroup argument \(D_x\in\Lie J\).
Conjugation gives \(D_y\in\Lie J\) for every \(y\in Jx\), since
the multiplier only contributes a nonzero scalar. The orbit spans
\(V\) by irreducibility and is an irreducible variety by
connectedness. For \(y,z\) on this orbit the bracket is
\[
 [D_y,D_z](v)=\langle z,y\rangle
       \bigl(\langle v,z\rangle y+\langle v,y\rangle z\bigr).
\]
Pairs with nonzero pairing are dense in the product of the orbit
with itself, since the orbit spans \(V\). Hence the endomorphism
in parentheses lies in the closed linear space \(\Lie J\) for
all pairs, then for all \(y,z\in V\) by bilinearity. These operators
span \(\mathfrak{sp}(V)\) because pairing the output with another
variable identifies that Lie algebra with symmetric bilinear forms.
The similitude quotient is abelian and \(\Sp(V)\) is perfect,
giving the assertion.
\end{proof}

\begin{cor}[Symplectic invariant tensors]\label{alg:sp}
For independent symplectic spaces \(V_i\) in characteristic zero
and integers \(a_i\ge0\), the space
\[
          \left(\bigotimes_i V_i^{\otimes a_i}\right)^{
                                      \prod_i\Sp(V_i)}
\]
vanishes if any \(a_i\) is odd. Otherwise it is spanned by placing
the inverse forms in pairs of positions of each label, in all
possible matchings. The empty matching gives the unit.
\end{cor}
\begin{proof}\label{proof:loc9}
Take invariants one factor at a time. The action of \(-I\)
settles odd degree. In even degree the first fundamental theorem
in the multilinear formulation of Lehrer and Zhang
\cite[Theorems~4.1 and 4.8]{LZ}
spans the invariant functionals by products of pairings. Identifying
the space with its dual by the form gives the asserted inverse
tensors. This is a spanning statement in every length. When the
forms take values in Tate lines, the inverse tensors are used with
the compensating twists as in Section~\ref{alg:geo}.
\end{proof}

\section{Common cycles, comparison and descent}\label{ar:transfer}
Let $K\subset\C$ be finitely generated of characteristic zero. Choose an algebraic closure inside $\C$, a Betti marking, and comparison with geometric \'etale cohomology. Work over a finite extension defining the algebraic projectors.
Fix a mixed word $T$ of even weight with its prescribed twist.
Let $R$ be the rational Hodge group on the sum of the letters and
$A\subset T$ the rational span of projected geometric algebraic
classes. Write $\rho_{a,\ell}$ for the action on the untwisted
$\ell$-adic letter with label $a$. Define
\[
 \widetilde G_{K,\ell}
 =\{(\sigma,u)\in G_K\times\overline{\Q}_\ell^\times:
                  u^2=\chi_\ell(\sigma)\},\qquad
 \widetilde\rho_\ell(\sigma,u)
          =(u^{d_a}\rho_{a,\ell}(\sigma))_a .
\]
Let $G_\ell$ be the Zariski closure of this normalized image.
The values of $u$ lie in a fixed finite extension of $\Q_\ell$ since
$\Q_\ell^\times/(\Q_\ell^\times)^2$ is finite. Thus the group of
pairs is compact and maps onto $G_K$ with kernel of order two.
On $T$ the kernel acts trivially. A finite extension of $K$ preserves
$G_\ell^\circ$ because the image of a finite-index subgroup has
closure of finite index. We use the usual comparison of cycle classes, with the Tate bases identified compatibly. A choice of roots of unity gives a trivialization of the Tate line for coordinates only.

\begin{prop}[The two upper bounds]\label{ar:common}
In $T\otimes\overline{\Q}_\ell$ one has
\[
 A\otimes\overline{\Q}_\ell\subseteq
 (T^R\otimes\overline{\Q}_\ell)\cap (T\otimes\overline{\Q}_\ell)^{G_\ell^\circ}.
\]
Hence equality of the two dimensions on the right makes rational Hodge surjectivity equivalent to potential Tate surjectivity on this word. Alternatively, if $G_\ell^\circ\supseteq R_{\overline{\Q}_\ell}$, Hodge surjectivity implies potential Tate surjectivity. Under the reverse containment potential Tate surjectivity implies Hodge surjectivity. Whenever either argument gives both, a common basis of cycle classes suffices.
\end{prop}
\begin{proof}\label{proof:loc10}
Every complex algebraic class is represented over $\bar K$. For an integral representative take its point on the Hilbert scheme of a projective embedding over $\bar K$. Stratify the reduced scheme by smooth connected locally closed strata by successive removal of smooth opens. The relevant stratum stays connected over $\C$ and has a $\bar K$-point. Restrict the universal flat family to it. Its class restricts to the two fibre classes by compatibility with regular pullback \cite[Chapters~10 and 19]{cvFulton}, and the two fibre inclusions are homotopic since a smooth connected complex variety is path connected. Apply the algebraic projectors afterwards. Conversely every geometric cycle contributes a Hodge class and is defined over a finite extension. Thus its arithmetic orbit is finite.

A finite orbit remains finite on taking Zariski closure, so the identity component fixes its elements. Conversely that component has finite index and the stabilizer in the profinite group of a vector with finite orbit is open by continuity. For a fixed prime and list the preimage of the identity component in the group of pairs $(\sigma,u)$ is open of finite index. Its projection onto Galois has the same properties and fixes every potential vector on every even word at once. Here one uses the compact group of both square-root choices; the sign disappears. Write $h=\dim T^R$, $t=\dim(T\otimes\overline{\Q}_\ell)^{G_\ell^\circ}$
and $a=\dim_\Q A$. The containment gives $a\le\min(h,t)$.
The two surjectivities mean $a=h$ and $a=t$ respectively, so
$h=t$ makes them equivalent. If $G_\ell^\circ$ contains
$R_{\overline{\Q}_\ell}$, then $a\le t\le h$, and $a=h$ forces both
equalities. The reverse inclusion gives $a\le h\le t$ and the other
implication.
\end{proof}

For a list of given cycles, comparison transports the actual columns, not just their ranks. If their stabilizer equals $R$ and has closed orbit, Theorem~\ref{main:A} supplies Hodge surjectivity. If their stabilizer is connected and the hypotheses of Theorem~\ref{main:B} hold in it after passage to a common field of definition with the torus condition, then the potential Tate spaces are precisely its invariants. To apply this assertion the normalized group must lie in the proposed group. This follows from the individual cycle equations over the field of definition. In applying arithmetic criteria to an adjoint quotient one can use the original Galois homomorphism whenever the sign ambiguity maps to the identity, as it does for a central parity operator. For a torus test use the full group of pairs or restrict to an open subgroup with a continuous multiplicative square root near one. Explicitly, restrict to $\chi_\ell(\sigma)\in1+\ell^b\Z_\ell$,
with $b=1$ for odd $\ell$ and $b=3$ for $\ell=2$. Then
\[
        u(\sigma)=\exp\bigl(\tfrac12\log\chi_\ell(\sigma)\bigr)
\]
converges and is multiplicative by the logarithm and exponential
identities. The graph has finite index in the group of pairs, so
the identity components of their Zariski closures agree. This gives
the genuine homomorphism required in Theorem~\ref{main:B}.

For disconnected stabilizers a full-stabilizer calculation alone may miss invariants of the identity component. For example the volume in $\Lambda^r$ of the standard orthogonal module changes sign under a reflection. One must have cycles for the connected invariants first, or make the comparison only for the full group. For fixed assertions we require the target and its labelled summands to be $G_K$-stable, for example by projectors defined over $K$. For a projector defined only over an extension one works there or in the sum of the conjugate spaces. Let $X$ be the target product and $\pi:X_{K'}\to X$ the projection
for a finite Galois extension $K'/K$ defining potential generators.
For a cycle $Z$ over $K'$ finite flat base change yields
\[
 \operatorname{cl}\left(\pi^*\frac{\pi_*Z}{[K':K]}\right)
     =\frac{1}{[K':K]}\sum_{\gamma\in\Gal(K'/K)}
          \gamma\,\operatorname{cl}(Z).
\]
Indeed $X_{K'}\times_X X_{K'}$ is a disjoint union of copies of
$X_{K'}$ indexed by the automorphisms of $K'/K$. When using diagrams this trace is taken after each complete diagram has been formed. Averaging a sign vector first kills it, while its tensor square can be invariant. The resulting classes are the Galois averages, which span the base-field invariants because averaging fixes the latter. If a finite list generates by diagrams simultaneously at all primes, one field defining its cycles and structural maps suffices for every diagram at every such prime. This conclusion is stronger than choosing a connectedness field at a fixed prime.

With $A_i,B_j$ complementary cycles of equal list size, $\det(\deg A_iB_j)\ne0$ gives a common lower bound by pairing in every realization. A certified subgroup acting on the same space gives an upper bound by its invariants. For two operators in one marking one computes the kernel of the stacked maps $g_i-1$. Separate characteristic polynomials do not determine it: on a plane take two copies of $\operatorname{diag}(1,2)$ or interchange its entries in the second copy. The dimensions are one and zero. Local group recognition in Theorem~\ref{main:B} avoids any artificial identification of eigenbases.

Algebraic de Rham classes map to the Betti classes over $\C$ with the usual twist and lie in the indicated filtration. At good reduction, smooth proper base change identifies the geometric generic and special \'etale spaces for $\ell$ away from the residue characteristic. Closures of global cycles over a discrete valuation ring give their specializations. None of these comparisons implies that a special cycle lifts, that a filtered vector is rational, or that invariants at one prime are automatically invariant at another.

\subsection{Recovering the connected group in shorter words}\label{rec:sec}

The stabilizer test in \cite[Corollaries~4.6--4.7 and Theorem~10.1]{Series09}
uses generation on disjoint blocks. For the identity component we can
combine the fourth moment argument of Section~\ref{alg:geo} with the
determinant method of \cite[proofs of Theorems~7.2 and~11.1]{Series09}.
We use circle or local Hodge--Tate weights in place of Frobenius
valuations. The linear equations need only recover a Lie algebra.
For comparison, Goel \cite[Theorem~3.3]{recGoel} considers the full
Mumford--Tate group on abelian homology via projectors onto equations
of bounded degree. The argument here concerns the Hodge circle and
normalized arithmetic actions and uses no period conjecture.

Let $V=\bigoplus_a V_a$ be the sum of the pure letters, put
$b=\dim V>0$ and $h=\max(1,\max_a d_a)$, and set
\[
                 L_0=\max\{4,b^b h^{b-1}\}.
\]
Use the letters of Theorem~\ref{main:rec}. For the application to cycle diagrams retain the algebraic projectors of Section~\ref{alg:geo}. Take $G=R_{\C}$ in the Betti case or $G=G_\ell^\circ$ over
$\overline{\Q}_\ell$ in the arithmetic case. In the latter case we
assume a number field and reductivity of $G_\ell^\circ$. All
stabilizers below are taken after the indicated scalar extension.

\begin{thm}[Recognition of the connected group]\label{rec:connected}
Let $S_q$ be the pointwise stabilizer in $L$ of $T^G$ in every
mixed word $T$ of even signed weight and length at most $q$. Then
\[
                              S_{L_0}^\circ=G.
\]
For a smaller bound, take the distinct irreducible constituents of
$V$ for $G$, omit the self-dual ones, and keep one representative
of each remaining type up to duality. If the retained list has $s>0$
members of total dimension $b_0$, one may replace $L_0$ by
$\max\{4,b_0^s h^{s-1}\}$. If $s=0$, length four suffices.
\end{thm}

\begin{proof}\label{proof:rec-connected}
In odd signed weight there are no fixed vectors. For $R$ this follows
from the sign of the Hodge circle at $-1$. For $G_\ell^\circ$, pass
to a finite extension on which the normalized action using a
multiplicative square root as above has connected closure
$G_\ell^\circ$. Indeed the inverse image of the identity component
has finite index and is open, and a finite-index subgroup of a dense
subgroup of a connected algebraic group remains dense. A fixed
vector of signed weight $w$ spans, before normalization, a line of
character $u(\sigma)^{-w}$, where $u(\sigma)^2=\chi_\ell(\sigma)$.
The line is Hodge--Tate as a subobject of a mixed tensor of smooth
projective cohomology \cite[Corollary~1.8]{dwHT}. With the convention
that $\chi_\ell$ has weight $-1$, its square has weight $w$.
This must be even since weights of Hodge--Tate lines are integers.
A finite coefficient extension suffices to define the line.

\smallskip\noindent
\emph{The fourth moment.}
Write $E=\End V$ and $\mathfrak g=\Lie G$. Every $S_q$ for $q\ge4$
fixes $E^G$ and $\End_G E$ pointwise. In fact both tensor spaces
split into labelled words of length two or four, and the odd parts
have just been excluded. The group $G$ is connected reductive,
by polarizability in the Hodge case and by hypothesis otherwise.
Choose a $G$-equivariant projection $P:E\to\mathfrak g$ and view it
as a member of $\End_G E$. For $X\in\Lie S_q$, differentiating
equivariance gives $[X,P(Z)]=P([X,Z])$ for $Z\in E$. In particular
$[X,\mathfrak g]\subseteq\mathfrak g$. Put $Y=X-P(X)$.
Then $[Y,\mathfrak g]$ lies in $\mathfrak g$ and in $\ker P$,
the latter because $\ker P$ is a $G$-submodule. Hence $Y$ commutes
with $\mathfrak g$, and therefore with $G$ by connectedness. Both
$X$ and $P(X)$ commute with $E^G$, so $Y$ belongs to the centre of
$E^G$. In the isotypic decomposition
$V=\bigoplus_W W\otimes M_W$ we have
$E^G=\bigoplus_W\End M_W$ by Schur's lemma. Thus $Y$ acts by a
scalar $y_W$ on each entire isotypic summand. This version of the
fourth moment argument \cite[Theorem~16]{ZZ} requires no reductivity
assumption on $S_q$.

If $W$ and $W^\vee$ both occur, the invariant coevaluation tensor
in their chosen copies forces $y_W+y_{W^\vee}=0$, since
$Y\in\Lie S_q$ and $G\subseteq S_q$. For a self-dual $W$ the same
argument gives $2y_W=0$. Each copy can be chosen in a single letter
by complete reducibility. This finishes the case $s=0$.

\smallskip\noindent
\emph{Central characters.}
Write $W_i\subset V_{a(i)}$ for the retained copies, $e_i=\dim W_i$
and $\delta_i=\det W_i$. We construct an integer matrix $A$ with
$s$ columns such that
\begin{equation}\label{rec:kernel}
 |A_{ji}|\le e_i h,\qquad
 Ac=0\quad\Longleftrightarrow\quad
       \prod_i\delta_i^{c_i}=1\ \text{on }G
       \qquad(c\in\Z^s).
\end{equation}
In the Hodge case use the exponents of the $\delta_i$ on all
$\operatorname{Aut}(\C/\Q)$-conjugates of the complexified Hodge
circle, keeping a rational row basis. These conjugates generate a
Zariski dense subgroup as shown in Section~\ref{alg:geo}. On each
letter all conjugates have the same multiset of integer exponents.
They have absolute value at most $d_a$ by effectivity. Their sums
on $W_i$ give the asserted bound.

In the arithmetic case work over a finite coefficient field $E_0$
defining the copies and enlarge the number field as above. Since
normalization acts on each letter by a scalar, $W_i$ is stable also
for the untwisted action. Write $\psi_i$ for its untwisted
determinant. The square of the normalized determinant is
\[
                       \psi_i^2\chi_\ell^{e_i d_{a(i)}}.
\]
Use its Hodge--Tate weights as column $i$, with rows indexed by all
places over $\ell$ and all coefficient embeddings. More explicitly,
one may first enlarge each local base to contain the normal closure
of $E_0$ and decompose $\C_\ell\otimes_{\Q_\ell} E_0$ into its
embedding factors, where $\C_\ell$ is the completed algebraic
closure. Each factor is now stable. In each factor the weight is
$2\sum_{k=1}^{e_i}p_k-e_i d_{a(i)}$ with
$0\le p_k\le d_{a(i)}$ by Hodge--Tate comparison
\cite[Corollary~1.8]{dwHT}. This proves the bound.

If $Ac=0$, the product of the squared characters with exponents
$c_i$, viewed by restriction of scalars, is Hodge--Tate of weight
zero at every place over $\ell$ after those finite local extensions.
Sen's theorem \cite[Corollary~1]{binSen} gives finite inertia there,
and finite index gives the same over the original completions.
At the remaining finite places inertia has finite image by the
local unit argument of Lemma~\ref{ar:char}. These images lie in
the finite group of roots of unity in $E_0$. A common power of the
character is therefore everywhere unramified at finite places and
has finite image by global reciprocity and finiteness of the narrow
class group \cite{arCFT}. The original product of normalized
determinants also has finite image. Density and connectedness make
it trivial on $G$. The converse follows by taking the weights of
the trivial character. This proves \eqref{rec:kernel}.

\smallskip\noindent
\emph{Short equations.}
Let $r=\rk A$. For $r<s$, choose $r$ independent rows and $r$
pivot columns on which they give an invertible minor. Adjoin each
remaining column in turn. The signed maximal minors on these $r+1$
columns give an integral relation $c$, extended by zero elsewhere.
These relations span the rational kernel since the entry at the
adjoined column is the same nonzero minor up to sign and the other
nonpivot entries vanish. For $r=0$ take the coordinate vectors.
If $I$ is the selected set of $r+1$ columns, the determinant
expansion and arithmetic--geometric mean inequality give
\[
 \sum_i e_i|c_i|
 \le (r+1)!\,h^r\prod_{i\in I}e_i
 \le b_0^{r+1}h^r\le b_0^s h^{s-1}\le b^b h^{b-1}.
\]
Indeed $(r+1)!\le(r+1)^{r+1}$ and $\sum_{i\in I}e_i\le b_0$.
For $r=s$ there are no equations. Realize each positive occurrence
of $\delta_i$ by the alternating line in $W_i^{\otimes e_i}$ and
each negative occurrence by its dual, embedded using a $G$-stable
complement. By \eqref{rec:kernel} the resulting tensor line consists
of fixed vectors, hence has even signed weight. The length bound
places it among the tests. Differentiation gives
\[
                            \sum_i c_i e_i y_{W_i}=0 .
\]

The image of $G$ under $(\delta_i)_i$ is a connected subtorus.
Its character relations are exactly the integral kernel in
\eqref{rec:kernel}, so its Lie algebra is cut out by the rational
basis just found. Indeed a subtorus splits into coordinate directions
after an integral change of character basis. Thus $(e_i y_{W_i})_i$
is the differential image of some $Z\in\mathfrak g$, which we can
take central since characters kill the derived group. The scalar
of $Z$ on $W_i$ is its trace divided by $e_i$, hence $y_{W_i}$.
The relations for duals and self-dual types apply also to $Z$, so
$Y=Z$ on $V$. We obtain $X\in\mathfrak g$. The opposite inclusion
comes from $G\subseteq S_q$, and equality of Lie algebras gives
equality of identity components in characteristic zero. This proves Theorem~\ref{main:rec}.
\end{proof}

\begin{cor}[A common test for specified cycles]\label{rec:cycles}
Assume the arithmetic hypotheses of Theorem~\ref{rec:connected}.
If the Hodge and potential Tate spaces agree under comparison in
the even mixed words through $L_0$, then
\[
                       R_{\overline{\Q}_\ell}=G_\ell^\circ .
\]
It suffices in these words to have equal dimensions and cycle
surjectivity on either side. In all lengths the two surjectivities
are then equivalent word by word.

For a list of geometric algebraic seeds as in Section~\ref{alg:geo} with connected
stabilizer $H$, it suffices that the diagrams span the
Hodge spaces through $L_0$ and that the potential Tate dimensions
there equal the Hodge dimensions. Then $H=R$ and the diagrams
span both spaces in all lengths, with at most $(B-1)n$ seed copies
per summand in length $n$.
The Hodge assertion alone, including the seed bound, requires only
the Betti hypotheses, connected stabilizer and short Hodge spanning.
\end{cor}
\begin{proof}\label{proof:rec-cycles}
Equality of the short spaces gives identical pointwise stabilizers. Their identity components agree by
Theorem~\ref{rec:connected}, which commutes with extension of
algebraically closed fields since the defining spaces are kernels
of linear maps and the identity component is geometrically connected. Proposition~\ref{ar:common} gives both the stated
sufficient condition and the equivalence on long words. In the
seed assertion $R\subseteq H\subseteq S_{L_0}$ since every element
fixing the seeds fixes each diagram. Connectedness forces $H=R$.
Each letter has a rational polarization. Its bilinear form and its
inverse, with twists understood, are Hodge tensors in mixed words
of length two, so both belong to the diagram spaces by assumption.
Proposition~\ref{alg:pol} therefore gives closedness of the orbit.
Theorem~\ref{main:A} gives the Hodge claim without arithmetic input.
Group equality then gives the potential Tate assertion.
\end{proof}

The length refinement of Theorem~\ref{rec:connected} can in fact
be computed on the Hodge side alone in Corollary~\ref{rec:cycles}.
To see this, use the refined Hodge length in the hypotheses.
It is at least four, so in particular the invariant spaces in
$\End V$ and $V\otimes V$ agree in the two realizations after
comparison. Here the odd components vanish as in the proof of
Theorem~\ref{rec:connected}. In the common commutant choose a
complete orthogonal family of primitive idempotents. Their images
are irreducible for each group, since a proper submodule would
split and give a decomposition of the idempotent. Two such images
are isomorphic precisely when the corresponding corner of the
commutant is nonzero. They are dual precisely when applying their
two idempotents to $(V\otimes V)^G$ gives a nonzero image.
Consequently the dimensions, multiplicities and dualities match,
hence so do $s$ and, when $s>0$, $b_0$. The same refined length
therefore works for both groups. In particular the test through
length four applies as soon as all irreducible Hodge constituents
over an algebraic closure are self-dual.

For full cohomology, $d_a\le 2(b-1)$ by the nonzero powers of an
ample class. Thus $\log L_0=O(b\log(b+1))$. For projected letters
the degree dependence can be refined on the Hodge side by using the
largest absolute circle exponent, with a lower bound of one, since
this is the only bound used in \eqref{rec:kernel}.

For example, the standard representation of $\SO_m$ is self-dual
for $m\ge5$. For $m>4$, the stabilizer of its invariants through
length four still contains $\mathrm O_m$. Indeed for any four
or fewer vectors spanning a nondegenerate proper subspace, a
reflection on the orthogonal complement fixes the tuple. Composing
with that reflection replaces any isometry of determinant $-1$
by one of determinant one with the same action on the tuple.
Such tuples are dense, and dual positions are identified by the
form. The volume tensor in length $m$ distinguishes the groups.
This explains the identity component in the recognition theorem
and the separate connectedness assumption for cycle generation.
The bound controls recognition, leaving the construction of the
short spaces and generation on disjoint blocks as separate questions.

\section{Two local tests on monomial deformations}\label{dw:sec}

We apply the arithmetic criteria to explicit projected cohomology.
The distinction between geometric monodromy on a parameter curve
and the image at one algebraic point matters throughout this section.

Let \(n\ge3\) be odd, let \(w_1,\ldots,w_n\) be pairwise coprime
positive integers with \(d=\sum_i w_i\) and \(w_i\mid d\) for all \(i\),
and put \(m=n-2\). Over a number field \(K\), take \(t\in K\) with
\(t^d\ne1\). In ordinary projective space consider
\[
 X_t\subset\PP^{n-1},\qquad
 \sum_{i=1}^n w_i x_i^d=dt\prod_{i=1}^n x_i^{w_i},
 \qquad
 A=\ker\bigl(\mu_d^n\xrightarrow{\prod z_i^{w_i}}\mu_d\bigr)/\mu_d,
\]
with the denominator embedded diagonally. Write
\(V_\ell=H^m_{\mathrm{\acute et}}(X_{t,\bar K},\Q_\ell)^A\)
for invariants under geometric points. These are defined over \(K\)
since Galois permutes the automorphisms. The group $\mathcal G_\ell$
in this section is the Zariski closure of the \emph{untwisted}
representation on the indicated summand or direct sum. Its image
lies in symplectic similitudes. The normalization of
Section~\ref{ar:transfer} changes the action only by central scalars,
which cancel on adjoint representations.

\subsection{The correspondence and the two inertia operators}

The family is smooth and projective on the open \(t^d\ne1\) over
\(\Z[1/d]\), as in Katz \cite[Lemma~2.1]{dwKatz}.
Indeed, at a point on a coordinate hyperplane differentiation in a
nonzero coordinate gives a nonzero derivative. On the torus a singular
point would give \(x_i^d=t\prod_j x_j^{w_j}\) for all \(i\). Taking the
product of the \(w_i\)-th powers gives \(t^d=1\).
For \(h=c_1(\mathcal O_{X_t}(1))\), set
\begin{equation}\label{dw:projector}
 \Pi_t=\frac{1}{|A|}\sum_{a\in A(\bar K)}[\Gamma_a]
       -\frac{1}{d}\sum_{j=0}^{m} h^{m-j}\times h^j
 \quad\in\CH^{m}(X_t\times X_t)_{\Q}.
\end{equation}
One may take the trace of the first sum from a splitting field and
divide by its degree. Since \(\deg h^m=d\), the second sum with its
coefficient consists of mutually orthogonal projectors onto the
hyperplane powers. These are fixed on either side by the averaging
projector. Weak Lefschetz and duality give just the hyperplane powers
outside the odd middle degree, so \(\Pi_t\) projects exactly onto
\(V_\ell\). Its transpose is itself, since inversion permutes \(A\)
and \(j\mapsto m-j\) permutes the second sum. Thus the cup pairing
restricted to the image is nondegenerate, alternating, and valued in
\(\Q_\ell(-m)\). Under the identification by this pairing the inverse
tensor is represented by the projected diagonal
\((\Pi_t\otimes\Pi_t)_*[\Delta_{X_t}]\), with the order of its two
slots fixed by the diagonal convention.

Katz \cite[Corollary~8.5, proof of Theorem~8.6 and Lemma~8.8]{dwKatz}
identifies the invariant primitive variation and its local monodromies.
In odd middle degree it is the entire summand in question. The conditions
on the \(w_i\) are precisely condition (2) in his Lemma~8.8. Its
rank is \(n-1\) and the monodromy at infinity has one unipotent
Jordan block. At \(1\) the irreducible hypergeometric system has a
pseudoreflection, unchanged in local type on pullback by the \(d\)-th
power map which is \'etale there. Its determinant is one by the
alternating form. A rank-one perturbation \(I+uv^{\mathsf t}\) of
determinant one has \(v^{\mathsf t}u=0\), hence is a transvection.
These statements on the complex curve give the same Jordan types on
geometric inertia in characteristic zero by comparison with the
\'etale local system. For the ordinary Dwork pencil compare also
A'Campo \cite[Propositions~2.1.4 and 2.5.7]{dwAC}.
Here \(n\) is the number of variables, which controls the parity
of the cohomology even when \(d\) is even. For instance, if
$U=I+uv^{\mathsf t}$ is the pseudoreflection at $1$, then
$(U-I)^2=u(v^{\mathsf t}u)v^{\mathsf t}=0$ and $U\ne I$.
Its logarithm has rank one.

\begin{lem}[Specialization of the meridians]\label{dw:local}
Let \(v\) have residue characteristic \(p\nmid d\ell\).
For the representation at \(t\) the following are sufficient local tests.
\[
\begin{array}{ll}
 v(t)<0 & \text{inertia contains a single unipotent block of size }n-1,\\
 v(t-1)>0 & \text{inertia contains a transvection},\\
 v(t)\ge0,\ v(t^d-1)=0 & \text{inertia acts trivially}.
\end{array}
\]
In the first two cases the inertia image is procyclic unipotent.
\end{lem}
\begin{proof}\label{proof:loc11}
The last case follows by smooth proper base change. In the first
two cases use respectively \(z=1/t\) and \(z=t-1\) as coordinates
on the parameter line near its indicated boundary section. Work
over the strict henselization \(R\) of the local ring of this line
over \(\mathcal O_{K_v}\) at the closed point \(z=0\). Its regular
parameters are a uniformizer \(\pi\) and \(z\). The sheaf is lisse on
\(\operatorname{Spec}R[1/z]\). Indeed there are no other horizontal
punctures through this point since \(p\nmid d\). Smooth proper base
change is used only on this complement.

Choose an invariant lattice and pass to a finite quotient modulo
\(\ell^j\). The order \(a\) of the horizontal inertia image is an
\(\ell\)-power. In fact for its unipotent generator \(U\) the powers
\(U^s=\sum_k\binom{s}{k}(U-I)^k\) extend continuously to \(s\in\Z_\ell\),
with only finitely many summands. The cover \(y^a=z\) kills this
ramification at the generic point of \(z=0\) by tame ramification
theory. The new local ring is regular with parameters \(\pi,y\),
finite local over \(R\) and strictly henselian. Over the complement
of \(y=0\) the finite local system was already \'etale. Purity of the
branch locus applied to the normalization therefore trivializes the
pulled-back cover on this ring. Here the local rings are excellent,
so normalization in the finite extension is finite. See
\cite[\S\S 15.116, 58.21 and 58.31]{dwStacks}.
Thus the action factors through the cyclic cover, with a generator
acting by \(U\) up to choice of generator and marking.

On the strict local trait of the section write \(z=\pi^e b\)
with \(e>0\) and \(b\) a unit. The unit has an \(a\)-th root there
by Hensel's lemma, and \(Y^a-\pi\) is Eisenstein. Inertia therefore
maps onto the subgroup of \(e\)-th powers of \(\mu_a\). These
descriptions are compatible using a system of roots of \(\pi\)
and of the local coordinate \(z\) through all \(\ell\)-power
levels. Equivalently the local system factors through the inverse
limit of these Kummer groups since every lattice quotient does.
Hence a generator acts up to conjugacy by \(U^{e b'}\) for
\(b'\in\Z_\ell^\times\). Its logarithm is \(e b'\log U\).
This scalar is nonzero in \(\Q_\ell\), even if \(\ell\mid e\).
For every $r\ge1$ we have
$\ker((e b'\log U)^r)=\ker((\log U)^r)$, proving preservation of all
block sizes. Finally, write $\tau$ for the selected tame generator,
$s$ for an arithmetic Frobenius lift and $\rho$ for the specialized
representation. Conjugation on the tame quotient raises roots of
unity of order prime to $p$ to their $q_v$-th powers. Since the
action factors through this quotient,
\[
 \rho(s)\rho(\tau)\rho(s)^{-1}=\rho(\tau)^{q_v},
 \qquad
 \Ad(\rho(s))\log\rho(\tau)=q_v\log\rho(\tau).
\]
This supplies the scaling required in Lemmas~\ref{ar:par}
and~\ref{ar:block} at a pole.
\end{proof}

\subsection{Independent factors over arbitrary number fields}

Call a place a pole, a contact or a good place for a label if it
satisfies the first, second or third row of Lemma~\ref{dw:local},
respectively, imposing \(p\nmid d\) and leaving \(\ell\) free for now.

\begin{thm}[Products selected by local conditions]\label{dw:families}
Fix a number field $K$. For $1\le i\le a$, choose odd $n_i\ge3$,
pairwise coprime positive weights $w_{ij}$ for $1\le j\le n_i$,
and a parameter $t_i\in K$. Write $d_i=\sum_j w_{ij}$ and require
$w_{ij}\mid d_i$ for each $j$ and $t_i^{d_i}\ne1$. Let $V_{i,\ell}$
be the invariant summand defined at the start of
Section~\ref{dw:sec} for these data. Impose the following conditions.
\begin{enumerate}
\item Each label has poles in two different residue characteristics
and contacts in two different residue characteristics.
\item For each pair with \(n_i=n_j\), there are two places of
different residue characteristics where one label has a pole or
a contact and the other is good. The roles can change.
\end{enumerate}
For the untwisted Zariski closure $\mathcal G_\ell$ on
$\bigoplus_i V_{i,\ell}$, one has for every prime $\ell$
\[
 (\mathcal G_\ell^\circ)^{\mathrm{der}}=\prod_i\Sp(V_{i,\ell}).
\]
On every product of these projected factors, all potential rational
Tate classes are fixed over \(K\). They are spanned by exterior
products of the projected diagonals \eqref{dw:projector}, with
permutations of the slots.
\end{thm}
\begin{proof}\label{proof:loc12}
Fix \(\ell\) and discard places over it. Each required test survives.
At a good place $v\nmid\ell$, smooth proper base change and
Deligne's purity theorem \cite[Theorem~1.6]{dwPurity}
give weight $m_i=n_i-2$ for the full middle degree and therefore
for its projected summand. At places above $\ell$ the Hodge--Tate
comparison \cite[Theorem~1.6 and Corollary~1.8]{dwHT} gives
\[
 H^{m_i}_{\mathrm{\acute et}}(X_{\bar K_v},\Q_\ell)
       \otimes_{\Q_\ell}\C_\ell
   \simeq
 \bigoplus_{a+b=m_i} H^b(X_{K_v},\Omega^a_{X_{K_v}/K_v})
                          \otimes_{K_v}\C_\ell(-a),
\]
where $X$ denotes the selected fibre and $\C_\ell$ is the completed
algebraic closure of $K_v$. This property passes to the summand
by stability under subrepresentations. Lemma~\ref{dw:local} at a pole and the single-block
criterion \ref{ar:block} give absolute irreducibility on every finite
extension. The identity component projects irreducibly since a finite
extension places the image in it. At a contact the transvection
belongs to the connected image, since the Zariski closure of the
powers of a unipotent element in characteristic zero is connected.
By \ref{ar:tr} each projection contains its full symplectic group.

For completeness work over \(\overline{\Q}_\ell\). The Lie algebra
of the connected derived group surjects onto each symplectic Lie
algebra and is contained in their direct sum since multipliers are
characters. Its solvable radical maps to a solvable ideal in each
simple factor and so vanishes. Decompose it into simple ideals.
Each projection is an isomorphism on exactly one such ideal, as the
nonzero images are commuting ideals of the target. A common ideal
at two positions forces equal ranks and identifies the two projected
Lie algebras by a graph. At a separating place the two-position
inertia image has an element \((u,1)\), up to interchange, with
\(u\ne1\) unipotent. Its logarithm is in the projected connected Lie
algebra, and bracketing with an element projecting to a noncommuting
matrix gives a nonzero element supported in just the first position
of the projected derived algebra. This contradicts a graph.
Thus all ideals are distinct, proving the equality of connected groups
by dimensions, and descent gives the assertion over \(\Q_\ell\).

Write \(a_i\) for the numbers of occurrences of the labels. Put $w=\sum_i a_i m_i$. A Tate class requires $w$ even and
twist $w/2$. The multiplier of the $i$th representation is
$\chi_\ell^{-m_i}$, by equivariance of cup product. To see directly
that the derived subgroup still bounds potential invariants after
the twist, take the joint closure of the untwisted action and
$\chi_\ell$ in $\mathcal G_\ell\times\Gm$. Its connected derived
group projects onto $(\mathcal G_\ell^\circ)^{\rm der}$ and trivially
to $\Gm$. Every potential class is fixed by this connected derived
group. Its invariants vanish unless each $a_i$ is even, by the
independent central elements $-I$ in the symplectic factors.
The symplectic invariant theorem \ref{alg:sp} then spans them by
pairings on each label separately. Each pair uses twist \(m_i\)
and is realized over \(K\) by the projected diagonal. Their products
therefore span a space fixed by all of Galois, containing every
potential invariant. For the empty product use the unit.
\end{proof}

These local conditions have infinitely many solutions for every
prescribed finite list of weight systems. Choose pairwise distinct
residue characteristics prime to every \(d_i\) for the required
poles and contacts of each label. At places reserved for another
label prescribe reduction zero. The conditions are open and
nonempty in the local fields, so weak approximation applies. The
constraints do not force rationality over \(\Q\). For instance
\(w=(1,1,1,1,2)\) gives the sextic threefold
\[
 \sum_{j=1}^4 x_j^6+2x_5^6=6t x_1x_2x_3x_4x_5^2.
\]
The parameter \(466/143\) has poles at \(11,13\) and contacts at
\(17,19\), since \(466-143=17\cdot19\). Adding
\(17\cdot19\,b\) for any \(b\in\mathcal O_K\) preserves these
conditions. In this example the commutant on the rank-four summand
is scalar, although a single regular semisimple Frobenius with four
distinct eigenvalues has a four-dimensional commutant. The conclusion
concerns the displayed projector. Other characters of the diagonal
group may contribute additional classes on the full hypersurface.

\subsection{A second test from two small residue fields}

We can dispense with the contact condition in two ordinary Dwork
pencils. For comparison, Pineda Montoya
\cite[Theorem~A and Lemma~8.2]{dwPM} treats all smooth nonzero
rational parameters of the mirror quintic. The following independent
test also applies to nonrational parameters and to degree seven.

\begin{prop}\label{dw:spectral}
Take \(w_i=1\) and \(n=5\) or \(7\). Retain two poles of distinct
residue characteristics prime to \(n\). Assume \(t\) reduces to
\(2\) at two places with residue fields as follows.
\[
 n=5:\quad \F_3,\ \F_7,\qquad
 n=7:\quad \F_3,\ \F_5 .
\]
Then \((\mathcal G_\ell^\circ)^{\mathrm{der}}=\Sp(V_\ell)\) for every \(\ell\).
The conclusion on cycles in Theorem~\ref{dw:families} holds. Such
labels can also replace individual labels of that theorem, retaining
its pairwise separation assumption.
\end{prop}
\begin{proof}\label{proof:loc13}
Put $g=(n-1)/2$. We check the hypotheses of Theorem~\ref{main:B}
in the adjoint symplectic group. At a pole
away from \(\ell\), the single block is regular unipotent. Indeed
its centralizer in the full endomorphism space consists of polynomials
in its logarithm. The skew-adjoint polynomials are exactly the odd
ones modulo \(X^{2g}\), of dimension \(g=(n-1)/2\). The adjoint
representation is a subspace of \(\End(V_\ell)\), hence is pure
of weight zero at good places and Hodge--Tate above \(\ell\)
by the comparisons used in Theorem~\ref{dw:families}.

For the good place of residue characteristic \(p\ne\ell\) write \(F\)
for geometric Frobenius on \(V_\ell\) and \(Q=p^{n-2}\). In all four
rows below \(2^n\ne1\bmod p\). Put
\[
 N_q(b)=\#\{(y_1,\ldots,y_n)\in(\F_q^\times)^n:
                 \textstyle\prod y_i=1,\ \sum y_i=b\}.
\]
For \(q=p^j\), \(1\le j\le g\), we have \(\gcd(n,q-1)=1\).
Consequently
\begin{equation}\label{dw:trace}
 \operatorname{tr}(F^j)=N_q(0)-N_q(2n).
\end{equation}
Indeed Frobenius permutes the \(A\)-character spaces by multiplication
by \(q\) or its inverse according to convention. The character group
is killed by \(n\), so no nontrivial character is fixed. Thus on middle
cohomology the trace equals its invariant part. The trace formula
\cite[\S25]{dwMilne} gives the count of \(\PP^{n-2}(\F_q)\) minus
the trace, since \(m\) is odd. The Fermat fibre has exactly this
projective-space count by the coordinatewise \(n\)-th power
bijection. Its boundary agrees with that of the given fibre. On the
torus each projective point has a unique representative with product
one, again by the power bijection. Setting \(y_i=x_i^n\) proves
\eqref{dw:trace}.

Let \(c_0=1\) and write the characteristic polynomial in descending
order. For \(1\le i\le g\) its other coefficients satisfy
\[
 i c_i=-\sum_{j=1}^i c_{i-j}\operatorname{tr}(F^j),
 \qquad c_{g+i}=Q^i c_{g-i}.
\]
These are Newton's identities and reciprocity from the symplectic
similitude of multiplier \(Q\). Set
\[
 A(X)=\det(XI-\operatorname{Sym}^2 F)/(X-Q)^g .
\]
The numerator is integral by symmetry in the roots, and divisibility
follows from the \(g\) reciprocal pairs. The roots of \(A\) divided
by \(Q\) are the root values for the semisimple part in the adjoint
representation, since
\(\mathfrak{sp}(V_\ell)\simeq\operatorname{Sym}^2 V_\ell\otimes\nu^{-1}\)
as a similitude module, with \(\nu\) the multiplier.
Here are the integer traces, the first half of the coefficients and
the residue of \(A(Q)\) and rank of the Sylvester matrix of \(A,A'\)
over \(\F_{101}\).
\[
\begin{array}{ccrrcc}
 n&p &(\operatorname{tr} F^j)_{j=1}^g &(c_i)_{i=1}^g&A(Q)&
 \mathrm{rank}\\ \hline
 5&3&(-5,-65)&(5,45)&19&15\\
 5&7&(-10,-740)&(10,420)&9&15\\
 7&3&(-14,-350,3619)&(14,273,1701)&5&35\\
 7&5&(-14,1596,-226394)&(14,-700,64750)&24&35
\end{array}
\]
For an explicit way to verify the counts, start with
\(D_0(s,u)=[s=0,\ u=1]\) for \(s\in\F_q,\ u\in\F_q^\times\).
Appending one nonzero coordinate yields
\[
 D_{a+1}(s,u)=\sum_{x\ne0}D_a(s-x,u/x),
 \qquad N_q(b)=D_n(b,1).
\]
One can compute the numerator of \(A\) by Newton's identities again,
using \(((\operatorname{tr}F^j)^2+\operatorname{tr}F^{2j})/2\) for
the symmetric-square traces, or by forming the symmetric square of the
companion matrix. The scripts \texttt{dwork\_roots.py} and
\texttt{dwork\_crosscheck.py} implement both checks with independent
finite-field models. The degrees of \(A\) are \(8,18\), so the displayed
ranks are full. This proves squarefreeness and \(A(Q)\ne0\) in
characteristic zero, even when the coefficient prime is \(101\).
Thus Theorem~\ref{main:B} applies to the adjoint group. Surjectivity in the adjoint group gives
the full symplectic derived group since its Lie algebra maps
isomorphically to the adjoint Lie algebra. The pair and cycle
arguments are those of Theorem~\ref{dw:families}.
\end{proof}

For example \(t=391/143=2+105/143\) works over \(\Q\) for both
values of \(n\), with poles at \(11,13\). Over number fields with
the indicated degree-one places, adding \(105b\), \(b\in\mathcal O_K\),
preserves these pole and residue conditions. The criterion only
uses the indicated Frobenius polynomials and the local monodromy at
the poles. It requires no joint choice of eigenbases.

\section{A finite support criterion relative to a reductive quotient}\label{rel:sec}

We work over $\C$ with rational Betti cohomology. A letter $V_a$ is a
polarizable Hodge substructure of $H^{d_a}(X_a)$, with $X_a$ smooth
projective. Repetitions are allowed. A word $W$ is their tensor product
in a specified order, realized by the exterior product on $X_W$, of
degree $d(W)=\sum d_a$ with repetitions. The empty word is $\Q$ on
a point. Fix a further smooth projective variety $Y$ and write
$H=H^j(Y)$ for one nonzero degree at a time.

For a rational Hodge substructure $D\subset H^k(Z)$ let $M^cD$ be
the largest Hodge substructure with both indices at least $c$ and
put $N^cD=D\cap N^cH^k(Z)$, where $N^c$ denotes classes vanishing
off an algebraic subset of codimension at least $c$. A finite sum
of such classes uses the union of the supports. Both filtrations are
the whole space for $c\le0$.

\begin{lem}[Transport of supports]\label{rel:transport}
For smooth projective $Z,Z'$ and $\Gamma\in
\CH^{\dim Z+u}(Z\times Z')_{\Q}$ one has
\[
 \Gamma_* N^c H^k(Z)\subseteq N^{c+u} H^{k+2u}(Z'),
 \qquad N^cD\subseteq M^cD .
\]
To certify a subspace of $N^cH^k(Z)$ for $c\ge0$ it is necessary and
sufficient to contain it in a finite sum of images of correspondences
of degree $c$ from smooth projective sources, acting on degree $k-2c$.
\end{lem}
\begin{proof}\label{proof:loc14}
By Deligne's comparison in the smooth proper rational case
\cite[Theorem~2.1 and the discussion preceding it]{cvBO}, $N^c$
is a sum of proper pushforwards from smooth sources of dimension at most
$\dim Z-c$. Projective resolutions suffice here. If a source $T$ has
dimension $\dim Z-r$, $r\ge c$, the map raises both indices by $r$.
These images are Hodge substructures, which proves the inclusion after
intersection with $D$. Replacing $T$ by $T\times\PP^{r-c}$ and the
input by its exterior product with a point class gives the same
pushforward from dimension $\dim Z-c$. Only finitely many images are
needed by finite dimensionality. Conversely a correspondence of degree
$c$ into $Z$ has support of dimension $\dim Z-c$. Its projection to
$Z$ is closed of at most this dimension and the action restricts to
zero on the complement. This argument gives no bound of $k-2c$ on
the dimension of a source.

Composing a graph from dimension $\dim Z-r$ with $\Gamma$ yields
a class on $T\times Z'$ represented by cycles of dimension
$\dim Z'-r-u$. Projecting the supports proves the first assertion.
For $c<0$ take the identity as graph and use $r=0$. Intermediate
negative shifts are allowed. External products add nonnegative
support indices, by the exterior product in cohomology with supports.
In particular if $D$ is the image of an algebraic projector of degree
zero, its intersection with $N^c$ equals the image of $N^c$ under
that projector. At $k=2c$, $c\ge0$, the classes on the sources
are in $H^0$, hence spanned by units on connected components.
Their images are cycle classes. Conversely a codimension-$c$ cycle
is supported on its underlying closed set. Thus
$N^c H^{2c}(Z)=\operatorname{cl}(\CH^c(Z)_\Q)$.
\end{proof}

Write $\Hg$ for the smallest rational algebraic group containing the
Hodge circle acting by $z^{p-q}$ on a summand of type $(p,q)$. Put
\[
 G=\Hg\big((\textstyle\bigoplus_a V_a)\oplus H\big),
 \qquad R=\Hg\big(\textstyle\bigoplus_a V_a\big),\qquad
 p:G\twoheadrightarrow R .
\]
The circle is connected and projection is onto by minimality. Both
groups are reductive. Indeed rational stable subspaces in each
homogeneous letter are Hodge substructures, and polarizations give
invariant complements. The unipotent radical acts trivially on every
simple constituent and the indicated sum is faithful.

We impose one geometric hypothesis on the repeated letters.
For any two words $W,W'$, every rational $R$-map $W\to W'$ is induced
on $W$ by a rational algebraic correspondence of degree
\begin{equation}\label{rel:full}
                      u=(d(W')-d(W))/2 .
\end{equation}
Only nonzero maps are at issue. Their degree is integral by the action
of $-1$ in the Hodge circle, and they raise both indices by $u$.
This hypothesis concerns the realization of maps, and does not require
any algebraic splitting of $H$. It holds, for example, for full
cohomological letters when the ordinary Hodge conjecture holds on
all products of the repeated varieties. Indeed one extends a map by
zero on the other summands and takes its Poincar\'e dual class of
codimension $\dim X_W+u$ on $X_W\times X_{W'}$. Conversely maps from
the unit already require algebraicity of the corresponding Hodge
classes.

\subsection{Weights and a finite list}
Pass to $\overline{\Q}\subset\C$ to label simple modules $L_\lambda$.
Choose a maximal torus and Borel of $G$ and their images in $R$.
Use the dominant weight lattice convention for each group, so that
$X_G$ and $X_R$ denote the full character lattices of these tori and
$X_G^+,X_R^+$ their dominant parts. The pullback $p^*$ identifies $X_R$
with a sublattice of $X_G$. Dominance restricts to dominance on it,
because the surviving simple factors map by central isogenies. We use
highest weight theory and the root decomposition as in
\cite{cvFH,cvSpr}. Let $\Gamma$ be the finite based Galois action on
the lattices. Transporting the conjugate torus and Borel by an inner
automorphism defines this action independently of the transport, and
a finite splitting field suffices. Conjugate the complexified circle
to a dominant cocharacter $h$ and put
\[
 l(\lambda)=\max_{\gamma\in\Gamma}\langle\gamma\lambda,h\rangle,
 \qquad
 C_\gamma=\{\lambda\text{ dominant real}\mid
                   \langle\gamma\lambda,h\rangle=l(\lambda)\}.
\]
The same formula on $p^*X_R$ computes levels for $R$. On a homogeneous
word of degree $d$, possibly with $H$ adjoined, the sum of the full
isotypic spaces over an orbit descends to a rational substructure.
Its exact Hodge coniveau is
\begin{equation}\label{rel:level}
                         (d-l(\lambda))/2 .
\end{equation}
Indeed the largest exponent on each simple module is attained at
the highest weight, since subtracting positive roots cannot increase
the exponent. Conjugation reverses exponents on the descended sum.
A rational substructure containing any constituent contains its
conjugate types, so $M^c$ is the sum of exactly the orbit spaces with
\eqref{rel:level} at least $c$. This argument allows arbitrary
multiplicities and Schur indices. Individual absolute copies need
never descend. The function $l$ adds on a common $C_\gamma$. For
the norm-one torus of an imaginary quadratic field acting on the
first cohomology of a CM elliptic curve, $l(a)=|a|$. The sum of the
characters $1$ and $-1$ has level zero although each has level one.

For every $\gamma$ and every highest weight $\nu$ of $H$ choose a
finite generating set of the additive monoid
\begin{equation}\label{rel:monoid}
 \{(\lambda,t)\in X_G\times\Z_{\ge0}\mid
     \lambda\in C_\gamma,\quad \lambda-t\nu\in p^*X_R\}.
\end{equation}
This is the intersection of a rational polyhedral cone with a lattice
in its real span. Gordan's lemma applies, also with lineality. In fact
one can triangulate after cutting by coordinate orthants in a lattice
basis, scale rays to integral vectors and include the lattice points
of the bounded half-open parallelepipeds of the simplicial cones.
Use the actual lattice in \eqref{rel:monoid}. For a power isogeny of
a torus, replacing it by its saturation would erase a congruence.
Keep only generators with $t=0,1$. When $t=0$, write
$\lambda=p^*\mu$. When $t=1$, write $\lambda=\lambda_0$.

\begin{thm}[Supports with one auxiliary factor]\label{rel:thm}
Assume \eqref{rel:full}. Then
\[
 M^c(W)=N^c(W),\qquad M^c(W\otimes H)=N^c(W\otimes H)
\]
for every word $W$ and every $c$ if and only if the following finite
tests hold. For connected $Y$, when all degrees $j$ are included,
the first equality already follows from the second.
\begin{enumerate}
\item For each $\mu$ from $t=0$ choose one word $P_\mu$ containing
$L_\mu$ as an $R$-type. Support its full rational orbit space in
$P_\mu$ at index $(d(P_\mu)-l(p^*\mu))/2$.
\item For each $\lambda_0$ from $t=1$, decompose
$L_{\lambda_0}\otimes H^\vee$ and retain each distinct simple type
factoring through $R$. For each such type choose one word $B$
containing it. Support the full rational $\lambda_0$-orbit space
in $B\otimes H$ at index $(d(B)+j-l(\lambda_0))/2$.
\end{enumerate}
The dual of $H$ occurs only in the computation of types. The geometric
tests use a single copy of $Y$.
\end{thm}
\begin{proof}\label{proof:loc15}
All required words exist. The faithful sum $V=\bigoplus_a V_a$
is self-dual as an $R$-module by polarization on each letter.
The coordinate ring of $R\subset\GL(V)$ is generated by matrix
coefficients of $V,V^\vee$, since the inverse determinant is a
polynomial in the entries of the inverse. Products of coefficients
are coefficients of tensor products. Under right translation every
simple module embeds in the coordinate ring by matrix coefficients
with a fixed nonzero covector. Its finite basis is contained in a sum
of coefficient spaces of finitely many words. Complete reducibility
then puts the type in one such word. Thus enumeration by length
terminates with exact representation data. This use of self-duality
requires no algebraic inverse polarization.

Necessity follows from \eqref{rel:level}. For $j=0$, restriction at
a point of $Y$ recovers the repeated tests by Lemma~\ref{rel:transport}.
To prove sufficiency first consider a repeated type $p^*\alpha$.
Choose a cone containing it and decompose $(p^*\alpha,0)$ using
\eqref{rel:monoid}. Only $t=0$ terms occur. The tensor product $P$ of
the chosen $P_\mu$'s contains a Cartan copy of $L_\alpha$ in the
product of the tested spaces. The tensor of highest vectors is a
highest vector of the sum weight, so complete reducibility gives
such a copy. Its support index is at least
$(d(P)-l(p^*\alpha))/2$ by additivity on that cone. Any map from
this copy into a repeated word extends by zero on an invariant
complement. Equivariant Hom commutes with scalar extension, by the
linear equations defining equivariance. Thus \eqref{rel:full} and
Lemma~\ref{rel:transport}, extended linearly, give the required
index in every copy of the target. All inclusions over the splitting
field concern the scalar extensions of rational coniveau spaces.

Suppose now that $L_\lambda$ occurs in $W\otimes L_\nu$, with
$L_\nu$ a constituent of $H$. We claim that
\[
                           \lambda-\nu\in p^*X_R.
\]
The simple Lie ideals killed by $p$ act trivially on $W$. Their positive
root spaces therefore annihilate each coefficient in $L_\nu$ of a
highest vector in $W\otimes L_\nu$, expanded in a weight basis of $W$.
Over the splitting field a simple module for the reductive Lie algebra
is a tensor product for the simple ideals times a central character.
The indicated coefficients lie on the highest lines for the killed
ideals, tensored with the full modules for the surviving ones. Their
weights differ from $\nu$ by sums of roots of the surviving ideals.
Each such root is pulled back from $R$, as follows by equivariance
of the differential on that ideal. Weights of $W$ also belong to
$p^*X_R$, proving the claim integrally even for disconnected kernel.

Choose a cone containing $\lambda$. Decomposition of $(\lambda,1)$
now gives exactly one term with $t=1$ and a sum with $t=0$, hence
\[
 \lambda=\lambda_0+p^*\alpha,\qquad
 l(\lambda)=l(\lambda_0)+l(p^*\alpha).
\]
Let $i:L_\lambda\to L_{\lambda_0}\otimes L_\alpha$ be a Cartan
inclusion and $\pi$ an equivariant retraction. For any
$f:L_\lambda\to W\otimes H$, equivariant for $G$, transpose the
$L_\alpha$ input of $f\pi$. This gives a map
\[
 g:L_{\lambda_0}\longrightarrow D\otimes H,\qquad
 D=W\otimes L_\alpha^\vee .
\]
Its adjoint $L_{\lambda_0}\otimes H^\vee\to D$ factors as a sum of
maps through the chosen words $B$. Indeed $D$ factors through $R$.
Decompose the domain into simple copies and discard the copies
mapping to zero. Each remaining copy embeds in a chosen $B$, and
its map to $D$ extends to $B$ by complete reducibility. This works
separately for each occurrence of an isomorphic simple module.
Transposing back, $g$ is a sum of maps
$(b\otimes 1_H)g_B$, with
$g_B:L_{\lambda_0}\to B\otimes H$ and $b:B\to D$ an $R$-map.
No adjunction here is asserted to be algebraic on $Y$.

Use $P$ as above for $\alpha$, with $P=\Q$ for the empty sum.
Let $j_\alpha:L_\alpha\hookrightarrow P$ denote the chosen inclusion
and $r_\alpha:P\to L_\alpha$ an equivariant retraction. Writing
$\operatorname{ev}$ for evaluation, put
\[
 \widehat b=(1_W\otimes\operatorname{ev})\circ(b\otimes r_\alpha)
                :B\otimes P\longrightarrow W .
\]
This is a map on repeated words, so \eqref{rel:full} applies after
scalar extension. If $\sigma$ interchanges the $H$ and $P$ slots,
the adjunction identities give
\[
        f=\sum_{B,b}(\widehat b\otimes1_H)\circ\sigma\circ
                       (g_B\otimes j_\alpha)\circ i .
\]
Indeed evaluation on any pure tensor $x\otimes y$ in
$L_{\lambda_0}\otimes L_\alpha$ replaces $r_\alpha j_\alpha(y)$
by $y$, recovering $f\pi(x\otimes y)$ before restriction along $i$.
Only $\widehat b$ and the permutation require geometric realizations
at this stage.
Applying this map with the identity of $Y$ to the product of the
tested image of $g_B$ and the Cartan copy in $P$ recovers the
corresponding term of $f\pi$ after permuting slots. The geometric
permutation is corrected by its Koszul sign on the indicated degrees.
Since $\pi i=1$, this suffices for $f$. Each term has support index
at least
\[
 \frac{d(B)+j-l(\lambda_0)}2+
 \frac{d(P)-l(p^*\alpha)}2+
 \frac{d(W)-d(B)-d(P)}2
       =\frac{d(W)+j-l(\lambda)}2 .
\]
Taking all $f$ fills the isotypic space. Descent of the inclusion of
rational spaces and \eqref{rel:level} finish the proof.
\end{proof}

The generators depend on the groups, circle and auxiliary types.
Different occurrences of a simple type do not force new tests.
The procedure may use words longer than the target. In contrast to
generation by external products on disjoint subproducts, it requires
the algebraic maps in \eqref{rel:full}. Constructing the initial
supports remains a geometric problem.

This establishes Theorem~\ref{main:C}.
\section{Balanced unitary powers with a surface}\label{ws:sec}

Let $A$ be a polarized complex abelian variety of Weil type for an
imaginary quadratic field $E$, of dimension $2q$ with $q\ge2$.
Thus $E$ acts by rational endomorphisms, the Rosati involution induces
conjugation, and the two embeddings have multiplicities $(q,q)$ on
$H^{1,0}$. Write $V=H^1(A)$ and let $\phi$ be the associated Hermitian
form. Assume
\begin{equation}\label{ws:hyp}
 R=\Hg(V)=\mathrm{SU}(\phi),\qquad
 0\ne z\in\bigwedge\nolimits_E^{2q} V\ \text{is algebraic}.
\end{equation}
Here the last exterior power denotes the rational Weil subspace of
$H^{2q}(A)$ given over $\C$ by the two determinant lines. The
assumption on $z$ asks for one cycle of codimension $q$. We use
$\det\phi$ modulo $N_{E/\Q}(E^\times)$ for the discriminant, where
$N_{E/\Q}(x)=x\bar x$. Indeed a change of $E$-basis multiplies
the determinant by the norm of the determinant of the basis change.
A rational rescaling multiplies it by a $2q$-th power, also a norm.

Hazama \cite[Proposition~4.3 and Theorem~5.1]{cvHa} treated stably
nondegenerate abelian varieties with factors of types I and II.
Vial \cite[Theorem~3.7]{cvVial} obtains a strong support statement
for Lefschetz subrepresentations in the totally real case. The
unitary highest weight calculation for powers of $A$ alone is already
in Abdulali \cite[Theorem~5.1, Case~2]{cvAb}. Our question concerns
one further arbitrary surface, including surfaces sharing simple
factors with $A$.

\begin{lem}\label{ws:power}
Under \eqref{ws:hyp}, all $R$-maps between words in $V$ are realized
as in \eqref{rel:full}. If $\alpha=\sum_{i=1}^{2q-1}a_i\omega_i$ is
a dominant weight for $R_{\C}=\mathrm{SL}_{2q}$, its level and its
minimum tensor length in $V$ agree and equal
\begin{equation}\label{ws:length}
                 L(\alpha)=\sum_i a_i\min(i,2q-i).
\end{equation}
\end{lem}
\begin{proof}\label{proof:loc16}
Write $V_\C=U\oplus U^\vee$ using the two embeddings and the
polarization, with $U$ the standard representation. A rational
endomorphism $x\in E$ acts on the determinant lines by $x^{2q}$
and $\bar x^{2q}$, using one fixed embedding. Choose an integral
endomorphism with distinct such values. Indeed for a nonreal
$\theta\in E$ the polynomial
$(t+\theta)^{2q}-(t+\bar\theta)^{2q}$ is nonzero, so take an integer
outside its zero set and clear denominators. The rational class $z$
has both components nonzero by conjugation. Thus $z,x^*z$ span the
Weil subspace over $\Q$.

As multiplication by two acts on $H^j(A)$ by $2^j$, the spectral
projector
\[
 \pi_1=\prod_{\substack{0\le j\le4q\\ j\ne1}}
                  \frac{[2]^*-2^j\operatorname{id}}{2-2^j}
\]
projects to $H^1(A)$ and is algebraic via the transposed graph. Pull back
the Weil classes by addition $A^{2q}\to A$ and apply this projector
on every factor. On a wedge of one-forms the resulting tensor is
the sum over permutations with their alternating signs, since
addition pulls a one-form back to the sum of its copies and moving
odd forms through one another contributes the signs. More generally
for the addition map $\mu_b:A^b\to A$ and $x_i\in V$,
\[
 (\pi_1^{\boxtimes b})_*\mu_b^*(x_1\wedge\cdots\wedge x_b)
     =\sum_{\sigma\in\mathfrak S_b}\operatorname{sgn}(\sigma)
                x_{\sigma(1)}\otimes\cdots\otimes x_{\sigma(b)} .
\]
Pullback along the small diagonal gives $b!$ times the input, since
each reordering supplies the second copy of the sign. This realizes
both determinant tensors after coefficient extension. The
$H^1\otimes H^1$ component of the pullback of the polarization by
addition on $A^2$ gives a nondegenerate alternating tensor. Its
projections by the two $E$-idempotents give the invariant pairing
tensors linking $U$ and $U^\vee$.

The multilinear first fundamental theorem for $\mathrm{SL}$
\cite[\S8.4]{cvKP} spans all invariant tensors in these letters by
permutations of the displayed pairings and determinants. Geometric
permutations supply the ordinary ones up to their known signs.
Descent of the span follows by extending the rational cycle space
and comparing dimensions. Every cohomological degree of $A$ is an
exterior power of $V$, split inside a tensor power by normalized
alternation. On cohomology the cup map is induced by the diagonal,
and its section is given by addition and the degree-one projectors
just used, divided by the factorial. Therefore every Hodge class
on every power is algebraic. Taking Poincar\'e duals of the maps
extended by zero proves \eqref{rel:full}.

The circle has $q$ exponents $1$ and $q$ exponents $-1$ on each of
$U,U^\vee$. The highest exponent on $\bigwedge^i U$ is
$\min(i,2q-i)$. These numbers are unchanged by reversal of the
Dynkin diagram, so taking the Galois maximum leaves their sum in
\eqref{ws:length} unchanged. The least exponent is its negative
because the opposite circle is Weyl conjugate. For $i\le q$ use
$\bigwedge^i U$, and for $i>q$ use
$\bigwedge^{2q-i}U^\vee\simeq\bigwedge^i U$.
Their Cartan product realizes $\alpha$ in length $L(\alpha)$.
Every shorter tensor has strictly smaller largest exponent.
\end{proof}

Let $S$ be a smooth connected projective complex surface. Put
$G=\Hg(V\oplus H^*(S))$. The projection onto $R$ identifies a
canonical normal factor of $G$ with $R$, as verified in the proof
below. Use this factor, acting also on $S$, in the notation
\[
 E_1=(V\otimes H^2(S))^R,\qquad
 E_2=(V^{\otimes2}\otimes H^2(S))^G .
\]

\begin{thm}[The two surface tests]\label{ws:surface}
Under \eqref{ws:hyp}, the generalized rational Hodge conjecture
holds in all degrees on every $A^n\times S$, $n\ge0$, if and only if
\begin{align}
 E_1&\subseteq N^1H^3(A\times S),\label{ws:e1}\\
 E_2&\subseteq\operatorname{cl}\big(\CH^2(A^2\times S)_\Q\big).
 \label{ws:e2}
\end{align}
In particular it holds for every such $S$ with
\begin{equation}\label{ws:pg}
           p_g(S)=h^{2,0}(S)<\min\{q,\tbinom q2\}.
\end{equation}
For $q=2$ and $p_g(S)=1$, write $T(S)$ for the cup-orthogonal
complement of the rational divisor classes in $H^2(S)$. The
conclusion holds unless all three conditions below occur together,
\begin{equation}\label{ws:exception}
 \dim T(S)=6,\quad \det\phi\in N_{E/\Q}(E^\times),\quad
 \operatorname{Hom}_{\mathrm{HS}}(T(S),H^2(A))\ne0 .
\end{equation}
When all three occur, the conclusion is equivalent to the existence
of a cycle in $\CH^2(A\times S)_\Q$ with nonzero class lying in
$H^2(A)\otimes T(S)$.
\end{thm}
\begin{proof}\label{proof:loc17}
The sum of the simple Lie ideals of $G$ mapping nontrivially to
$\operatorname{Lie}R$ is a rational ideal mapping isomorphically
onto it. Indeed the complex target is simple and distinct ideals have
commuting images. The corresponding connected semisimple normal
subgroup maps by a central isogeny to $R$. Here one may take the
image of the relevant factors of the simply connected cover of
$G^{\mathrm{der}}$, a Galois-stable product. The isogeny is an
isomorphism because $R_\C=\mathrm{SL}_{2q}$ is simply connected.
This subgroup commutes with $K=\ker(G\to R)$, since their commutator
belongs to the trivial intersection of the normal subgroups. The
section writes each element uniquely as a product, giving
$G=R\times K$ over $\Q$. In particular $K$ is connected. This
splitting does not assert independence of $A$ and $S$.

Over the splitting field write a simple constituent in $H^j(S)$ as
$L_\nu\otimes D_\beta$ for $R\times K$. Write $l_K(\beta)$ for the
maximum circle exponent over the full based Galois orbit on $K$.
The corresponding orbit in $H^j(S)$ has level
\begin{equation}\label{ws:level}
 L(\nu)+l_K(\beta)\le \min(j,4-j),
\end{equation}
because $L$ is constant on conjugates and maxima add on tensor
products. The inequality follows from the range of Hodge indices
on a surface. Thus $E_1$ is a rational Hodge substructure of level
at most one. Indeed the only $\nu$ pairing with $V$ have $L(\nu)=1$,
and the invariant part removes that $R$-action. The space $E_2$
consists of Hodge classes. Necessity follows from the generalized
conjecture and Lemma~\ref{rel:transport} in degree four and index two.

For sufficiency it is enough to treat $V^{\otimes m}\otimes H^j(S)$.
The degree-preserving exterior power retractions of Lemma~\ref{ws:power}
give passage to each product, and projection to K\"unneth summands
as Hodge structures preserves $M^c$. In the proof of
Theorem~\ref{rel:thm} one can now use the decomposition
$(\alpha,\beta)=(0,\beta)+(\alpha,0)$ for every target highest weight.
The levels add by \eqref{ws:level}, with $\nu$ replaced by $\alpha$.
The repeated type $\alpha$ has support index zero in length
$L(\alpha)$ by Lemma~\ref{ws:power}. For a copy of
$L_\nu\otimes D_\beta$ in $H^j(S)$ the adjunction step places
$D_\beta$ by coevaluation in
\[
       (V^{\otimes a}\otimes H^j(S))^R,\qquad a=L(\nu).
\]
In fact $L_\nu^\vee$ embeds in $V^{\otimes a}$ by the length
formula, and the embedding is tensored with the identity on
$L_\nu\otimes D_\beta$ after inserting the identity tensor in
$L_\nu^\vee\otimes L_\nu$. All copies may be treated this way,
as in the factorization through $B$ above. The required index is
$(a+j-l_K(\beta))/2$.

For $a=0$ the surface itself suffices. Its index-one classes in
degree two are divisors by the Lefschetz $(1,1)$ theorem, its
degree-three cohomology is the product of a hyperplane class with
$H^1(S)$ by hard Lefschetz, and points account for degree four.
All other requirements follow from the indices. For $j=1,3$ and
$a>0$, \eqref{ws:level} gives $a=1$ and $l_K(\beta)=0$.
When $j=1$ the classes in the coevaluation images are divisor
classes after rational orbit descent. For $j=3$ use the isomorphism
$H^1(S)(-1)\to H^3(S)$ given by multiplication by the hyperplane
class. The degree-four classes in question are products of the
preceding divisors with that class. Only the forward map is used
to transport supports. For $j=2$ and $a=1$, $l_K(\beta)=1$ by
parity and the first test gives exactly index one. For $j=2$ and
$a=2$, $l_K(\beta)=0$, and the orbit space of the image consists
of $(2,2)$ classes, so the second test gives index two. No other
positive $a$ occurs. This proves sufficiency.

We verify the numerical assertions. In $H^2(S)$, if $a=1$, some
conjugate has maximum exponent two by \eqref{ws:level} and parity.
The top eigenspace on the standard or dual standard has dimension
$q$, giving $p_g(S)\ge q$. If $a=2$ the possibilities and the
dimensions of their exponent-two spaces are
\[
\begin{array}{c|c}
 \bigwedge^2U,\ \bigwedge^2U^\vee & \binom q2\\
 \operatorname{Sym}^2U,\ \operatorname{Sym}^2U^\vee & \binom{q+1}2\\
 \mathfrak{sl}(U)&q^2 .
\end{array}
\]
Indeed the weights of cost two are a single fundamental weight of
cost two or a sum of two of cost one. The first two rows follow by
taking exterior or symmetric squares of the top eigenspace. In the
last row the maps from the negative to the positive eigenspace have
trace zero. Here the $K$-type has level zero and is trivial. To see
this, the circle acts trivially on the sum of all conjugates of
that $K$-type, so its kernel is rational and contains the projected
circle generating $K$. Hence under \eqref{ws:pg} only $a=0$ occurs
in $H^2(S)$. The preceding proof then uses neither extra test.

Suppose $q=2$ and $p_g(S)=1$. Only the first row can contribute,
and its two types coincide for $\mathrm{SL}_4$. There can be at most
one complex copy. The sum of these types is rational by Galois
stability. If present it is orthogonal to all divisors, as it admits
no trivial quotient. Its orthogonal complement in $T(S)$ is of
type $(1,1)$, hence zero by Lefschetz and nondegeneracy on the
divisors. Here nondegeneracy on the copy also follows from the
nondegenerate cup pairing, since this self-dual type occurs once
and pairs trivially with all other types. Thus $T(S)$ is absolutely
simple of dimension six. Since $H^2(A)_\C$ contains $\bigwedge^2 U$,
the rational Hom in \eqref{ws:exception} is nonzero by base change
of equivariant Hom and equality of weights.

We check the determinant restriction directly on the $E$-space
$U_E$ of dimension four giving the standard representation after
splitting. Fix an orthogonal basis with entries $d_1,\ldots,d_4$
of $\phi$ in $\Q^\times$, taken linear in its first variable.
The wedge pairing $b$ on $\bigwedge^2 U_E$ uses the ordered basis
volume. Define a conjugate-linear map $J$ by
$b(x,Jy)=(\bigwedge^2\phi)(x,y)$. Both forms are invariant under
$R$, and differentiation gives $JX=XJ$ for every $X$ in the rational Lie algebra of $R$. For a two-element index set
$I$ the image of $e_I$ is
$\operatorname{sgn}(I,I^c)(\prod_{i\in I}d_i)e_{I^c}$.
Thus $J^2=\det\phi$. A rational form of this representation gives
a conjugate-linear involution commuting with that Lie algebra after
identification over $E$ by highest weights. Any such map is $cJ$
with $c\in E^\times$. Indeed the linear ratio commutes with the
$E$-span of the rational Lie algebra, and absolute simplicity gives
the assertion by Schur's lemma.
Consequently $c\bar c\det\phi=1$, proving the restriction. Replacing
the form by the dual form in the cohomological convention inverts
the determinant and leaves the norm condition unchanged.

Finally suppose \eqref{ws:exception} holds. Any nonzero Hodge map
from $T(S)$ to $H^2(A)$ forces the indicated nontrivial $R$-type.
Indeed $T(S)$ is simple when $p_g=1$, since a nontrivial orthogonal
decomposition into polarizable Hodge structures would leave a
nonzero summand of type $(1,1)$. If $R$ acted trivially on it,
the image would consist of $(1,1)$ classes. Thus the preceding
analysis applies. A nonzero map is injective and gives a nonzero
Hodge class in $H^2(A)\otimes T(S)$ via the surface pairing.
This proves necessity of the cycle. Conversely take such a cycle.
Every map $T(S)\to V^{\otimes2}$ of Hodge structures extends
along its injection into $H^2(A)$ to an $R$-map
$H^2(A)\to V^{\otimes2}$ by complete reducibility. This extension
is algebraic by Lemma~\ref{ws:power} and the exterior power
retraction. Applying it on the $A$-factor of the cycle supplies
all of $E_2$ involving $T(S)$. Divisor components use products
of divisor classes, and $E_1=0$ by the preceding dimension count.
This proves the last equivalence.
\end{proof}

\begin{example}[Geometric ranges]\label{ws:examples}
The full-group condition is attained for very general Weil data by
Weil's theorem as stated in \cite[Theorem~1.14]{cvMil}. For $q=2$
and discriminant one, Floccari and Fu \cite[Theorems~1.1 and~1.2]{wsFF}
give the Weil classes and ordinary Hodge on all powers. For example
one may take any projective K3 surface of Picard number different
from $16$ as $S$, since its transcendental rank is $22-\rho$.
For the larger range take as external input Markman's preprint
\cite[Theorem~1.5.1 and Corollary~1.6.1]{wsMa}. It supplies the
Weil classes for sixfolds of discriminant $-1$ and fourfolds of
arbitrary discriminant. Thus with the full group the sixfold case
works for every surface of geometric genus at most two. In the
fourfold case with nontrivial discriminant it works for every
surface of geometric genus at most one. Removing this preprint
leaves the criterion and the discriminant-one fourfold application
unchanged.
\end{example}
\subsection{Replacing the divisor support by one cycle}\label{ws:curve}

The first test can itself be given entirely in terms of a single
ordinary Hodge class on an auxiliary product. The dimension of the
auxiliary variety is controlled by the geometric genus.

\begin{cor}\label{ws:class}
Assume \eqref{ws:hyp} and $E_1\ne0$. There is a complex abelian
variety $B$, unique up to isogeny, with an isomorphism
\[
 H^1(B)\simeq E_1(1),\qquad
                   \dim B\le\lfloor p_g(S)/q\rfloor .
\]
Fix a polarization pairing on $H^1(B)$ and let $\tau$ be the
tensor of the composite $H^1(B)(-1)\to E_1\hookrightarrow H^3(A\times S)$
using that pairing. Then
\[
 \tau\in H^1(B)\otimes H^3(A\times S),\qquad
 \eqref{ws:e1}\ \Longleftrightarrow\
 \tau\in\operatorname{cl}\big(\CH^2(B\times A\times S)_\Q\big).
\]
In particular the two tests of Theorem~\ref{ws:surface} can both
be made in codimension two. The one involving $B$ is omitted when
$E_1=0$.
\end{cor}
\begin{proof}\label{proof:loc18}
The polarizable effective weight-one structure $E_1(1)$ is realized
by an abelian variety by the Riemann bilinear relations. Concretely
choose a lattice in its dual, clear denominators in a polarization
and take the real dual space with its induced complex structure
modulo the lattice. Any two choices of lattice are commensurable.
For the bound, the standard and dual standard summands of $H^2(S)$
as $R$-module have multiplicity spaces whose direct sum identifies
over $\C$ with $(E_1)_\C$ by contraction. Their combined exponent-one
space for the $K$-circle has dimension $\dim E_1/2$ by conjugation
and the level-one bound. Tensoring it, in each multiplicity space,
with the $q$-dimensional exponent-one space of the corresponding
standard or dual standard gives $q\dim E_1/2$ linearly independent
vectors of type $(2,0)$ on $S$.

Put $Z=A\times S$. The pairing with values in $\Q(-1)$ identifies
the dual of $H^1(B)$ with $H^1(B)(1)$, so $\tau$ is of type $(2,2)$.
If $E_1\subset N^1$, Lemma~\ref{rel:transport} puts $E_1$ in the
sum of the images of a finite list of degree-one correspondences
$\Gamma_i$ from smooth projective $T_i$, acting on $H^1(T_i)(-1)$.
The map defining $\tau$ lifts through this sum by semisimplicity of
polarizable Hodge structures. After untwisting, its components are
Hodge maps $H^1(B)\to H^1(T_i)$ and give $(1,1)$ tensors on
$B\times T_i$ by the same pairing. Take rational divisors realizing
these tensors by Lefschetz and apply the correspondences
$\Delta_B\boxtimes\Gamma_i$. Their sum realizes $\tau$.

Conversely, take a smooth connected complete intersection curve
$C\subset B$, using $C=B$ in dimension one. Restriction
$H^1(B)\to H^1(C)$ is injective by weak Lefschetz. Restrict a
representative for $\tau$ to $C\times Z$ by refined pullback.
The second-factor coefficient space of the restricted tensor is
still $E_1$ by injectivity. Poincar\'e duality on $C$ therefore
identifies $E_1$ with the image of this correspondence on
$H^1(C)(-1)$. Its support projects to a closed subset of $Z$ of
codimension at least one, as required.
\end{proof}

\subsection{Removing the residual test for K3 surfaces}

The rank-six exception has an unconditional geometric resolution when
the auxiliary surface is K3. The point is to check the quadratic-space
condition for an algebraic Kuga--Satake correspondence. A Hodge
similarity by itself would not give a cycle.

\begin{cor}\label{ws:k3}
Let $A$ be a complex abelian fourfold of Weil type with
$\Hg(H^1(A))=\mathrm{SU}(\phi)$ and an algebraic nonzero Weil class.
For every projective complex K3 surface $S$ one has
\[
                       \GHC(A^n\times S)\qquad(n\ge0).
\]
If $\operatorname{Hom}_{\mathrm{HS}}(T(S),H^2(A))\ne0$, then
\[
                       \GHC(A^n\times S^m)\qquad(n,m\ge0).
\]
Here $\GHC$ means equality of the two rational coniveau filtrations
in all degrees.
\end{cor}
\begin{proof}\label{proof:loc19}
By Theorem~\ref{ws:surface} it suffices to treat a nonzero Hom.
Its proof shows that $T(S)$ must then be the absolutely simple
exterior-square type of dimension six and that the discriminant
of $A$ is trivial. Indeed $T(S)$ is simple and has a $(2,0)$ line,
so it cannot map into the trivial $R$-type. Lombardo's construction
\cite[\S6]{wsLom}, in the form of \cite[Theorem~2.8]{wsFF}, supplies a polarized K3-type structure $D$
of rank six with Kuga--Satake variety isogenous to $A^4$ and form
\[
            \mathbb U_\Q^{\oplus 2}\perp\langle a,b\rangle,
              \qquad a,b\in\Z_{<0},
\]
where $\mathbb U_\Q$ is a hyperbolic plane. The abstract Kuga--Satake
embedding places $D$ in $H^2(A^8)$ as a Hodge substructure, using
the isogeny. This step requires no algebraicity of the embedding.
The $R$-types in this cohomology are among those in $V^{\otimes2}$.
Over $\C$ the nontrivial possibilities have dimensions $6,10,15$,
respectively the exterior square, the symmetric square or its dual,
and the adjoint. The $(2,0)$ line excludes a sum of trivial modules,
so $D$ is itself the exterior-square type. By base change of Hom
there is a rational Hodge isomorphism $D\simeq T(S)$. The invariant
forms are proportional over $\Q$ by absolute simplicity, with positive
ratio by signature $(2,4)$. Hence $T(S)$ has form
$\mathbb U_\Q^{\oplus2}\perp\langle ra,rb\rangle$ with $r>0$ rational,
since scaling a hyperbolic plane leaves its isometry class unchanged.

Embed $\langle ra\rangle$ in a third hyperbolic plane by using
$e+(ra/2)f$ for a hyperbolic basis with $(e,f)=1$. Choose a positive
integer $k$ such that $m_0=-k^2rb$ is integral. Then
$\langle rb\rangle\simeq\langle-m_0\rangle$. This proves an actual
rational isometric embedding
\[
 T(S)\ \hookrightarrow\
           \mathbb U_\Q^{\oplus3}\perp\langle-m_0\rangle .
\]
Floccari \cite[Theorem~5.11(i)]{wsFl} now gives algebraicity of the
Kuga--Satake correspondence. By \cite[Remark~2.5]{wsFF}
one may use $T(S)$ itself, and Varesco's functoriality for similarities
\cite[Proposition~0.2]{wsVar} identifies its
Kuga--Satake variety up to isogeny with $A^4$. Isogenies have algebraic
inverses up to rational coefficients. We thus have an algebraic
injection $T(S)\to H^2(A^8)$. Choose a point $o$ on $S$ and divisors $D_i$ forming a basis of
$\NS(S)_\Q$. Write $M_{ij}=\int_S[D_i]\smile[D_j]$. The Hodge
index theorem makes $M$ invertible. Define
\begin{equation}\label{ws:projector}
 \pi_T=\Delta_S-o\times S-S\times o-
             \sum_{i,j}(M^{-1})_{ij}D_i\times D_j
               \in\CH^2(S\times S)_\Q .
\end{equation}
On a divisor $D_k$ the last sum acts by
$\sum_{i,j} M_{ki}(M^{-1})_{ij}[D_j]=[D_k]$ and on $T(S)$ it
vanishes. The point terms split degrees zero and four, and
$H^1(S)=H^3(S)=0$. Thus $\pi_T$ is self-adjoint and projects onto
$T(S)$. Any desired Hodge
map $T(S)\to H^2(A)$ extends along this injection to a Hodge map
$H^2(A^8)\to H^2(A)$ by semisimplicity. The latter, extended by zero,
is algebraic by Lemma~\ref{ws:power}. Composition with the projector
therefore gives the cycle required by Theorem~\ref{ws:surface}.

To handle repeated $S$, represent such an injection
$f:T(S)\to H^2(A)$ extended by zero by
$F\in\CH^2(S\times A)_\Q$, precomposed with $\pi_T$. Its image is primitive, since
cupping with the cube of a polarization $\theta$ on $A$ gives a
Hodge map, up to twist, to a Tate line, necessarily zero on $T(S)$.
The pairing $\int_A x y\theta^2$ restricts nondegenerately to this
image by the Hodge--Riemann relations. Let $L_{\theta^2}=(\Delta_A)_*(\theta^2)$ denote the
correspondence for cup product by $\theta^2$, with $\Delta_A$ here
the diagonal embedding. Define
\[
 B_f=\pi_T\circ\prescript{t}{}{F}\circ L_{\theta^2}
       \in\CH^4(A\times S)_\Q .
\]
Indeed the three maps in order of application have degrees $2,-2,0$.
For $x,y\in T(S)$ the projection formula gives
\[
 \int_S x\smile (B_f)_* f(y)
      =\int_A f(x)\smile f(y)\smile\theta^2 .
\]
The right side is a nondegenerate form. Absolute simplicity gives
$\End_{\rm HS}T(S)=\Q$, so $(B_f)_* f=\lambda\operatorname{id}$
for some $\lambda\in\Q^\times$. The degree-zero algebraic map
$\lambda^{-1}(B_f)_*$ is the required retraction on the image of
$f$, with composite $\pi_T$ in cohomology on all of $S$. All remaining cohomology of $S$ is split
by algebraic Tate lines. Tensoring the splittings expresses every
degree of the product as a retract of a sum of cohomologies of
powers of $A$ with Tate shifts. On powers of $A$ the generalized
conjecture holds by Lemma~\ref{ws:power} and the Cartan argument
of Theorem~\ref{rel:thm}, since each type occurs at its level.
For clarity, let $Z=A^n\times S^m$. Each tensor summand of
$H^k(Z)$ with $a$ surface factors of type $T(S)$, $b$ divisor
lines and $c$ degree-four lines is a retract of
\[
             H^{k-2u}(A^{n+a})(-u),\qquad u=b+2c .
\]
The maps to and from the other Tate lines use the dual divisor
bases and the point in \eqref{ws:projector}. Their degrees, counting
the shifts on untwisted cohomology, are $-u$ and $u$. If a class
lies in $M^hH^k(Z)$, projection and inclusion put its component in
$M^{h-u}H^{k-2u}(A^{n+a})$ after removing the twist. This equals
$N^{h-u}$ there. Retraction puts it in $N^hH^k(Z)$ by
Lemma~\ref{rel:transport}, even when $h-u\le0$. Summing these
components proves the second assertion.
\end{proof}

\subsection{Several Weil factors and a list of K3 surfaces}\label{ws:multi}
We can also remove any prescribed number of repeated K3 factors that share the exterior-square representation. The criterion below applies to a fixed product, including multiplicities equal to zero.

For one K3 surface, the Clifford criterion of OpenAI
\cite[\S1, One exact Kuga--Satake tensor]{wsO} and the support theorem of
cm\_symmetry\_scout and lelong\_ridge \cite[Theorem~1.2 and Corollary~1.4]{ws36}
are relevant precedents. The latter includes the full Kuga--Satake
variety of the same surface and, in particular, covers the individual
powers in Floccari's range. For the quadratic spaces and the ordinary
Hodge conjecture on mixed products see lelong\_ridge
\cite[Propositions~3.1 and~3.5]{ws23} and
\cite[\S\S4--5, Theorem~3 and \S6A]{ws29}. See also \cite[Lemmas~6.3 and~6.4]{ws107} for recognition of shared Lie factors and \cite[Theorems~A and~B]{ws200} for related products via Kuga--Satake factors. We use these preprints for comparison only. Here we keep the multiplicities fixed and remove the shared factors from the generalized assertion. The proof uses algebraic retractions, without requiring the residual K3 factors to be independent.

\begin{thm}[Removal of shared factors]\label{ws:remove}
Let $A_i$ satisfy \eqref{ws:hyp}, with possibly different $q_i\ge2$, and let $S_j$ be projective complex K3 surfaces. Say that $j$ is shared if
\[
             \Hom_{\mathrm{HS}}(T(S_j),H^2(A_i))\ne0
                   \quad\text{for some }i.
\]
For arbitrary nonnegative integers $n_i,m_j$ put
\[
 Z=\prod_i A_i^{n_i}\times\prod_j S_j^{m_j},\qquad
 Y=\prod_{j\ {\rm not\ shared}} S_j^{m_j}.
\]
Then in every degree and index taken together,
\[
                  \GHC(Z)\quad\Longleftrightarrow\quad\GHC(Y).
\]
Consequently $\GHC(Z)$ holds whenever the sum of the unshared multiplicities is at most one.
\end{thm}
\begin{proof}\label{proof:loc20}
Restriction at points after exterior product with the unit proves necessity by Lemma~\ref{rel:transport}. This includes $Y$ a point. For sufficiency we may temporarily increase the multiplicities of the $A_i$, by the same argument. The K3 analysis in Theorem~\ref{ws:surface} shows that a shared index must come from $q_i=2$. Indeed for $q_i>2$ the inequality \eqref{ws:pg} holds, so the lifted $R_i$ acts trivially in degree two of the surface and a map to $H^2(A_i)$ would have image of type $(1,1)$. This is impossible for nonzero maps out of the simple $T(S_j)$. For $q_i=2$ the argument in Corollary~\ref{ws:k3} supplies algebraic splittings into cohomology of $A_i$ and Tate lines. Tensoring them removes all shared factors. It remains to prove the assertion for arbitrary powers of the $A_i$ times $Y$.

Discard isogenous duplicates by combining their exponents: a rational inverse to an isogeny is algebraic, using a reverse isogeny and the multiplication map on each degree. The joint Hodge group on the remaining $H^1$'s projects onto each $R_i$. Its Lie algebra is semisimple as in the subdirect product argument of Theorem~\ref{main:B}. A common simple ideal would identify two factors of type $A_{2q_i-1}$, so $q_i=q_k$. An isomorphism of the two Lie algebras preserves the pair of standard and dual standard types, since the diagram automorphisms are the identity and reversal \cite{cvFH}. Thus $H^1(A_i)$ and $H^1(A_k)$ would be isomorphic over $\C$ as joint modules. The equivariant Hom is defined over $\Q$, and the determinant polynomial is nonzero on it after scalar extension. It therefore has a rational point of nonzero determinant. This is an isomorphism of weight-one Hodge structures. The associated map on dual rational homology becomes integral on lattices after multiplication by an integer and gives an isogeny by the complex torus description of abelian varieties. This contradicts the choice of representatives. Hence the joint group is the full product $R=\prod R_i$ by connectedness.

The group with the cohomologies of the unshared surfaces projects onto this simply connected semisimple group. The same normal splitting as in Theorem~\ref{ws:surface} identifies it with $R\times K$. Each lifted $R_i$ acts trivially on each unshared surface. Indeed its image in the corresponding two-object group is the canonical simple lift there: the other kernel commutes with this lift, and the projected normal simple factor cannot have another nontrivial component in that kernel, since the projection to the two-object group is surjective and the intersection with the kernel is trivial for the canonical lift. More explicitly, inside $R_i\times K_{ij}$ a normal Lie ideal projecting isomorphically onto $\mathfrak r_i$ has zero second projection by taking its brackets with $\mathfrak r_i\oplus0$. A nontrivial action on a K3 surface would force the exterior-square case and hence a shared index, by the dimension computation in Theorem~\ref{ws:surface}. The other degrees are Tate or zero.

In a fixed degree of the abelian product the largest circle exponent on any absolute simple $R$-type is the sum of the numbers in \eqref{ws:length}. It is constant on the rational orbit, since the factors are individually rational and reversal preserves those numbers. Its minimum is the negative of that sum. For a simple $K$-type in any degree of $Y$, the maximum on the joint orbit is therefore this constant plus the maximum on the $K$-orbit. To see this explicitly let $X=\prod_i A_i^{n_i}$ and choose rational
orbit spaces $D_\alpha\subset H^a(X)$, $D_\beta\subset H^b(Y)$,
with $R$-type $\alpha=(\alpha_i)$ and $K$-type $\beta$ respectively.
For each orbit of pairs represented by $(\alpha',\beta')$ in the
tensor product, write $h_R,h_K$ for the dominant cocharacters of
the projected circles and $\Gamma$ for the common based Galois
action. With $L_i$ as in \eqref{ws:length}, its level is
\[
 \max_{\gamma\in\Gamma}
   \bigl(\langle\gamma\alpha',h_R\rangle+
         \langle\gamma\beta',h_K\rangle\bigr)
       =\sum_i L_i(\alpha_i)+l_K(\beta).
\]
The first summand inside the maximum is constant, and projection
of the orbit of pairs onto the second orbit is surjective. This
does not require independent Galois actions. By \eqref{rel:level}
all these joint orbits have common coniveau
\[
 \frac{a-\sum_i L_i(\alpha_i)}2+\frac{b-l_K(\beta)}2 .
\]
Consequently in degree $d$ one has the equality of subspaces
\[
 M^h H^d(X\times Y)
  =\sum_{\substack{a+b=d\\u+v=h}}
        M^uH^a(X)\otimes M^vH^b(Y).
\]
Indeed an orbit product occurs on the right precisely when the two
indices sum to at least $h$, which is the condition on every simple
summand on the left. The same argument between the individual abelian factors proves the generalized assertion on their product from their separate assertions, proved using Lemma~\ref{ws:power} and Theorem~\ref{rel:thm}. External products of the supports there and on $Y$ give sufficiency. A single smooth projective surface satisfies the generalized assertion by the degree-by-degree argument in Theorem~\ref{ws:surface}. This proves Theorem~\ref{main:D}.
\end{proof}

\begin{cor}[Rank six without a prescribed abelian factor]\label{ws:six}
In Theorem~\ref{ws:remove} one may further omit from $Y$ all factors $S$ satisfying
\[
 \dim T(S)=6,\qquad \End_{\mathrm{HS}}T(S)=\Q,\qquad i_W(T(S))=2 ,
\]
where $i_W$ is the rational Witt index of the cup form. In particular the generalized Hodge conjecture holds on all products of arbitrary powers of any finite list of these surfaces, even with one further arbitrary projective K3 surface.
\end{cor}
\begin{proof}\label{proof:loc21}
Write $T=T(S)$. The signature $(2,4)$ and the Witt index give
$T\simeq\mathbb U_\Q^{\oplus2}\perp\langle a,b\rangle$ as a quadratic space. Here $\mathbb U_\Q$ is the hyperbolic plane and the complement is negative definite. Scale the last two basis vectors to make $a,b$ negative integers. The converse in Lombardo's theorem \cite[Theorem~2.8]{wsFF} gives an isogeny $\operatorname{KS}(T)\sim B^4$ with $B$ a fourfold of Weil type for $\Q(\sqrt{-ab})$ of discriminant one. The abstract Kuga--Satake embedding puts $T$ in $H^2(B^8)$ as a Hodge structure. Writing $\Hg(B)=\Hg(H^1(B))$, we see that $\Hg(B)$ projects onto $\Hg(T)$, since the image is generated over $\Q$ by the circle on $T$. By Zarhin \cite[Theorem~2.2.1]{wsZar}, $\Hg(T)=\mathrm{SO}(T)$ has dimension fifteen. The action on $H^1(B)$ respects the Hermitian form and has determinant one over the quadratic field, by balance of the two multiplicities in the circle. Thus $\Hg(B)$ lies in the special unitary group of dimension fifteen and equals it by connectedness.
Over $\C$ the six-dimensional simple type in $H^2(B^8)$ is $\Lambda^2$ of the standard four-dimensional representation, since the other possibilities in degree two have dimensions $1,10,15$. It already occurs in $H^2(B)$. Base change of equivariant Hom now gives a nonzero rational Hodge map $T\to H^2(B)$. Markman's theorem \cite[Theorem~1.5]{wsMark}, also proved in
\cite[Theorem~1.1]{wsFF}, supplies the Weil classes. Add one such $B$ with exponent zero for each indicated surface, and use Theorem~\ref{ws:remove}. If this removes even more factors, restriction at points first passes from the stipulated residual product to the smaller one. Necessity always follows by the same restriction. The actual algebraic retraction is the one in Corollary~\ref{ws:k3}.
\end{proof}

\begin{prop}[Separating an orthogonal factor]\label{ws:split}
Let $S$ be a projective complex K3 surface with $\End_{\mathrm{HS}} T(S)=\Q$ and $r=\dim T(S)\ge5$. Let $Y$ be a product of projective K3 surfaces $S_j$ with $\Hom_{\mathrm{HS}}(T(S),T(S_j))=0$ for each $j$. For all $m\ge0$,
\[
 \GHC(S^m\times Y)\quad\Longleftrightarrow\quad \GHC(S^m)\ \text{and}\ \GHC(Y).
\]
\end{prop}
\begin{proof}\label{proof:loc22}
Only sufficiency for $m>0$ needs proof. The joint Hodge Lie algebra has a rational simple ideal $\mathfrak s$ mapping isomorphically onto $\mathfrak{so}(T(S))$ by reductivity, Zarhin's theorem and absolute simplicity. The complementary summand commutes with it. Suppose $\mathfrak s$ acts nontrivially on $T'=T(S_j)$. Its invariants are a rational Hodge substructure by normality, hence zero by simplicity of $T'$.

Over $\C$ choose a simple constituent $L_\lambda\otimes M$ containing the unique exponent-two line, with $L_\lambda$ the nontrivial $\mathfrak s$-type. In orthogonal coordinates the circle on the vector representation has exponents $2,-2,0,\ldots,0$, so the extrema on $L_\lambda$ are $\pm 2\lambda_1$ by the Weyl group. Width at most four gives $\lambda_1\le1$. The top space must be one-dimensional by the uniqueness of the line in $T'$. Lowering the highest vector at any simple root vanishing on the circle would give another top vector if the Dynkin coefficient were positive. Thus only the vector node can occur. This argument uses the orthogonal coordinates also in types $B_2$ and $D_3$, where the first simple root is $e_1-e_2$. The weight is therefore the vector weight. The vector already has width four, forcing the complementary action of the circle to have exponent zero on $M$.

The same width argument applies to every vector copy. Hence the circle fixes the nonzero rational space of $\mathfrak s$-equivariant maps from $T(S)$ to $T'$, pointwise. This gives a Hodge map, a contradiction. The ideal consequently acts trivially on $Y$ and the joint group is the product by equality of Lie algebras and connectedness. In powers of $T(S)$ the maximum exponent $2\lambda_1$ is constant on each rational orbit, since based automorphisms preserve the rational vector type and the corresponding node. The orbit and support argument at the end of Theorem~\ref{ws:remove} applies with the remaining Tate factors of $S$. This proves sufficiency.
\end{proof}

\subsection{Including every K3 surface of Picard number seventeen}
In rank five the spin double cover of the special orthogonal group
has a four-dimensional representation over $\C$. We use its symplectic
invariants to produce supports, keeping track of the rational form.

\begin{cor}[Simultaneous removal in ranks five and six]\label{ws:five}
In Theorem~\ref{ws:remove}, delete from $Y$ every K3 factor of
transcendental rank five and every factor satisfying the hypotheses
of Corollary~\ref{ws:six}. Write $Y_0$ for the product left over. Then
\[
                         \GHC(Z)\ \Longleftrightarrow\ \GHC(Y_0).
\]
In particular Corollary~\ref{main:E} holds with arbitrary multiplicities.
\end{cor}
\begin{proof}\label{proof:ws:five}
By Corollary~\ref{ws:six} it suffices to remove the rank-five factors
from a product of K3 surfaces. We first prove the generalized assertion
for every power of one such surface $S$.

\smallskip\noindent\emph{The quadratic form.}
The unique $(2,0)$ line and Lefschetz $(1,1)$ imply that $T=T(S)$
is simple, as in Theorem~\ref{ws:surface}.
Its endomorphism algebra $F$ acts faithfully on that line, since
every nonzero endomorphism of a simple Hodge structure is invertible.
Thus $F$ is a field of degree dividing five. The adjoint for the cup
pairing preserves $F$ and acts on it by an involution. A nontrivial
involution would make $F$ quadratic over its fixed field, impossible
in odd degree. Consequently each $a\in F$ acts by the same scalar on
$T^{2,0}$ and $T^{0,2}$, as these lines pair nontrivially. If
$[F:\Q]=5$, the $F$-line $T$ would have one-dimensional complex
eigenspaces for the five distinct embeddings. Two independent lines
cannot have the same character. We conclude that
\[
               F=\Q,\qquad \Hg(T)=\SO(T)
\]
by Zarhin's theorem \cite[Theorem~2.2.1]{wsZar}.

Meyer's theorem \cite[Ch.~IV, p.~43, Corollary~2]{wsSer} applies to
the rational form of signature $(2,3)$. A nonzero isotropic vector
$e$ extends to a hyperbolic plane by choosing $(e,f)=1$ and replacing
$f$ by $f-(f,f)e/2$. Split a negative rational line from the residual
space of signature $(1,2)$ and diagonalize its orthogonal complement.
This gives
\[
 T\simeq \mathbb U_\Q\perp\langle a,b\rangle\perp\langle-c\rangle,
 \qquad a,b\in\Q^\times,\quad c\in\Q_{>0}.
\]
For $d=a,b$ put $e_d+(d/2)f_d$ in a separate hyperbolic plane with
$(e_d,f_d)=1$. Its square is $d$. Rescale the negative generator by
an integer $k$ with $m=k^2c\in\Z$. This gives an isometric embedding
of the original rational form into
$\mathbb U_\Q^{\oplus3}\perp\langle-m\rangle$.
Compare \cite[Proposition~3.5]{ws23} and the quadratic-space
calculation in \cite[\S7.4]{Series08}.
By \cite[Theorem~5.11(i)]{wsFl} and \cite[Remark~2.5]{wsFF}, for
$A=\operatorname{KS}(T)$ the injection
\[
                        T\hookrightarrow H^2(A^2)
\]
is induced by an algebraic correspondence.

\smallskip\noindent\emph{A symplectic representation and its supports.}
Put $V=H^1(A)$, using the full even Clifford construction.
The Kuga--Satake circle acts on $C^+(T)$ by left multiplication
through $\operatorname{Spin}(T)$ and projects onto the circle on
$T$ under the double cover of $\SO(T)$
\cite[\S6.2 and Proposition~6.3]{wsVG}, \cite[Remark~3.2]{wsFl}.
Indeed the lift on the oriented positive plane is
$\cos\theta+\sin\theta\,e_1 e_2$ for an oriented orthonormal basis
with the sign chosen for the Hodge circle. Its Clifford norm is one
and conjugation rotates the plane through twice the angle.
The rational Hodge group on $V$ is therefore contained in this
spin group and projects onto $\SO(T)$ by generation by the circle.
The kernel of the projection is finite, so equality with the
connected spin group follows by dimension.

Over $\C$ one has
\[
    C^+(T_\C)\simeq M_4(\C),\qquad V_\C\simeq W^{\oplus4},
    \qquad \dim W=4 .
\]
For the first identity choose an orthonormal basis $u_1,\ldots,u_5$
over $\C$, with $u_i^2=1$. The four elements
$\sqrt{-1}\,u_j u_5$ for $j<5$ anticommute, square to one and
generate the even algebra. They identify it with the Clifford
algebra in dimension four by equality of dimensions. The latter
acts on the exterior algebra of an isotropic two-plane by exterior
multiplication and contraction, giving the full matrix algebra
\cite[Example~6.6]{wsVG}. Left multiplication acts on each column
$W$. Each column is simple, since the elements $u_j u_5$ belong
to the spin group and generate the matrix algebra. A polarization of
$V$ pairs some two column copies nontrivially, hence gives a
nondegenerate invariant bilinear form on $W$. Its transpose is
proportional to it by simplicity, so the form is symmetric or
alternating. The action on a column is faithful, and the group has
dimension ten, exceeding $\dim\mathrm O_4=6$. The form must therefore
be alternating. Connectedness and $\dim\Sp_4=10$ identify the group
with $\Sp(W)$ over $\C$. We have not required $W$ to descend
individually to $\Q$.

The first fundamental theorem \cite[Theorem~4.1]{LZ} now expresses
invariants on tensor powers of $V_\C$ as products of pair invariants,
after distributing the column labels. The space of pair invariants
is the complexification of the rational one, since equivariance
commutes with extension of scalars. The rational pairs in
$H^1(A)\otimes H^1(A)\subset H^2(A^2)$ are divisor classes by
Lefschetz $(1,1)$. Products and permutations therefore span the
invariants over $\Q$ as well, by equality after complexification.
Passing to exterior powers by the addition and diagonal maps of
Lemma~\ref{ws:power} gives the ordinary Hodge conjecture on all
powers of $A$. In particular every equivariant rational map between
cohomological degrees of two such powers is algebraic with the
corresponding shift, by extending by zero and taking Poincar\'e duals.

Each $W$ has circle exponents $1,1,-1,-1$ by weight one and the
alternating form. For a dominant weight
$\lambda=a\omega_1+b\omega_2$ of $\Sp_4$ the largest exponent is
$L=a+2b$. Indeed the dominant cocharacter has coordinates $(1,1)$
and the fundamental weights are $(1,0)$ and $(1,1)$. The negative
extreme is $-L$. The second fundamental representation occurs in
$\bigwedge^2 W$ as the kernel of contraction. Tensoring $a$ highest
vectors of $W$ and $b$ highest vectors of this kernel gives a highest
vector of type $\lambda$ in $V_\C^{\otimes L}$, hence in $H^L(A^L,\C)$.
For $L=0$ use the unit on a point.

For any copy of this type in $H^j(A^n,\C)$, the integer
$u=(j-L)/2$ is nonnegative by the Hodge range and parity.
Complete reducibility provides a complex equivariant map from
$H^L(A^L,\C)$ onto that copy. Such maps are complex linear
combinations of rational equivariant maps by scalar extension of
$\Hom$, even if a single copy has no rational form. The preceding
cycle argument and Lemma~\ref{rel:transport} place the entire copy
in $N^u H^j(A^n)\otimes\C$. Every constituent of
$M^h H^j(A^n)\otimes\C$ has $L\le j-2h$ and thus $u\ge h$.
Descending the inclusion and using $N^h\subseteq M^h$ proves
$\GHC(A^n)$ for all $n$.

\smallskip\noindent\emph{Retraction and repeated Hodge types.}
Precompose the algebraic injection by \eqref{ws:projector} and
denote the resulting correspondence by $f$. Put $d=\dim A^2$ and
choose an ample class $\theta$ there. The image $f_*T$ is primitive
since cupping with $\theta^{d-1}$ would map $T$ to a Tate line,
and all such Hodge maps vanish by simplicity and the $(2,0)$ line.
Thus the pairing with $\theta^{d-2}$ is nondegenerate on the image
by the Hodge--Riemann relations. As in Corollary~\ref{ws:k3},
\[
 (\pi_T\circ\prescript{t}{}{f}\circ L_{\theta^{d-2}}\circ f)_*
                    \big|_T=\lambda\,\operatorname{id}_T,
                 \qquad \lambda\in\Q^\times ,
\]
by $F=\Q$ and the projection formula. The shifts $d-2$ and $2-d$
cancel. Dividing the return map by $\lambda$ gives a degree-zero
algebraic retraction. The other summands are Tate lines. Thus
each summand with $a$ copies of $T$ and total Tate shift $-v$ in
$H^k(S^n)$ retracts from $H^{k-2v}(A^{2a})(-v)$. Applying
Lemma~\ref{rel:transport} with the shifts $-v,v$ proves
$\GHC(S^n)$ for every $n$.

Group all rank-five positions of the product by the rational Hodge
isomorphism class of their transcendental parts. For two surfaces
$S',S$ in one group any such isomorphism is a similarity. In fact
the pullback form compared with the original gives a Hodge
endomorphism of $T(S')$, hence a scalar, positive by the signature.
Both Kuga--Satake correspondences have just been shown algebraic.
Varesco \cite[Theorem~0.3]{wsVar} therefore realizes the similarity
and its inverse algebraically, as the Lefschetz exponent in that
theorem is zero for surfaces. Compose with the transcendental
projectors at both ends. The remaining Tate summands match via
points and dual divisor bases, since both Picard numbers are
seventeen. We obtain inverse cohomological maps by degree-zero
correspondences. By Lemma~\ref{rel:transport} we may thus replace
an entire group of $b$ positions by $S^b$ for one representative,
even after tensoring with the identity on the other positions.

There is no nonzero Hodge map from $T(S)$ to a remaining
transcendental part, since any such map would be an isomorphism
by simplicity. Proposition~\ref{ws:split} and $\GHC(S^b)$ therefore
remove this group. Repeating with the finitely many groups gives
the asserted equivalence. For Corollary~\ref{main:E} apply the
equivalence to the full list, including $Y$. If factors within
$Y$ were removed too, the same equivalence applied to $Y$ alone
gives the identical residual test. This proves Corollary~\ref{main:E}.
\end{proof}

\subsection{Hilbert schemes and moduli spaces on the same surfaces}
Arapura \cite[Theorems~5.4 and~5.7(3)]{wsAra} established the passage
from powers of a surface to its Hilbert schemes and, under the
hypotheses there, to moduli of sheaves. We use the corresponding
motivic decompositions to retain an arbitrary fixed K3 product
throughout the argument.

\begin{cor}[Mixed moduli spaces with a fixed K3 product]\label{ws:moduli}
Let $S_i$ and $Y$ be as in Corollary~\ref{main:E}.
For a finite list of nonempty smooth projective complex varieties
$M_j$, assume each rational Chow motive $h(M_j)$ is a direct summand of
a finite sum of Tate twists of motives of products of powers of the
$S_i$. For all $b_j\ge0$,
\[
       \GHC\left(Y\times\prod_j M_j^{b_j}\right)
                    \quad\Longleftrightarrow\quad\GHC(Y).
\]
In particular the list may mix the surfaces themselves, their
Hilbert schemes of points and smooth projective moduli spaces of
Gieseker-stable $\alpha$-twisted sheaves on any $S_i$. It may also
include smooth projective moduli spaces of $\sigma$-stable objects
in $D^b(S_i,\alpha)$ for a generic stability condition $\sigma$.
Here $\alpha\in\operatorname{Br}(S_i)$ may vary with the moduli
problem and may be trivial.
\end{cor}
\begin{proof}\label{proof:ws:moduli}
The hypothesis for a Hilbert scheme $S^{[n]}$ follows from
de Cataldo and Migliorini \cite[Theorem~6.2.1]{wsDM}. For each
partition $\nu$ of $n$ with $a$ parts, their corresponding summand
comes from $S^a$ by averaging permutations of equal parts, with
cohomological shift $2(n-a)$. The average is an algebraic projector
over $\Q$. For both types of moduli space the stated hypotheses
are precisely those allowing the splitting of B\"ulles
\cite[Theorem~0.1]{wsBu} on a projective K3 surface. A smooth
zero-dimensional factor is a finite union of points.

Put $Z=Y\times\prod_j M_j^{b_j}$. Tensor the splittings and use
the identity on $Y$. Their Betti realizations give finitely many
pairs of correspondences $p_\nu,q_\nu$ with
\[
 \begin{gathered}
 X_\nu=Y\times\prod_i S_i^{a_{i\nu}},\qquad
 p_{\nu *}: H^k(Z)\longrightarrow H^{k-2u_\nu}(X_\nu)(-u_\nu),\\
 q_{\nu *}: H^{k-2u_\nu}(X_\nu)(-u_\nu)\longrightarrow H^k(Z),
 \qquad \sum_\nu q_{\nu *}p_{\nu *}=\operatorname{id}.
 \end{gathered}
\]
Here $a_{i\nu}\ge0$ and the untwisted correspondence degrees are
$-u_\nu,u_\nu$. Suppose $\GHC(Y)$. Corollary~\ref{main:E}
gives $\GHC(X_\nu)$ for every summand. For $x\in M^c H^k(Z)$
the untwisted image under $p_{\nu *}$ has Hodge coniveau at least
$c-u_\nu$, hence geometric coniveau at least $c-u_\nu$. By
Lemma~\ref{rel:transport}, $q_{\nu *}p_{\nu *}x$ has geometric
coniveau at least $c$ even if $c-u_\nu\le0$. Summation proves
sufficiency. Conversely pull classes back from $Y$ and restrict
at a point of the other product. These are degree-zero
correspondences with composite the identity, so the same lemma
gives necessity.
\end{proof}

\section{Cycles and supports for rational planes}
\label{bin:sec}
The weight spaces of an orthogonal plane are lines. This makes it
possible to recover all spectral projectors from a single endomorphism
per quadratic field and a triangular list of cycles. In particular the
projectors onto the two individual lines need not be supplied on each
factor. The use of integer generation followed by contractions has an
important precedent in Li \cite[Theorem~3.2]{binLi}, for reciprocal
Frobenius words with the pair spaces and spectral projectors already
available. Our support test keeps the original list of varieties.
For comparison, Abdulali \cite[Theorems~3--4]{binAb}
uses effective realizations on auxiliary CM abelian varieties.

\subsection{Geometric data and the weight calculation}
Fix rational planes
\[
 U_i\subset H^{2r_i}(X_i,\Q),\qquad T_i=U_i(r_i),\qquad
 T_i^{m_i,-m_i}\oplus T_i^{-m_i,m_i}=T_{i,\C},\qquad
 1\le m_i\le r_i,
\]
on smooth projective complex varieties. The two summands have
dimension one. Assume an algebraic projector onto each $U_i$ and a
nondegenerate symmetric Hodge pairing $q_i$ on $T_i$ with algebraic
evaluation and inverse tensor. This means correspondences in both
directions between $T_i^{\otimes 2}$ and $\Q(0)$ acting as the pairing
and coevaluation. For an orthogonal summand in middle degree with
self-adjoint algebraic projector, use cup product and the projected
diagonal. All assertions concern these projected words, with repetitions
allowed. For a word of total half-degree $R=\sum r_i$ counted with
multiplicity, the Hodge classes are taken in codimension $R$.

The two lines are isotropic, so $q_i$ is definite over $\R$. Their
field of definition is the imaginary quadratic field
$E_i=\Q(\sqrt{-\det q_i})$, by solving the binary quadratic equation.
The determinant is taken in any rational basis. Write $+$ for
the line of first index $m_i$, and $-$ for the other. For a sign
word let $u_i$ count the excess of plus signs on letter $i$. Set
\[
                  b_E=\sum_{i:E_i=E}m_i u_i.
\]
Let $F$ be the compositum of all $E$ and let $\epsilon_E$ be the
corresponding quadratic characters of $\operatorname{Gal}(F/\Q)$.
\begin{lem}\label{bin:weights}
A basis of the Hodge classes after scalar extension is given by the
sign words with every $b_E=0$. The rational space descending the sum of
the distinct conjugates of any sign line has Hodge coniveau exactly
\[
      R-L(b),\qquad
      L(b)=\max_{\sigma\in\operatorname{Gal}(F/\Q)}
                     \sum_E\epsilon_E(\sigma)b_E.
\]
The sum of the orbit spaces meeting a given lower bound on this
integer is the entire Hodge coniveau step at that bound.
\end{lem}
\begin{proof}\label{proof:loc23}
Conjugation multiplies each $b_E$ by $\epsilon_E(\sigma)$.
The Hodge indices before twisting are $R\pm\sum_E b_E$, and complex
conjugation reverses all signs. This proves the formula on an orbit.
Every orbit span is a sum of Hodge lines and descends to $\Q$. If a
rational substructure has coniveau at least $c$, all its components
along lines of forbidden Hodge type vanish. Because the lines split
over $F$, scalar extension of this substructure to $F$ then has zero
projection on every conjugate of a forbidden line. This proves the
assertion about the entire filtration. Finally the functions $\epsilon_E$
are linearly independent by character orthogonality, so $L(b)=0$ if
and only if $b=0$.
\end{proof}

\subsection{Recovering the endomorphisms and the cycles}
Work separately in each field class $E$ and number its labels
$1,\ldots,s$. Put $d_k=\gcd(m_1,\ldots,m_k)$. Choose integer vectors
$a_k$ supported on the first $k$ labels with $m\cdot a_k=d_k$.
For $k\ge2$ form
\[
        v_k=\frac{m_k}{d_k}a_{k-1}
              -\frac{d_{k-1}}{d_k}e_k.
\]
Write $w(u)$ for a word containing $|u_i|$ copies of $i$, each with
the sign of $u_i$, in a fixed order. When asking for a cycle on this
word we forget the signs to specify the underlying product. Its
coefficient on the indicated sign line is taken after projection.

\begin{thm}\label{bin:cycles}
All projected Hodge classes in all words are algebraic if and only if
the following data exist for each field class.
\begin{enumerate}[label=(\roman*)]
\item A nonscalar algebraic Hodge endomorphism of $T_1$.
\item For each $2\le k\le s$, a rational cycle in the middle
Hodge bidegree of the word $w(v_k)$ with nonzero coefficient on that
sign line.
\end{enumerate}
Thus one tests $s$ inputs in addition to the structural data. The
cycle lengths in (ii) are
$(m_k\|a_{k-1}\|_1+d_{k-1})/d_k$. All operations may be performed
using external products, permutations, composition, the structural
data and rational linear combinations.
\end{thm}
\begin{proof}\label{proof:loc24}
For necessity, the projection onto the two conjugate lines identifies
$\End_{\rm HS}(T_1)$ with $E$. Indeed over $\C$ a Hodge endomorphism
is diagonal and the two eigenvalues of a rational such map are exchanged
by conjugation. Conversely every conjugate pair from $E$ gives a
rational map by descent. Use $q_1$ to represent it by a Hodge tensor in
$T_1^{\otimes2}$. Each $w(v_k)$ belongs to a rational Hodge orbit by
Lemma~\ref{bin:weights}. The spanning assertion for algebraic classes
provides at least one rational cycle with the required coefficient.

For sufficiency work first over $F$. The nonscalar endomorphism
has distinct conjugate eigenvalues, so interpolation gives the two
projectors for label $1$. Suppose both projectors are available for
all labels less than $k$. Project the supplied tensor for $v_k$ onto
the indicated signs at all these earlier positions. Their sum of
signed weights is $m_k d_{k-1}/d_k$. To cancel it, every remaining
position must be negative, since there are precisely $d_{k-1}/d_k$
copies of $k$. The result spans the desired line. Conjugating the
coefficients obtains its opposite. Tensor these two elements and
contract corresponding positions by the pairings, leaving one
position of label $k$ on each side. Each removed pair contributes
a nonzero scalar, since $q_i$ pairs the two isotropic lines perfectly.
The result and its transpose, interpreted as endomorphisms via $q_k$
and rescaled, are the two remaining projectors. This proves the
induction.

The $v_k$ form an integral basis of the relation lattice. In a relation
on the first $k$ labels the last coefficient is divisible by
$d_{k-1}/d_k$, because $d_{k-1}$ divides its product with $m_k$.
Subtracting an integral multiple of $v_k$ removes that coefficient.
Descending induction proves generation and triangularity proves
independence. Thus a desired imbalance is an integer combination of
the $v_k$. Tensor the corresponding numbers of the constructed
generators or their conjugates. For each label contract opposite
pairs until the prescribed imbalance remains with a single sign.
Restore any missing balanced pairs from the inverse tensor of $q_i$
by applying the two projectors. Permute to the required positions.
The zero relation uses the empty product. Across different fields
the relation conditions are independent by Lemma~\ref{bin:weights}.
All the resulting expressions over $F$ lie in the scalar extension
of the rational diagram span. Equality therefore descends by linear
algebra. For a rational target, taking the normalized field trace of
its expression is one explicit descent.
\end{proof}

\subsection{A support test on the original products}
For each $E$ let $g_E$ be the final gcd in its list, and choose a
B\'ezout vector $a_E$ giving $g_E$. In the following pointed rational
cone, choose a finite additive generating set $\mathcal B$ of the
indicated semigroup:
\[
 C=\{b:\textstyle\sum_E b_E\ge
            \sum_E\epsilon_E(\sigma)b_E\ \text{for every }\sigma\},
 \qquad C\cap\bigoplus_E g_E\Z.
\]
Pointedness follows since membership of $b$ and $-b$ forces all
these sums to be equal and hence zero. One obtains generators by
triangulating the rational cone and adjoining lattice points of the
half-open parallelepipeds of primitive lattice ray generators in each
simplex. Indeed subtraction of integral parts of ray coefficients
leaves precisely such a point. For $b\in\mathcal B$ let $D_b$ be
the rational orbit space of the concatenation of the words
$w((b_E/g_E)a_E)$, and write $R_b$ for its half-degree.

\begin{thm}\label{bin:support}
Assume Theorem~\ref{bin:cycles}(i)--(ii). Equality of geometric and
Hodge coniveau on all projected words is equivalent to
\[
                     D_b\subset N^{R_b-L(b)}
                    \qquad (b\in\mathcal B)
\]
in untwisted cohomology. When the quadratic fields are jointly
linearly disjoint, a single test per field suffices. In this case a
label with $r_i=m_i=g_E$ makes the test for $E$ automatic.
\end{thm}
\begin{proof}\label{proof:loc25}
Necessity follows from Lemma~\ref{bin:weights}. Conversely take an
orbit in a target word of half-degree $R$. Replace the representative
by a conjugate maximizing the sum of its signed weights. Its vector
$b$ then belongs to $C$. Write $b=\sum_j b_j$ using the generators,
allowing repetition. On $C$, $L$ is the sum of coordinates, hence
$L(b)=\sum_j L(b_j)$. The tensor product of the $D_{b_j}$ is
supported in codimension at least $R'-L(b)$ with
$R'=\sum_j R_{b_j}$, by taking products of the given supports.

After the twists making the weights zero, choose the concatenated
sign line in the source and the selected line in the target. Their
signed weight vectors agree. The space of matrices
over $F$ supported on entries between equal signed weight vectors
is Galois stable. It descends to a space of rational Hodge maps.
After extension it contains every indicated matrix unit. The sum
of the images of the rational maps on the supported subspace thus
contains the target orbit. This argument also covers the zero vector
with the source taken to be the unit.

By Theorem~\ref{bin:cycles}, duality by the source pairings turns
each rational map into an algebraic correspondence. If the source
variety has dimension $d$, the correspondence has codimension
$d+R-R'$ on the product. Its coniveau shift is $R-R'$. Thus the
target orbit lies in $N^{R-L(b)}$, as required. If the fields are
jointly linearly disjoint, every sign pattern occurs and $C$ is the
nonnegative orthant. The vectors $g_Ee_E$ suffice. Choosing the
indicated single label then gives $R_b-L(b)=0$.
\end{proof}

\begin{example}
In one field take $m_1=r_1=2$, $m_2=r_2=3$. The relation test uses
three copies of the first plane and two of the second. The B\'ezout
word for the support can be chosen with signs $(-,+)$, giving
$R_b=5$, $L(b)=1$. It requires codimension four, despite the
automatic coniveau-zero tests on both individual planes. With
several fields the cone cannot in general be replaced by the
orthant. For the four fields generated by
$\sqrt{-1},\sqrt{-2},\sqrt{-3},\sqrt{-6}$ the product of the four
characters is trivial. The vector $(1,1,1,-1)$ has $L=2$, whereas
the sum of its absolute coordinates is four.
\end{example}

\subsection{All-prime transfer without a marked torus comparison}
Suppose that the varieties, the structural correspondences and their
comparison identifications are defined over a number field $K$ or
after a finite extension. Enlarge the field once for the structural
data. Assume that at all good places $v$ outside a fixed finite set
the geometric Frobenius polynomials of each $T_i$ are rational and
independent of the coefficient prime away from $v$, with roots of
complex modulus one. Assume that each $T_{i,\ell}$ is Hodge--Tate
with weights $\pm m_i$ at every place over $\ell$. These hypotheses
are on the individual planes. They do not include a comparison of
the joint groups. The following argument for relations uses the
infinity types of rank-one characters and the splitting fields of
the orthogonal groups.

\begin{prop}\label{bin:prime}
For every labelled word $W$ in the twisted planes and every prime
$\ell$, the dimension of its potential Tate space equals the
dimension of its rational Hodge classes. The ranks of the two
cycle maps to these spaces agree. Consequently surjectivity for
either realization is equivalent to surjectivity for all of them,
word by word. Under the hypotheses of Theorem~\ref{bin:cycles},
the same rational cycles over a finite extension generate all
potential Tate classes at every prime by the indicated operations.
\end{prop}
\begin{proof}\label{proof:loc26}
We can arrange determinant one simultaneously. Indeed each
determinant is quadratic or trivial and all the determinants for
one label agree by the Frobenius polynomials and Chebotarev.
Pass to their common kernel and enlarge $K$ to be Galois over
$\Q$ and contain $F$. Compatibility persists since at a place of
residue degree $f$ the roots are raised to the $f$th power.

For a fixed good $v$, each root of the polynomial for label $i$
belongs to $E_i$. For every rational prime $p$ split in $E_i$ and
away from $v$, the two isotropic lines are defined over $\Q_p$,
and the determinant-one orthogonal group is diagonal on them.
The polynomial thus splits over $\Q_p$. To see why the two lines
are preserved, in an isotropic basis the symmetric pairing has only
off-diagonal entries. An isometry interchanging the two isotropic
lines has matrix $\left(\begin{smallmatrix}0&c\\c^{-1}&0\end{smallmatrix}\right)$
of determinant $-1$, whereas a diagonal isometry has eigenvalues
$c,c^{-1}$. A distinct quadratic
splitting field would have inert primes split in $E_i$ by Chebotarev.
Repeated roots pose no issue.

Choose one prime $p$ completely split in $K$. On the two lines of
$T_{i,p}$ the Galois characters are $\psi_i,\psi_i^{-1}$.
Use a fixed embedding $K\hookrightarrow\Q_p$. For each embedding
$\sigma:K\hookrightarrow K$ the corresponding completion over $p$
is $\Q_p$. On sufficiently small local units the first character
under reciprocity is the power $a_{i,\sigma}\in\{m_i,-m_i\}$.
Indeed, a cyclotomic twist makes its Hodge--Tate weight zero, and
Sen's finite-inertia theorem \cite[Corollary~1]{binSen} applies.
The reciprocity convention is the same at all places. At the
remaining finitely many bad places the character has finite inertia,
since principal units are pro-$q$ at a residue characteristic
$q\ne p$ and the target contains an open pro-$p$ subgroup.

For nonzero $x\in K$ sufficiently close to $1$ at the bad places
and the places over $p$, global reciprocity therefore gives
\[
                 \prod_\sigma \sigma(x)^{a_{i,\sigma}}\in E_i .
\]
Indeed the other local factors are powers of Frobenius eigenvalues
in $E_i$, and $K$ is totally imaginary. The indicated $x$ are
Zariski dense in $\operatorname{Res}_{K/\Q}\mathbf G_m$ since they
include the nonzero elements of a translate of a full integral
lattice. In split coordinates this is still dense, since the matrix
of embeddings of a rational basis is invertible. Applying any
element of $\operatorname{Gal}(K/E_i)$ shows by equality of Laurent
monomials that the exponents depend only on $\sigma|_{E_i}$.
The two possible exponents are opposite. Indeed taking a positive
rational integer $x>1$ in the same congruences gives a product of
absolute value one by purity, so their sum is zero. Swapping the
two lines where necessary we obtain
\[
                        a_{i,\sigma}=m_i\epsilon_{E_i}(\sigma).
\]

A product $\prod_i\psi_i^{u_i}$ has finite image exactly when all
its local exponents vanish. Necessity follows on open units. For
sufficiency, raise to a common power killing all finite inertia
images and use finiteness of the ideal class group. Orthogonality
of the quadratic characters now gives precisely $b_E=0$ for every
$E$. In the split torus on the chosen lines the connected image is
therefore the subtorus $D$ cut out by these relations. Equivalently
it is the image of $(t_E)_E\mapsto(t_{E_i}^{m_i})_i$.

For another coefficient prime $\ell$ choose the order of the lines
arbitrarily over $\overline{\Q}_\ell$. Pass to a finite extension
making both joint images connected, without changing their identity
components. At each remaining good place the tuple of ordered
eigenvalues at $\ell$ differs from the tuple at $p$ by coordinate
inversions, using the chosen embeddings of the algebraic numbers.
The subtorus $D$ has integral character equations, so the first
tuple belongs to the union of the finitely many sign translates
of $D$ under these inversions. By Chebotarev and irreducibility
the connected image at $\ell$ lies in a single such torus. Conversely
that image is itself a subtorus defined by integral character
equations in split coordinates. Repeating the argument in the other
direction gives equality of dimensions. Thus the images agree up
to independent inversions. Each inversion simply exchanges the two
weights in its letter. Counting invariant lines and applying
Lemma~\ref{bin:weights} proves the dimension assertion.

Proposition~\ref{ar:common} compares the geometric cycle spans.
In particular, if $n_i$ is the number of positions of label $i$ in
$W$, the common dimension of the two spaces of classes is
\[
 \sum_{\substack{0\le j_i\le n_i\\
       \sum_{i:E_i=E}m_i(2j_i-n_i)=0\ \text{for every }E}}
            \ \prod_i\binom{n_i}{j_i}.
\]
Indeed $j_i$ counts positive positions after the permitted inversions.
This counts all multiplicities and gives the value $1$ for the unit.
Equality of the cycle ranks follows from the algebraic span in
Proposition~\ref{ar:common}, independently of the choice of ordering
of the two arithmetic lines.
The finite input cycles can all be chosen over one finite extension.
Theorem~\ref{bin:cycles} then proves the final assertion.
\end{proof}

\begin{rem}
For classes fixed over the base field, when the projectors descend,
one takes invariant linear combinations of the conjugate cycles and
uses trace divided by the extension degree. This gives fixed
surjectivity from the potential result. A fixed-field test alone
need not see either of two conjugate lines. The argument supplies
no integral saturation assertion.
\end{rem}

\begin{example}[A realization of the two unequal weights]\label{bin:example}
Take $A:y^2=x^3-x$ over $\Q(i)$ with origin $o$ and
$J(x,y)=(-x,iy)$. Put $X_m=A^{2m}$ for $m=2,3$.
On $H^1(A)$ use the projector
$\Delta_A-A\times o-o\times A$ and split $J^*$ by
$P_\pm=(1\mp iJ^*)/2$ on this image. The sum
$P_+^{\otimes 2m}+P_-^{\otimes 2m}$ is rational by conjugation,
and cuts out the desired plane in degree $2m$. It is self-adjoint
because the two projectors are adjoint to one another. A single
$J^*$ in the first position acts nonscalarly. The relation $(3,-2)$
uses twelve positive and twelve negative elliptic slots. Match
these slots by twelve projected diagonals. Each diagonal pairs
opposite lines with nonzero coefficient, so the desired coefficient
in their product is nonzero. The B\'ezout word $(-1,1)$ uses four
negative and six positive slots. Four projected diagonals and two
free $H^1$ slots contain this sign line in their image. Indeed one
can apply $P_-$ and $P_+$ on the two sides of each diagonal, and
$P_+$ to the free slots. The conjugate construction covers the
opposite sign. After scalar extension these images are contained
in the sums of images of rational correspondences, by expanding
all the projectors. Each projected diagonal is a combination of
divisors on its pair of slots. Products on the four disjoint pairs
are supported in codimension four. The two free slots give the
required source of degree two. This constructs the support with
the index computed above. Finally $H^1(A)$ has Hodge--Tate weights
$0,1$ and its CM lines have these two weights in some order.
At a good place with Frobenius roots $a,b$ on $H^1$, Frobenius on
the twisted plane has roots $(a/b)^m,(b/a)^m$. Their polynomial
is rational and independent of the coefficient prime. Thus
Proposition~\ref{bin:prime} applies. This example illustrates the
choice of input cycles on specified products. The classical
conjectures for powers of this elliptic curve are already known.
\end{example}

\section{An exact threshold for three projected CM letters}
\label{sec:cmthreshold}

There are two different length questions even when all cycles are
available. How soon do invariants exceed the span of pairings? How long
must the generators be if contractions are allowed? We solve both at
the extremal triples below. Length counts whole projected letters.
Unpacking a letter into cohomology of a curve would change the problem.

\subsection{The character lattice and the allowed operations}

Work first over a splitting field of characteristic zero. For positive
distinct odd integers $k_1,\ldots,k_r$, $r\ge2$, consider labelled
planes with basis $v_i^+,v_i^-$ on which a split torus of rank $r$
acts with weights $e_i,-e_i$. Restrict along
$t\mapsto (t^{k_1},\ldots,t^{k_r})$. Set
\[
 L=\{u\in\mathbb Z^r:\textstyle\sum_i k_i u_i=0\},\qquad
 D=\min_{0\ne u\in L}\|u\|_1,
\]
\[
 C=\min\{m:\langle u\in L:\|u\|_1\le m\rangle_{\mathbb Z}=L\}.
\]
We allow tensor products, permutations, sums, scalars, individual
weight projections and nondegenerate pairings between opposite lines
of the same label, including their inverse tensors. Dual letters are
identified by these pairings. Generator length counts input tensors,
including the two legs of a pairing, with no cap on intermediate length.

\begin{prop}\label{prop:cmcharacters}
The first length at which the restricted invariants exceed the full
torus invariants is $D$. The least maximum generator length for the
restricted invariants with the indicated contractions is $C$.
\end{prop}
\begin{proof}\label{proof:loc27}
A basis word has imbalance $u_i$ equal to its number of positive
occurrences of label $i$ minus its number of negative ones. It is fixed
by the restriction exactly when $u\in L$, and by the full torus exactly
when $u=0$. Its length is at least $\|u\|_1$, with equality attainable
for every $u$. Balanced words are products of opposite pairs up to
permutation. These observations prove the first assertion.

For the second, every term obtained by the allowed operations has
imbalance in the subgroup generated by the input imbalances. Indeed,
tensoring adds imbalances, and every nonzero contraction removes an
opposite pair. Conversely, take any finite generating set of $L$
with norms at most $C$. Supply a shortest word for each generator and
its negative. Express a desired imbalance as a sum of these signed
generators with nonnegative multiplicities. Tensor the corresponding
words, then contract opposite pairs within each label until only a
shortest word remains. Every contraction contributes a nonzero scalar,
up to the sign of the permutation. Restore the missing balanced pairs
and permute to the target word. Since $C\ge 2$, this uses only inputs
of the required size. This step requires generation over $\mathbb Z$.
\end{proof}

\subsection{An extremal calculation}

For $(k_1,k_2,k_3)=(1,a,b)$ with $1<a<b$ odd write $D(a,b)$ and
$C(a,b)$ for these lengths. The following concerns the first new
invariant as the largest weight varies. It does not optimize $C$ over
all triples.

\begin{thm}\label{thm:cmthreshold}
For every integer $h\ge2$,
\[
 \min\{b:\exists a,\ D(a,b)\ge 2h\}
 =\begin{cases}
 h^2+h-1&h=2\ \text{or }h\text{ odd},\\
 h^2+h+1&h\ge4\ \text{even}.
 \end{cases}
\]
At this least $b$ the only possible $a$ is $h^2-h+1$, with the
additional possibility $a=15$ when $h=4$. For all these pairs
\[
                   C(a,b)=D(a,b)=2h.
\]
If only products on disjoint blocks and permutations are allowed, the
required length is at least $b+1$.
\end{thm}

\begin{proof}\label{proof:loc28}
Project $x+ay+bz=0$ to the lattice $x+ay\equiv0\pmod b$ in the
$(x,y)$-plane. Its covolume is $b$, since the coefficient of $x$ is
one. Its induced norm is $|x|+|y|+|x+ay|/b$. The unit ball has
vertices
\[
 (b/(b+1),0),\qquad (0,b/(a+b)),\qquad
 (-a/(a+1),1/(a+1))
\]
and their negatives, by intersection with the three lines where a sign
changes. Summing determinants of consecutive vertices on this half
boundary, including the step to the negative first vertex, gives area
\[
 A=\frac{b^2}{(b+1)(a+b)}
 +\frac{ab}{(a+b)(a+1)}+\frac b{(a+1)(b+1)}
 =\frac{2b(ab+a+b)}{(b+1)(a+b)(a+1)}.
\]
The open ball of radius $D/2$ injects into the quotient by the lattice,
since a difference of its points has norm less than $D$. Thus
\[
 D^2\le\frac{4b}A
 =2(a+b)+\frac{2(a+b)}{ab+a+b}<2(a+b)+2.
\]
The parity of $x+y+z$ forces $D$ even. Hence $D^2\le2(a+b)$.
The relation $(b-a,1,-1)$ also yields $D\le b-a+2$. Consequently
$D\ge2h$ implies
\[
 a+b\ge 2h^2,\qquad b-a\ge2h-2,\qquad b\ge h^2+h-1.
\]

Use $q=(a+b)/2$, $d=(b-a)/2$ and coordinates $n=y+z$, $t=y-z$.
The relation lattice identifies with $n\equiv t\pmod2$ in
$\mathbb Z^2$, on which the length is
\[
                |qn-dt|+\max(|n|,|t|).
\]
Equality in the lower bound for $b$ forces $a=h^2-h+1$,
$q=h^2$, $d=h-1$. If $h\ge4$ is even, $(n,t)=(1,h+1)$ has length
$h+2<2h$. The next admissible $b$ is $h^2+h+1$, at which the
inequalities permit $a=h^2-h+1$ or this value shifted by $\pm2$.
The downward shift gives $(q,d)=(h^2,h+1)$ and length $h$ at
$(1,h-1)$. The upward shift gives $(q,d)=(h^2+2,h-1)$ and length
$h+4$ at $(1,h+1)$, excluding it for $h>4$.

For the surviving possibilities we have $d+1\ge h$ and $q/d\ge h$.
If $n=0$ and $t\ne0$, the length is at least $2(d+1)$. If $|n|\ge2$,
the triangle inequality gives length at least $|n|q/d$. For $|n|=1$
change signs so that $n=1$. The minimum over odd $t$ is attained at
an odd integer bracketing $q/d$, since the length decreases weakly up
to $q/d$ and increases thereafter. The pairs $(n,t)$ in the last column have
length $2h$ and determinant of absolute value two. They form a basis
of the parity lattice, which has index two in $\mathbb Z^2$.
\[
\begin{array}{c|c|c|c}
\text{case}&(q,d)&\text{odd neighbours}
 &\text{basis}\\ \hline
h=2&(4,1)&3,5&(0,2),(1,3)\\
h\ge3\text{ odd}&(h^2,h-1)&h,h+2&(1,h),(1,h+2)\\
h\ge4\text{ even, main}&(h^2+1,h)&h-1,h+1&(1,h-1),(1,h+1)\\
(a,b)=(15,21)&(18,3)&5,7&(0,2),(1,5)
\end{array}
\]
Substitution gives $2h$ on both bracketing integers in the middle
rows. In the first and last rows the second integer gives $2h+2$.
This proves $C=D=2h$. Finally the relation $(b,0,-1)$ has no
proper nonempty zero-sum subword. A basis word with these multiplicities
cannot occur in the span of products on smaller disjoint blocks.
\end{proof}

\begin{prop}\label{prop:cmdisjoint}
For every such triple, the least maximum input length for disjoint
products is
\[
                P(a,b)=\max\{b+1,(a+b)/\gcd(a,b)\}.
\]
\end{prop}
\begin{proof}\label{proof:loc29}
The primitive two-label words for $(1,b)$ and $(a,b)$ give the two
lower bounds. Every balanced signed sum of weights splits into minimal
nonempty zero sums. A minimal sum containing an opposite pair has length
two, and one supported on just two labels has the primitive pair
multiplicities. If $a,b$ occur with the same sign and ones with the
opposite sign, one large weight together with enough ones gives a
proper subword whenever both large weights occur.

It remains to treat a primitive equality $x+uy=vz$ with
$\{u,v\}=\{a,b\}$ and $x,y,z>0$, after changing all signs if needed.
Put $g=\gcd(a,b)$, $U=u/g$, $V=v/g$ and $X=x/g$, an integer.
The $X$ ones and $y$ copies of $U$ form a minimal zero sum modulo
$V$. A proper nonempty zero sum would lift by replacing each one by
$g$ ones and taking the requisite number of copies of $-v$.
The partial sums before the last term, including the empty sum, are
therefore distinct modulo $V$. Thus $X+y\le V$ and
\[
 x+y+z=(g+1/V)X+(1+U/V)y
 \le\max\{gV+1,U+V\}\le P(a,b).
\]
\end{proof}

In the main cases of Theorem~\ref{thm:cmthreshold},
$\gcd(q,d)=1$ and $a,b$ are odd, so $\gcd(a,b)=1$.
Hence the exact disjoint length is $a+b$, of order $2h^2$, while
contractions reduce the input length to $2h$. The extra case has
$P(15,21)=22$. For every $h\ge3$, the entire fourth tensor power
fails to distinguish the two tori. Since the planes are self-dual,
this includes the commutant on the endomorphism space.

\subsection{Geometry, all primes and supports}

The integer-generation argument and the distinction between contraction
and disjoint generation have a close precedent in Y.~Li,
\emph{Frobenius relation lattices and finite detection of the Tate
conjecture for powers of K3 surfaces},
\href{https://hexagonmath.org/pdf/2612.02647v1}{2612.02647v1},
Theorem~3.2, for reciprocal Frobenius spectra with pair spaces and
spectral projectors supplied. The proof here is independent.
Also, $D-1$ is exactly the independence number of
$\{k_i\}$ in $\mathbb Z$ in the sense of
Bajnok--Ruzsa \cite[Definition~1.1]{cmBR}. Generating the lattice
is the Laurent monomial operation of
\cite[Proposition~4.1 and Algorithm~1]{cmBD}. For coprime $a,b$
the disjoint formula also follows from the primitive partition bound
of \cite[Corollary~1]{cmDGS} and the two-label word. The extremal
calculation specifies the odd triples including one, and keeps track
of both notions of tensor generation. We make no priority claim
for this lattice calculation.

Consider the elliptic curve $E:y^2=x^3-x$ over $K=\mathbb Q(i)$.
The support statement below specializes the known generalized Hodge
conjecture for powers of a CM elliptic curve, for which see Abdulali's
result as recorded in \cite[Theorem~4.10]{cvVial}. We describe the cycles
to identify the operations whose cost is measured.

Let $\pi_1=\Delta_E-[0]\times E-E\times[0]$ in
$\mathrm{CH}^1(E^2)_{\mathbb Q}$. On its image the automorphism
$(x,y)\mapsto(-x,iy)$ acts by pullback $J$, using the transpose graph.
It has eigenvalues $\pm i$ on $H^1$, as follows from $dx/y$ and its
conjugate, and comparison. Sandwich its correspondence by $\pi_1$.
Over the coefficient extension adjoining $i$ use
\[
  p_\pm=\tfrac12(\pi_1\pm J/i),\qquad
  P_k=p_+^{\boxtimes k}+p_-^{\boxtimes k}.
\]
The latter has rational coefficients. All assertions of idempotence
here are cohomological. The letter $V_k=P_kH^k(E^k)$ has types
$(k,0)$ and $(0,k)$. Duality pairs its two lines perfectly into
$\mathbb Q(-k)$ since the factor pairings do so. The inverse pairing
is the projected diagonal. Thus the structural operations in
Proposition~\ref{prop:cmcharacters} are available on whole letters
after scalar extension.

A signed word lies in $H^N(E^N)$ with $N$ the sum of the letter
degrees. Write $s$ for the total degree of its positive letters.
Its type is $(s,N-s)$, and $2s-N=\sum k_i u_i$. Hence in even
degree the Hodge test after twist by $N/2$ is exactly $u\in L$.
Every balanced word in the underlying $H^1$ slots is represented by a
product of $N/2$ divisors. Pair opposite slots and use the appropriate
projection $(p_+\boxtimes p_-)_*\Delta_E$ or its transpose on each
pair. Each projected class is nonzero by perfect duality, and the
product spans the desired line. Conjugate words descend in pairs.
Indeed a product $Z$ with coefficients in $\mathbb Q(i)$ supplies
rational cycles $Z+\bar Z$ and $(Z-\bar Z)/i$, where the bar acts
only on coefficients. The same descent applies to structural
correspondences. Expanding a multilinear construction after extending
coefficients gives the scalar extension of the rational span.

For each prime $\ell$, choose $p=5$ unless $\ell=5$, in which case
choose $p=13$. Both split in $K$ and give good reduction.
Direct counting gives $\#E(\mathbb F_p)=8$ in both cases. By smooth
proper base change and the Frobenius formula
\cite[V, Theorem~2.3.1]{cmSil}, geometric Frobenius at a place over $p$
has eigenvalues $\alpha,\beta$ on $H^1$ given in some order by
$-1\pm2i$ or $3\pm2i$, respectively. Their ratio is not among
$\{\pm1,\pm i\}$, the roots of unity in $\mathbb Q(i)$. The two
eigenlines are the CM lines since Frobenius commutes with $J$.
On the twisted word its eigenvalue is $(\alpha/\beta)^{s-N/2}$,
labelling $\alpha$ by the positive line. Every finite-index subgroup
contains some positive power of a chosen Frobenius lift. Thus
potential invariance requires $s=N/2$. The divisors above are defined
over $K$, so the same rational cycles already span fixed and
potential Tate classes at every prime. This proves that both length
calculations apply to all these realizations.

Finally, put $c_0=\min(s,N-s)$. Pair just $c_0$ opposite underlying
slots as above, leaving every remaining slot of one sign. Each term
of the product is supported on a product of $c_0$ divisors on disjoint
pairs times the remaining curves, hence on a closed set of codimension
$c_0$. The remaining tensor is unrestricted on those curves. A finite
union of these supports works for the rational span of the word and
its conjugate. The direct sum of the lines with $c_0\ge c$ is defined
over $\mathbb Q$ by conjugation and is precisely the largest Hodge
substructure of coniveau at least $c$, by the displayed types. This
constructs its geometric support inside the ambient product, including
$c=0$. The divisor construction may use individual $H^1$ slots to
prepare a generator. The length lower bounds apply to subsequent
operations on the projected letters. Allowing the slots themselves as
free inputs would remove those lower bounds.

\section{Consequences and limits}
\subsection{What is effective}
Theorem~\ref{main:A} takes coordinates and correspondences as input. Proposition~\ref{alg:dual} reduces closedness to finite pairings, and Proposition~\ref{alg:pol} eliminates even this test given polarized data. Theorem~\ref{main:B} gives lower bounds for the arithmetic group from local operators, independently of algebraicity of all short tensors. In Theorem~\ref{dw:families}, Lemma~\ref{dw:local} supplies the inertia input to Lemmas~\ref{ar:block} and~\ref{ar:tr}, then Corollary~\ref{alg:sp} supplies all cycles. In Proposition~\ref{dw:spectral} the eigenvalue calculation instead uses Theorem~\ref{main:B}.

\begin{figure}[H]\centering
\begin{tikzpicture}[node distance=10mm and 7mm]
\node[assume] (w) {Full unitary group\\and Weil class};
\node[outside,right=of w] (l) {Lombardo\\\cite[Theorem~2.8]{wsFF}};
\node[outside,right=of l] (k) {Floccari\\\cite[Theorem~5.11]{wsFl}};
\node[inside,below=of w] (p) {Length and cycles\\Lemma~\ref{ws:power}};
\node[inside,below=of l] (s) {Surface tests\\Theorem~\ref{ws:surface}};
\node[inside,below=of k] (i) {K3 retraction\\Corollary~\ref{ws:k3}};
\node[result,below=of p] (c) {Theorem~\ref{main:C}\\support transport};
\node[inside,below=of s] (r) {Removal of factors\\Theorem~\ref{ws:remove}};
\node[result,below=of i] (e) {Theorem~\ref{main:D}};
\foreach \x/\y in {w/p,p/s,c/s,l/i,k/i,s/i,i/r,s/r,r/e} \draw[arr](\x)--(\y);
\end{tikzpicture}\figlegend
\caption{The geometric application. Corollary~\ref{ws:class} additionally realizes the first surface test via a curve. The rank-six step uses both external inputs.}
\end{figure}
For rational planes, Lemma~\ref{bin:weights} gives the exact character and support conditions. Theorem~\ref{bin:cycles} supplies the maps for Theorem~\ref{bin:support}, whereas Proposition~\ref{bin:prime} uses the character calculation and comparison of cycle ranks. The separate length calculation starts with Proposition~\ref{prop:cmcharacters} and compares Theorem~\ref{thm:cmthreshold} with Proposition~\ref{prop:cmdisjoint}.

\subsection{Integral coefficients}
Choose an integral word in geometric cohomology, with stable lattice or finitely generated $\Z_\ell$-module $M$ including torsion, and let $L$ be its fixed submodule or the union of the fixed submodules over finite extensions. Use integral cycles over the corresponding field, take their tensor product with $\Z_\ell$ and denote the image by $C$. This image is closed since submodules of a finite $\Z_\ell$-module in the sense of finite generation are finitely generated and closed. For the span $S$ of specified integral cycles one has
\[
                0\longrightarrow C/S\longrightarrow L/S
                       \longrightarrow L/C\longrightarrow0 .
\]
A finite set of potential vectors is fixed over the compositum of
their finite extensions of definition. Finite generation of $L$
therefore gives a single extension for the chosen module. For fixed classes the exact sequence with $M_{\rm tor}$ identifies the obstruction to lifting an invariant in $M/M_{\rm tor}$ with its boundary in $H^1(G_K,M_{\rm tor})$: lift a representative and take the cocycle $\sigma x-x$. The same argument with reduction on the torsion-free quotient uses $H^1$ of that quotient and its $\ell$-torsion. Neither operation commutes formally with invariants.

In bases of $L/L_{\rm tor}$ the Smith entries $\ell^{a_i}$ of the image of $S$ give the free-part index $\ell^{\sum a_i}$ in full rank. The remaining kernel in $L/S$ is $L_{\rm tor}/(S\cap L_{\rm tor})$. A complementary integral intersection determinant kills the free-part quotient by the adjugate formula, when the chosen list is a rational basis. It need not compute the exact index. For example, for the list $2[\mathrm{pt}]$ on $\PP^1$ at $2$ the index is two while the cycle map is surjective. Rational projector denominators, factorials from alternation and field degrees from averaging are distinct sources of denominators. No uniform integral propagation follows.

\subsection{Open geometry}
In a smooth projective threefold with a projected rank-four symplectic summand $V\subset H^3$ of full Hodge group and exponents $3,1,-1,-3$, put $P=\ker(\Lambda^2 V\to\Q(-3))$. Here $\dim P=5$ and its largest exponent is $4$, so its required coniveau in degree six is one. With the algebraic pairing and its inverse, project to the alternating part by averaging the geometric swap with the identity (odd slots), then remove the inverse-pairing line by contraction and division by its nonzero contraction. Thus $P$ has an algebraic projector $\pi$. The irreducible second fundamental representation gives the exact criterion
\[
 P\subseteq N^1 H^6(X^2)\quad\Longleftrightarrow\quad
 \exists\,T,\ \exists\,\Gamma\in\CH^{\dim T+1}(T\times X^2)_\Q
           \ \text{with }\pi\Gamma_*H^4(T)\ne0 ,
\]
where $T$ ranges over smooth projective varieties. Indeed Lemma~\ref{rel:transport} gives necessity and preserves the index after projection. A nonzero image is the full module by simplicity. The notation means existence of a variety and a cycle on the indicated product. The rank and the upper bound five on the dimension of the projected support have different origins. Arithmetic recognition alone does not give this correspondence.

\section{Code and reproducibility}
The accompanying scripts \texttt{dwork\_roots.py} and \texttt{dwork\_crosscheck.py} verify the finite data in Section~\ref{dw:sec}. The second uses independent field models and a modular Sylvester calculation. All four full ranks certify nonvanishing in characteristic zero. The remaining general arguments are independent of computation. The scripts \texttt{commutants.py}, \texttt{weights.py} and \texttt{verify.py} include rational linear algebra and an independent CPU replay of a CUDA search over $2\,096\,128$ odd pairs through $4097$. The integer arrays agreed by SHA-256 digest. The archived exploratory run used an NVIDIA GeForce RTX 3050 Laptop GPU with 6 GB. Exact commands, versions and limits are in the accompanying README.

The computational supplement is identified in \cite{ZenodoCode}. The separate archive contains the source programs, input data and runnable instructions.
The accompanying files and checksums specify the version used here.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted in developing and checking arguments, locating literature, drafting the text, coding and running the computations. The proofs are mathematical arguments, without formal verification. This research draft awaits independent human review.

\end{document}